\documentclass[11pt,a4paper]{article}
\usepackage[left=26mm,right=26mm,top=24mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage{array,tabularx,longtable}
\usepackage[unicode,hidelinks,hypertexnames=false,bookmarksnumbered=true]{hyperref}
\hypersetup{
  pdftitle={Sourceless Device-Independent Post-Quantum Batch Oblivious Transfer, Active Two-Party and Multiparty Computation, and Bilateral Non-Malleable Certified Deletion in General Operator Algebras},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Batch oblivious transfer, bilateral certified deletion and active computation with a dishonest majority},
  bookmarksdepth=3,
  pdfdisplaydoctitle=true
}

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{mpcthm}{Theorem}

\newtheorem{batchot}{Theorem}

\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title{Sourceless Device-Independent Post-Quantum Batch Oblivious Transfer, Active Two-Party and Multiparty Computation, and Bilateral Non-Malleable Certified Deletion in General Operator Algebras}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle

\begin{abstract}
An untrusted quantum source supplies isolated laboratories with memory.
We construct batch oblivious transfer (OT) of strings and active two-party
computation with abort. Simulation is statistical against a corrupt
physical receiver efficient through certification and computational
against a corrupt physical sender. An entropy inequality limits
two-sided everlasting privacy at delivery. A separate protocol lets
the receiver certify erasure of both
alternatives before delivery.

In a bilateral exchange each holder may read or erase independently.
For transmissions marked in advance, statistical privacy on branches
without a marked read includes the honest issuer's actual erasure
decision, its probability and the true opening. Non-malleability
means computational integrity of the exact endorsed classical record
under an honest signer's authenticated root, averaged over fresh key
generation. With polynomial bounds on record length and the number of
presentations, each party can recognize its own completed records after
unbounded computation using $O(\lambda)$ private bits per record.

For $k\ge 3$ parties, one joint measurement per laboratory supplies
secret pads on all honest links in the commuting-operator model,
including type~III algebras. We realize active multiparty computation
with selective abort against any static coalition of up to $k-1$
parties in a single stand-alone execution. On rushing links the MPC
simulator rewinds only finite reversible responses to serial one-bit
coin flips. Straight-line simulation suffices if one global exchange
lets the simulator read all frozen corrupt contributions before
supplying honest envelopes. A lower bound concerns a single forward
black-box sender simulator runnable by an ordinary OT receiver.
Computational comparisons, including public record integrity, assume
decisional learning with errors (LWE) against nonuniform polynomial-size
quantum circuits with arbitrary polynomial-qubit advice independent
of each fresh instance.
\end{abstract}

\clearpage
\tableofcontents
\clearpage
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

\noindent\textbf{Two records, one decision.}
Alice offers Bob two records $m_0,m_1$ of equal length. If he chooses $1$,
he receives the whole of $m_1$. He cannot choose separately at each bit.
Suppose instead that Bob cancels after receiving the encrypted records.
If Alice accepts his evidence of erasure, she sends the keys for \emph{both}
records, yet Bob's accepted view can be simulated without either.
Erasure and delivery are mutually exclusive.

A second question arises when the parties exchange files in both
directions. If Bob erases Alice's file while Alice reads his, what can
a third party verify about their decisions?

With three participants a different problem arises. Suppose Alice
supplies one bit to a circuit that copies it to Bob and Carol. If both
receive an output, how can they be sure Alice supplied the same bit
to both computations? The answer uses a common registration checked
by every honest verifier. It still works when all but one of the
controllers collude.

\medskip
\noindent\textbf{Three routes through the paper.}
The \hyperref[sec:ledger]{comparison table} collects the error bounds for all three routes.
\begin{itemize}
\item For string OT, Sections~\ref{sec:1}--\ref{sec:4} supply the setup,
preparation and checks for Theorem~\ref{thm:ot}. Sections~\ref{sec:6}--\ref{sec:7}
protect public traffic and compile one batch into Theorem~\ref{thm:directional}.
The delivery limit \eqref{eq:O} motivates Theorem~\ref{thm:option}, which also
needs Theorem~\ref{thm:pke}'s accepted-list bound \eqref{eq:D12}.
\item For bilateral receipts start with the three games of
Section~\ref{sec:games}. Sections~\ref{sec:receipts}--\ref{sec:integrity}
prove Theorem~\ref{thm:bilateral}. Section~\ref{sec:limits} limits attribution.
\item For MPC start at Section~\ref{sec:mpc}. A supplies public-link pads
to B. C and D implement B's bit calls independently of one another.
Theorem~\ref{thm:forward} separately limits a universal forward sender
simulator runnable by an ordinary receiver.
\end{itemize}

\subsection*{Results and their scope}
\addcontentsline{toc}{subsection}{Results and their scope}

\noindent\textbf{A limit at delivery.} Even for one bit, how small can
both statistical simulation errors be if honest delivery usually succeeds?
For purifiable endpoints under Section~\ref{sec:8.1}, the dimension-free
necessary condition \eqref{eq:O} reads
$1\le 2h_2(e)+g_2(2a)+g_4(b)$ for small errors. Here $e$ bounds honest
abort or incorrect delivery, and $a,b$ bound the statistical errors
against a corrupt sender and receiver, respectively. If
$2h_2(e)\le 1-\alpha$ for a fixed $\alpha>0$, the two statistical errors
cannot both vanish. This applies even when a certificate routinely
accompanies successful OT delivery, and hence to a general two-party
evaluator implementing the OT circuit. Our construction chooses
statistical protection against corrupt Bob.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.22\linewidth}YY@{}}
  \toprule
  \textbf{Service} & \textbf{Corrupt physical Bob} & \textbf{Corrupt physical Alice} \\
  \midrule
  Batch of string OTs, Alice to Bob &
  Statistical simulation using one choice per delivered instance, including Bob's
  residual state &
  Computational simulation giving an effective \textbf{pair} per instance, including
  honest outputs \\
  \addlinespace
  General classical two-party circuits with abort &
  Statistical simulation &
  Computational simulation \\
  \bottomrule
\end{tabularx}
\end{center}

The columns follow the physical corruption throughout a bounded sequential
execution, including reversed bit calls. Swapping roles initially swaps
the guarantees. The sender tests two labs with memory. Even a joint
receiving instrument gives negligible accepted error with honest controllers.
The real protocols require no ideal OT or commitment, trapdoor authority,
public reference string, random oracle or quantitative hardness exponent.

\medskip
\noindent\textbf{Who approved the record?}
Alice may release a key on valid erasure evidence and never get the last
packet. Statistical privacy retains that decision and the true opening at
original mass when no marked \textsc{Read} key was sent. Only payloads
marked in advance may differ. Non-malleability concerns the exact endorsed
record, including the peer's final signature outside the body. It certifies
issuance alone. Public integrity averages over fresh keys at designated
authentic roots and requires exhibited conflicts. Private recognition after
completion uses $O(\lambda)$ bits even against unbounded computation.
Both verification games bound lengths and presentations polynomially.
The OT erasure decision in Section~\ref{sec:9} is private to the verifier.

\medskip
\noindent\textbf{One coalition and one input vector.}
In a single stand-alone MPC run a nonempty static coalition may stop early
or submit once, learn its prescribed outputs and suppress any subset of
whole honest lists. With no corruption only a common input-free setup
abort is available. The receipts concern two controllers only.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
 & \textbf{Resources} & \textbf{Guarantee} \\
\midrule
A & One joint measurement per lab and authenticated public messages &
Joint statistical secrecy of pads on all honest pairs \\
\addlinespace
B & A and ideal pairwise bit OT &
Statistical straight-line simulation of active MPC with selective abort \\
\addlinespace
C & A, decisional LWE and ordinary timed links with rushing &
Computational simulation with bounded Watrous rewinding of serial
one-bit classical coin flips only \\
\addlinespace
D & A, decisional LWE and a global exchange with simulator access to the frozen vector before honest sends &
Computational simulation that is straight-line throughout \\
\bottomrule
\end{tabularx}
\end{center}

No simulator rewinds a laboratory.

\subsection*{Related work}
\addcontentsline{toc}{subsection}{Related work}

\noindent\textbf{Device-independent transfer.}
Kundu, Sikora and Tan~\cite{KST} study XOR oblivious transfer (see also Arora,
Kolhe, Leichtle and Singh~\cite[Section~4.3]{AKLS26} for stateful devices in the XOR OT task).
Broadbent and Yuen~\cite{BY} introduce everlasting device-independent transfer
under bounded receiver quantum storage, timing restrictions, i.i.d.\ device
behavior, and a computational assumption. Batra, Chakraborty, Jain and
Kapshikar~\cite[Theorems~2--3]{BCJK24} allow joint non-i.i.d.\ behavior under a timed loss of
quantum memory. In key distribution, Metger, Dulek,
Coladangelo and Arnon-Friedman~\cite{MDCA} use a computational restriction in
place of physical separation. We retain physical separation without bounded- or
timed-storage hypotheses. In particular,
our assumption on learning with errors (LWE) does not prevent the laboratories
from communicating; their isolation is a separate hypothesis.

Chen, Jain and Zhang already stated device-independent computation with
abort in \href{https://arxiv.org/abs/2610.01421v1}{Corollary~2 of the
original preprint}. For the revised result of Batra, Chen, Jain and
Zhang see~\cite[Theorem~18 and Section~7, Theorem~20 and
Corollary~21]{BCJZ}. For a fixed number of parties their corollary covers
efficient classical functionalities, static corruption of any proper
subset, computational simulation and adversarial suppression of honest
outputs. It assumes quantum-secure one-way functions and private
authenticated classical links. Each reached OT call in each replacement
hybrid must satisfy their Definitions~6 and~11, with the corresponding
correctness conditions on honest pairs.

Their revised protocol tolerates constant rates of independent honest
faults and adaptive bidirectional quantum leakage within a call in a
finite tensor-product model. Adaptive leakage here concerns information
between devices. The set of corrupt parties stays fixed. We require
isolation and claim neither tolerance. Theorem~\ref{thm:pads} instead
derives all honest-link pads jointly on public links in commuting
algebras. Theorems~\ref{thm:plain} and~\ref{thm:sync} implement one
random batch per edge under two different simulation interfaces.

For transfer one controller runs the Clauser--Horne--Shimony--Holt
(CHSH) test~\cite{CHSH} on two isolated sending labs. The commuting
model includes type~III algebras and non-Connes-embeddable finite factors
without tracial approximation. One-sided statistical security in classical
OT and general two-party computation predates the device-independent
setting. Brakerski and D\"ottling~\cite{BD18} obtain statistical sender
privacy in OT. For one-sided statistical two-party computation and
preprocessing see Khurana and Mughees~\cite{KM20} and Badrinarayanan,
Patranabis and Sarkar~\cite{BPS22}. Bartusek and Khurana~\cite[Section~5,
Theorem~5.6 and Corollaries~5.22, 5.24]{BK} establish everlasting-security
transfer through OT and deletion-composable general computation.

In our bit-call hybrid the simulator runs straight-line with a passive
quantum reference. On certified erasure Bob's simulator needs neither string.

There is a reason for the different placement of the test. In a winning
CHSH round the two questions and one answer determine the other answer.
We do not try to extract a secret from that answer. In
Section~\ref{sec:5}, Bob commits to his basis and word \emph{before}
Alice discloses the generation settings. Compare the BB84 commit-and-open
compiler of Damg{\aa}rd et al.~\cite[Theorem~4.1]{DFLSS}.
Here the audit checks matching settings, and Section~\ref{sec:4} uses
a late seed to control the opposite positions even for a joint receiver.
Other OT work studies specified single-photon implementations~\cite{SSMDM}
and the communication cost of batching~\cite{LORY}. Rindal~\cite{Rindal}
obtains computational quantum UC security for a batch of Regev OTs
in a programmable global quantum random-oracle model. Our batch
uses no random oracle. Its statistical guarantee concerns the physical
receiver and persists after certification in a stand-alone execution.

\medskip
\noindent\textbf{Parallel devices and public questions.}
Jain, Miller and Shi prove parallel Magic Square key distribution
in MagicQKD~\cite[Figure~1 and Theorem~1.2]{JMS}.
Jain and Kundu apply a communication direct product theorem to parallel
key distribution with leakage~\cite[Theorems~1 and~4, Protocol~1]{JK}.
Both protocols publish questions on a selected subset. Here the exterior
learns both full question words after collection. We bound joint agreement
and guessing, then retain information from other links sharing the same
lab. Conference key agreement has a different target, a shared group key.
The QCrypt programs~\cite{QCrypt} include the bounded-storage
transfer of~\cite{BCJK24}, practical OT using Bell correlations,
device-independent conference key agreement and Lamontagne's question
about the cryptographic power of deletion.

\medskip
\noindent\textbf{Delivery and deletion.}
Lo's result for quantum secure computations~\cite{Lo} and the bit commitment
results of Lo and Chau~\cite{LoChau} and Mayers~\cite{Mayers} illustrate the
role of local purification. Unruh treats everlasting security~\cite{UnruhEver}
and quantum universal composability~\cite{UnruhUC}; in particular, Theorem~5 of
the full paper~\cite{UnruhEver} rules out minimally secure quantum
everlasting OT for QPT protocols restricted to quantum-passively-realizable
functionalities, while Winkler and Wullschleger~\cite[Theorem~8]{WW14} derive
conditional-entropy lower bounds for quantitative quantum OT from distributed
randomness. Buhrman, Christandl and Schaffner~\cite{BCS} treat two-sided
output computation. The decoherence model of D\"ottling et al.~\cite{Decoherence}
limits retained quantum memory when computational restrictions lapse.
For purifiable endpoints \eqref{eq:O} counts correctness and certificate
omissions. We derive Winter's conditional-entropy continuity estimate
\cite{Winter} locally and claim no optimality of the OT coefficients.

Broadbent and Islam~\cite{BI} introduced quantum encryption with certified
deletion. Hiroka, Morimae, Nishimaki and Yamakawa~\cite{HMNY} developed
public-key and other variants (with a bounded post-key-release observer).
Bartusek and Khurana~\cite[Definitions~5.5 and~5.23]{BK} study the
transfer of everlasting security in OT and general computation.
Their two-party definition combines computational simulation with
statistical security against one side in the absence of a transfer
request and certified everlasting security against the other on
successful deletion.
Here physical Bob retains the statistical guarantee across reversals.
Only all-chunk erasure releases the actual secrets without delivery.
Kundu and Tan~\cite[Sections~4--5 and~7, Protocol~1]{KT} use parallel
games in composable device-independent encryption with certified deletion.
Their deletion challenge and check precede the decryption phase.
In Section~\ref{sec:2} the entire batch and seeds precede the response,
and actual openings follow acceptance at original mass. Bilateral privacy
first accounts for the committed key by \eqref{eq:bil-change}. Both games
differ from two-receiver unclonability~\cite{AKLLZ}.

\medskip
\noindent\textbf{Public verification and evidence of an exchange.}
Bartusek, Khurana and Poremba~\cite{BKP} use target-collapsing functions
for publicly verifiable deletion. Bartusek et al.~\cite{BKMPW} give a
compiler using one-way functions. Kitagawa, Nishimaki and
Yamakawa~\cite{KNY} use one-time authentication of BB84 states to obtain
public verification. In our setting the deletion test alone can accept
exponentially many words for a fixed schedule. A reader must be able to
identify the exact word approved by the holder and the issuer, even if
one of them chose its own verification key maliciously. This requirement
also covers the final signature, which lies outside the signed body.

The evidence one wants to retain matters. In certified deniability,
\c{C}akan, Goyal and Raizes~\cite[Section~2.1]{CGR} ask for a simulation without ever
receiving the deleted signature or proof. Here the public endorsements
remain available while the erased payload is hidden. Murshid, Sarkar
and Mandal~\cite[Sections~7--9]{MSM} study public verification and everlasting deletion
in registered attribute-based encryption. Dey and Safavi-Naini~\cite{DS}
study hybrid encryption with certified deletion in the preprocessing
model. Kalai and Raizes~\cite[Sections~2.5 and~8]{KR} allow classical client communication,
retrieval and publicly verifiable deletion under LWE. Client retrieval is
distinct from an untrusted holder having already obtained a plaintext.
Chung et al.~\cite[Sections~2.1 and~2.3]{CHHY} address constant-rate deletion. Our interactive
exchange tests an untrusted source and makes no comparable rate claim.

Bartusek and Raizes~\cite{BR} and Katz and Sela~\cite{KS} study deletion
of shares, the latter with public verification. Chen, Ji and Luo~\cite[Theorems~1--2]{CJL}
give unanimous verification for secret sharing and outsourced MPC with
semi-honest classical clients and malicious quantum servers. Here the issuer
decides whether to release a key and two signers endorse a record.
Equation~\eqref{eq:M17} concerns selective delivery of circuit outputs.
Other verification targets include subsets of identities and registered
functional encryption~\cite{Subset,RegFE}, and certified-everlasting
quantum noninteractive zero knowledge~\cite{Pappu}.

\medskip
\noindent\textbf{Classical and quantum ingredients.}
Kilian~\cite{Kilian} established the role of OT in general secure computation.
Bartusek et al.~\cite[Section~2.5 and Theorem~6.2]{BCKM} and independently Grilo
et al.~\cite[Theorems~1.1--1.2]{GLSV} establish simulation-secure OT
and general computation in MiniQCrypt with trusted quantum operations.
Agarwal, Bartusek, Khurana and Kumar~\cite{ABKK} develop a fixed-basis framework with instantiations in
the quantum random oracle model. Our classical setup uses the LWE framework
of Regev~\cite{Regev}, the random-offset commitment idea of Naor~\cite{Naor}
and the rewinding principle of Watrous~\cite{Watrous}.
Damg{\aa}rd and L\"unemann~\cite[Theorem~3.2]{DL} apply quantum rewinding
to coin flipping. L\"unemann and Nielsen~\cite[Section~5, Theorems~5.1--5.2]{LN}
give fully simulatable strings from mixed commitments. For quantum
stand-alone composition of classical protocols see Hallgren, Smith and
Song~\cite[Theorem~3.4]{HSS}. Our proofs retain the target label and
all selective stops in a single bounded continuation. Rewinding for
succinct arguments based on interactive oracle proofs~\cite{Chiesa}
addresses a different extraction problem.

\medskip
\noindent\textbf{Attribution and proof dependencies.}
Two companion papers supply methods for the single-link estimates.
We give the proofs needed here, including the changes in what an
observer may learn.

The common-nomination encryption game, ordered-filter, sequential-search, and
early-public-seed deletion arguments are adapted from Qian Peng and Peiwei Wu,
\emph{Sequential Preparation, Everlasting Certified Deletion, and Multi-Challenge
Unclonability in Plain-Model Device-Independent Post-Quantum Public-Key
Encryption}~\cite{PW}---specifically Lemma~2 (sequential search), Section~7.5
(ordered even moments), and Section~8.9, Theorem~3 with Equations~(44)--(51).
Section~\ref{sec:6} gives the search proof locally. Section~\ref{sec:2}
derives the ordered moment bound \eqref{eq:D10} and specializes the
early-public-seed theorem of~\cite{PW} to zero syndrome, reducing the factor
$2^{\ell'+k'+1/2}$ to $2^{k'+1/2}$. Section~\ref{sec:9} uses this
accepted-list result directly on the erasure branch. Section~\ref{sec:4}
shares the ordered-filter method but proves its own late-matrix estimate.

The single-link argument \eqref{eq:M1}--\eqref{eq:M5} adapts Part~I of
our parallel key distribution paper~\cite[Sections~I.1--I.5]{PWparallel}, including public
questions, resampling and three-player repetition. We give the exact-agreement
proof locally. Equations~\eqref{eq:M6}--\eqref{eq:M9} use two independent
seeded images and account for same-lab disclosures on other edges during
rushing. The bit conversions, paired affine checks
and product masks build on the techniques of Beaver~\cite{Beaver91,Beaver95},
Wolf and Wullschleger~\cite{WW06} and Cr\'epeau, van de Graaf and
Tapp~\cite{CGT95}. The proofs here include common registration,
verification when both owners are corrupt and the distribution of
private outputs for every coalition. All protocol-specific arguments
needed here are proved in this paper. The recent preprints supply
comparisons and attribution. Section~\ref{sec:checks} describes the
finite calculations.

\subsection*{Interfaces and quantifiers}
\addcontentsline{toc}{subsection}{Interfaces and quantifiers}
\label{sec:contract}

We use \emph{sourceless} in the following sense: no trust in the joint state delivered
to the laboratories, including its purification, dimension, independence across
blocks, or preparation method. It does not mean the honest realization needs no
quantum systems. An arbitrary joint normal state and arbitrary local instruments are
allowed. There is no trusted qubit identification. The two observed ports need causal
isolation. Each issuing side uses one private classical test controller. There is no third party mediating
an ideal OT. This is a physical no-communication condition, \textbf{not} a deduction
from LWE. In particular a single verifier does not turn a one-box input/output
experiment into a Bell test.

Use commuting von Neumann algebras: arbitrary initial normal states on a common
representation, with commuting algebras across isolated laboratories and spectators
and, after separation, across recipients \textbf{for all pairs of choices}. No
commutation of alternatives within a laboratory is assumed. An effect lies in $[0,I]$,
a POVM is a collection of effects summing to $I$, and a local instrument consists of
normal completely positive outcome maps in the Heisenberg picture with unital sum.

Locality is at the level of maps, not a scalar observed nonsignalling constraint. In
particular the local nonselective maps fix the whole remote algebra under finite
matrix amplification, the instruments have compatible causal realizations, and private
first records and devices are not subsequently handed to the adversary. The isolation
is maintained for the duration of the claim. A release preserves the first functional
on the extended representation. Disjoint uses can be entangled but are fresh ports,
without output-to-input links.

Fresh private coins and keys are independent of the initial state. Honest local
classical processing, secure retention/disposal of the private records and the
specified channels are indispensable. Quantum measurements in the honest
implementation are specifications for completeness, not assumptions in the secrecy
proof. A malicious box can always prevent honest delivery.

\medskip
\noindent\textbf{Input-free setup.}
The same setup code acts on the supplied joint state for every value
of the honest application inputs. Neither the setup nor its simulator
reads those input registers. When the service permits a common setup
abort with no corruption, the simulator decides it from the history
obtained through these interfaces, including its setup coins and
the observed failures. For example, a classical label shared by the
apparatus and an input register can predict a failed test. The joint
experiment retains this correlation with the input and the reference.
In the ideal execution the functionality alone reads the honest inputs
to compute the application outputs.

\paragraph{Comparison lemma.}
Use $d(\mu,\nu)=\|\mu-\nu\|_*/2$ on subnormalized positive normal
functionals, summing over classical blocks including failures. All restrictions
keep the original mass. A common normal CP continuation with subunital
adjoint contracts $d$, even on selecting an event, since its adjoint preserves
the self-adjoint unit ball. On a common positive prefix of mass $p$ either
continuation has norm at most $p$, so changing it costs at most $p$.
Sum over disjoint first discrepancies, including the reference, or telescope
uniform statistical replacements with common suffixes. For unequal masses a
$[0,1]$ test may differ by $2d$. A signed test is a self-adjoint contraction.
Only statistical comparisons admit arbitrary normal continuations.

\paragraph{Finite interface and averaged effects.}
For each fresh computational instance, all dependent processing through
the tested endpoint (including nomination, framing, honest outputs and the
final binary test) fits a polynomial-size nonuniform quantum circuit on
polynomially many wires. Preparation before this dependence can be arbitrary
normal, with commuting spectators. For every polynomial size assume negligible
maximum decisional LWE advantage, allowing arbitrary polynomial-qubit advice
independent of that instance.

If $T$ is the difference of the binary effects averaged over the two fresh
laws, an extremal eigenvector is admissible advice. Thus advantage $\epsilon$
gives $-\epsilon I\le T\le\epsilon I$ and
$|\langle v,Tw\rangle|\le\epsilon\|v\|\|w\|$. In any representation the
off-diagonal matrix units identify the ranges of the diagonal ones, giving
the wire action with identity multiplicity. This argument neither approximates
the ambient algebras nor bounds unrestricted tests on residual outputs.

One can hardwire independent polynomial classical labels, including path records, but
not a fresh challenge or a state depending on it. No general normal map on
challenge-dependent data is free at this interface. Key-independent preparations with
no feedback can be done first, retaining all labels and routing outputs later. Binary
tests and honest reductions may use coherent control and adjoints.
The closed simulator receives one copy of the supplied input and advice
for the entire execution. In a designated serial rewind it retains the
dephasing copies and coherently runs
the known finite polynomial-size reversible response and its full adjoint
on every touched wire, including private and retained work, controls,
messages and transport. Only untouched spectators stay outside. No outside process
interacts during the move or sees its intermediate traffic. No laboratory is rewound.
Exact reversible classical gates and Hadamards suffice for dyadic sampling.

If compiling a whole test changes each acceptance probability by at most
$\delta_{\mathrm{syn}}$ and implementing a key changes its sample law by
$\delta_{\mathrm{samp}}$, include $2\delta_{\mathrm{syn}}+2\delta_{\mathrm{samp}}$ per
two-switch comparison; these can be taken at most $2^{-\lambda}$ each at polynomial
precision. The negligible function convention is eventual domination by every inverse
power of $\lambda$.

\subsection*{Asymmetric objective for transfer and two-party computation}
\addcontentsline{toc}{subsection}{Asymmetric objective for transfer and two-party computation}

For classical inputs, write the OT functionality with abort as
\[
   \mathcal{F}_{\mathrm{OT}}((m_0,m_1),c)=(\varnothing,m_c).
\]
In Sections~\ref{sec:5}--\ref{sec:7} the receiver simulator makes one
classical query per delivered pair, with statistical security against
Bob efficient through certification and arbitrary normal observation
thereafter. Alice's simulator submits both strings without $c$ and
includes the honest output in its computational test. Stops give
prescribed defaults without secret-dependent feedback. With honest
controllers the input-free setup rule preserves inherited correlations.

The interactive per-session setup keeps the decryption secret out of
the real verifier's hands. Against corrupt Bob every matrix replacement is
statistical.

\subsection*{Shared tools and comparison bounds}
\addcontentsline{toc}{subsection}{Shared tools and comparison bounds}
\label{sec:ledger}

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
Notation & Scope \\
\midrule
$D$ & Commitment matrix in Section~\ref{sec:1}, anticommutator in
Section~\ref{sec:2.2}, commitment input length in Section~\ref{sec:digests},
response field in Section~\ref{sec:stages},
squared anticommutator in Section~\ref{sec:slots}. Delivery in
Section~\ref{sec:9} is a command. Theorem~D uses a global exchange.\\
$\mathcal I$, $k$ & Static coalition and party count from Section~\ref{sec:mpc}.
In string OT $k$ counts bits.\\
$m_0$ & First message in an OT pair, $3\lambda$ calls per elementary
receipt in the compilers, $M$ digest samples in Section~\ref{sec:digests}.\\
$d_{\rm pr}$, $D_0$ & Adjustable proof multiplier in Section~\ref{sec:2.4}
and fixed alphabet bound $32$ in \eqref{eq:M1}, respectively.\\
\bottomrule
\end{tabularx}
\end{center}

The causal path construction of Section~\ref{sec:2.2} supports all three
seed orders. For a public seed at certification we use the ordered moment
\eqref{eq:D10}. A fresh seed permits character cancellation after the
early instrument in Section~\ref{sec:4.4}. A committed seed requires
the opening kernel and \eqref{eq:bil-change} first. The modular Gram
lemma in Section~\ref{sec:6.2} handles the two pad constructions.
Both compilers use the spending rule of Section~\ref{sec:3.1}, one-use
conversion and checked products of Sections~\ref{sec:7.1}--\ref{sec:7.3}.

\paragraph{Hybrid and error budgets.}
Each row is a separate comparison. Statistical costs use half predual
distance at the recorded mass. Computational costs include the entire
admissible binary test. Carry the local sampling and synthesis allowances
throughout. Exact changes of variables cost zero.
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.115\linewidth}>{\raggedright\arraybackslash}p{.435\linewidth}>{\raggedright\arraybackslash}p{.4\linewidth}@{}}
\toprule
Result & Comparison order and retained information & Error carried forward \\
\midrule
\endhead
\bottomrule
\endfoot
1 & Test ordinary hiding before disclosure. For deletion compare the
squared residual through certificate fixation by \eqref{eq:D7}. Then use
actual openings and unrestricted observation. &
Hiding $2q_P(n+k')\epsilon_P$.
Deletion \eqref{eq:D12} costs $2q_P[(2+E)E+e_{\rm ext}]$ with
$E^2=e_0^2+2C_0^2H_{\rm enc}\epsilon_P$.\\
OT, Bob & Keep stage one real. Force uniform D, change its law statistically,
then round. Uniformize K receipts, enforce proof and audit, replace unmatched
hashes and translate matched tables. Reverse only the hash, good-event and K comparisons. &
$\epsilon_{5B}$ in Section~\ref{sec:5.5} charges setup once, receipts,
proof, sampling and hashes twice. Use $s=\lfloor2An\rfloor+2\ell+k$,
$s+k\le2^{-15}n$ and one query per transfer.\\
OT, Alice & Simulate true proofs, switch K without its secret, embed D,
change unopened bits, assign both strings, then use domination for the late
parity. Test through honest output. &
$\epsilon_{5A}$ in Section~\ref{sec:5.6} includes H and proof costs,
forcing, one K switch overall, two column switches per dummy D bit, affine and
sampling costs, $q_Tg e_a+q_T2^{-g/2}/2$.\\
2 & Keep the actual tag marginal with honest controllers. With one
corruption run initialization literally, replace one batch and consume
fresh positions. &
Exterior pad cost twice \eqref{eq:7} plus $2^{-\lambda}$.
Add \eqref{eq:13} to $\epsilon_{5B}$ statistically or $\epsilon_{5A}$
computationally.\\
3 & Open $Y$ and use the selected mask on delivery. On erasure make
no query. Release unlocking strings, key and field openings only after
all chunks pass. Keep raw words private. &
Bob pays $\epsilon_{5B}+\epsilon_{\rm del}(q_E)$ in \eqref{eq:17},
$q_E=2q_T\lceil k/k'\rceil$. Erasure alone pays the second term.
Alice uses the enlarged delivery test or exact erasure simulation.\\
4, privacy & Hide the commitment with its opening kernel, apply
\eqref{eq:bil-change}, then \eqref{eq:bil-eta} on exact agreement and
\eqref{eq:bil-hiding} on the payload. Keep stops, both nominations and
true openings even without final signatures. &
Only payloads indexed by the fixed $S$ change. Restrict to the substate where no marked key is sent for \textsc{Read}.
By \eqref{eq:bil-privacy}, $\epsilon_{\rm priv}=
2\sum_{j\in S}(2\delta+\eta_{n_j})$ with $\delta=2^{-\lambda-1}$.\\
4, records & Average over fresh honest roots through efficient public
verification. For local recognition use private randomness at completion
and allow unbounded work between presentations. &
\eqref{eq:bil-public} gives $\epsilon_{\rm pub}=H(\kappa+2c\ell Q2^{-2\lambda})$.
Presented \textsc{Erase} costs $\epsilon_{\rm priv}+\epsilon_{\rm pub}$,
local recognition $QN_{\rm rec}2^{-\lambda}$.\\
A & At extraction retain pre-seed data, non-target seed coins and short
non-target local images. Retain neither target image. Apply \eqref{eq:M7}.
Compute mixed-edge keys only in the continuation, allowing rushing. Telescope over honest edges. &
\eqref{eq:M9} gives $\epsilon_A=\epsilon_q+E(2^{-l_0}+2^{-\lambda})$,
$E=\binom{k}{2}$.\\
B & Replace pads jointly. Enforce tables, affine claims, common
registration, products and sampling on common prefixes. Simulate visible
traffic straight-line. &
\eqref{eq:M14} gives $\epsilon_B=\epsilon_A+N_E2^{-\lceil m_0/2\rceil}
+F_*(11/14)^l+(R_0+L)2^{-\lambda}+B(3/4)^\lambda+lF_*R_*2^{-2\lambda}$.\\
C & On rushing links force serial bits by Section~\ref{sec:1.2}. Switch
the bounded machine's input law before using the secret. Convert one
random batch per edge and apply B through the final test. &
\eqref{eq:M16} gives $\epsilon_C=\epsilon_B+\epsilon_{\rm impl}
+E[8L_T(\delta_0+\beta)+Q(\delta_*+\delta_{\rm loss})
+(8L_KJ+1+Q)\epsilon_{\rm L}]$.\\
D & Freeze the whole vector and residual block. Read all $f$ before
constructing honest envelopes. Translate per block and apply the position
comparisons after release, without adjoints. &
B and the extra exchange give \eqref{eq:M17},
$\epsilon_D=\epsilon_B+\epsilon_{\rm impl}
+EQ(\delta_*+\delta_{\rm loss}+\epsilon_{\rm L})$.\\
\end{longtable}
\endgroup

\section{Two public matrices with opposite simulation directions}
\label{sec:1}

Generate both public matrices interactively without a reference string.
Use the \hyperref[sec:contract]{finite interface} throughout the online classical setup,
with known polynomial circuits and explicit message registers.
The additional serial response rights apply to the one-bit setup coins
and, against Alice, the two-bit challenge in Section~\ref{sec:3.2}.
Simulation is sequential. Lengths, deadlines and defaults are public.
Reject noncanonical encodings. All protocols can use fixed padded communication, so an
abort is just a flag with no subsequent private processing visible on that branch.

\subsection{Two elementary encryptions}
\label{sec:1.1}

Write $q=2^{\lceil\log_2(\lambda^5)\rceil}$, $b_q=\log_2 q$,
$M=(\lambda+1)b_q+2\lambda$, $N=M-1$. Assume that for the just specified circuits the
maximum difference $\epsilon_{\mathrm{LWE}}$ of acceptance probabilities between the
following two laws is negligible at every polynomial size. In the first, draw one
uniform $t\in\mathbb{Z}_q^\lambda$ and $M$ rows
$(a_i,\langle a_i,t\rangle+e_i)\bmod q$ with independent uniform
$a_i\in\mathbb{Z}_q^\lambda$ and independent errors of weights proportional to
$\exp(-\pi j^2/\lambda^2)$ on $j\in\mathbb{Z}$; in the second the $M$ rows are
independent uniform in $\mathbb{Z}_q^{\lambda+1}$.

We may work with errors truncated to $[-\lambda^2,\lambda^2]$ and sampled dyadically
to negligible total variation: the Gaussian tail is negligible by the geometric bound
beyond the cutoff, and the polynomially many weights can be computed to polynomially
many bits by ordinary interval arithmetic. Require bounded errors in all opening
checks. The inequality $M\lambda^2<q/4$ holds for all sufficiently large parameters.
Use defaults for a finite initial segment.

\begin{itemize}
\item
  \textbf{K system.} A public $K$ is $M$ rows of $\lambda+1$ residues. Encrypt a bit
  by a uniform binary subset sum of the rows plus $q/2$ times the bit in the last
  coordinate. An opening gives the bit and subset. If $K$ consists of LWE samples, the
  secret recovers the bit from \textbf{any valid opening's ciphertext}, by subtracting
  the inner product from the last coordinate and rounding to the nearer of $0,q/2$ on
  the circle. For uniform $K$ let $\delta(K)$ be the distance of the unshifted sum
  from uniform. Then
  \[
    \mathbb{E}\delta(K)\le\delta_0=\tfrac{1}{2}\sqrt{q^{\lambda+1}2^{-M}}=2^{-\lambda-1}.
  \]
  Indeed two different subsets have a uniform difference (one coefficient is a unit).
  For a distribution on $d_\Omega$ points the expected squared Euclidean deviation from
  uniform here is $(1-1/d_\Omega)2^{-M}$; apply Cauchy--Schwarz twice. At fixed $K$ the two
  shifts thus have distance $\le 2\delta(K)$. For ordinary public-key use, take LWE
  keys. One encrypted bit comparison costs at most
  $\epsilon_P=2\epsilon_{\mathrm{LWE}}+2\delta_0+\operatorname{negl}_{\mathrm{samp,syn}}$
  by switching the matrix to uniform and back. This works with adaptively computed bit
  pairs; the averaging is over the whole experiment, not conditioned on validity.
  Other encryptions can be made publicly. Include total sampler and finite gate
  synthesis errors before multiplying any comparison cost.
\item
  \textbf{D system.} A public $D$ is $M$ rows of $\lambda$ residues. To commit to a
  bit $z$, use fresh uniform $s\in\mathbb{Z}_q^\lambda$ and a fresh error column $e$,
  and send
  \[
    D s+e+(q/2)z\,\mathbf{e}_M.
  \]
  Open with $z,s,e$; check the ranges and the equation. On uniform $D$ the two bit
  laws together with $D$ are computationally indistinguishable: switch the sample
  column to uniform by LWE, translate it, and switch back. This also works inside any
  efficient use of $D$ chosen before the bit and independent of the fresh sample
  secret and errors. For a trapdoor distribution draw the first $N$ rows uniformly and
  set the last to their subset sum with secret uniform $w\in\{0,1\}^N$. By the same
  collision computation, the public distribution has distance at most
  \[
    \delta_D=\tfrac{1}{2}\sqrt{q^\lambda 2^{-N}}
  \]
  from uniform. Subtract $w$ times the first $N$ ciphertext entries from the last
  entry and round. This defines a bit even on malformed strings (fix ties); every
  valid opening agrees with it since the total absolute error is below $q/4$. The
  secret $w$ is used \textbf{only} in simulation.
\end{itemize}

Both systems use independent coins per bit. No proof will use a computational
comparison under a key revealed to the test with its decryption secret.

\subsection{Labelled one-bit forcing}
\label{sec:1.2}

The first speaker commits to a fresh fair $r$, the second returns $a$,
then the first opens. The coin is $r\oplus a$. Use an internal default $a$
and separate stop flag for a missing or malformed reply, with no opening
on failure. Let $V$ append clean work, $U$ implement commitment and padded
response coherently, and $P_t$ project onto coin $t$. Keep dephasing copies
inaccessible to the respondent. Put $A_t=P_tUV$, $G_t=A_t^*A_t$.

\paragraph{Forcing lemma.}
If the binary response test distinguishes the commitments with advantage
at most $2\eta$ on every input, $0\le\eta\le1$, the labelled uniform
coin can be forced with full functional norm error at most $8\eta$.
Indeed the coin bias is half the difference of response probabilities,
including defaults. The averaged effect bound gives $\|G_t-I/2\|\le\eta$
for each target, also with fixed prior classical labels. For K take
$\eta=\delta(K)$ by Section~\ref{sec:1.1}.

Test $P_t$ once. On failure apply $U^*$ on all touched wires, reflect
only on the new ancillas, redo $U$ and test again~\cite{Watrous}.
The second success and failure operators are respectively
\[
 P_tU(2VV^*-I)U^*(I-P_t)UV=2A_t(I-G_t),\qquad
 (I-P_t)UV(I-2G_t).
\]
The former differs from $A_t$ by at most $2\eta$ and the latter has
norm at most $2\eta$. Stop on final failure. After forgetting the attempt
index compare with the single operator $\sqrt2 A_t$. Changing the two
vector factors of the second success separately costs at most $4\eta$
(both operators contract), and failure costs $4\eta^2$, also under
amplification. Keep the original dephasing convention.

Averaging the comparison maps with the uniform target \emph{retained}
gives the real move jointly with its coin, including selective stops.
Continue with the ordinary opening. For $L$ bits telescope real moves
against bounded machines with unused bits still uniform, at cost at most
$8L\eta$. No trace-increasing fixed-target maps are iterated. Failed
targets stay private and unused. Only now change the input law of the
bounded machine if needed. Every completed coin equals its target.

\subsection{Auxiliary bit commitment H}
\label{sec:1.3}

Here is a way to get the two properties required for the first forcing, without
assuming a PRG, a stronger sample assumption, or hiding with auxiliary information
correlated with a \emph{fresh} sample secret. This is the random-offset commitment
idea of Naor~\cite{Naor}.

Take $J=32\lambda$. Let $G$ be the binary serialization of a uniform $M\times\lambda$
matrix $A$ followed by $J$ columns $As_i+e_i$ with independent LWE secrets and errors.
Its length is $L=M(\lambda+J)b_q$. Against polynomial circuits with independent
quantum advice it is indistinguishable from uniform: replace one column at a time
using the challenge matrix and generating all other columns publicly. The support size
is at most
\[
  S=q^{M\lambda+J\lambda}(2\lambda^2+1)^{MJ}.
\]
In particular $S^2/2^L$ is negligible: the limiting ratio $2\log_2 S/L$ is
$2(1/33+(32/33)(2/5))<1$ (use the displayed upper bound for $S$). The verifier
supplies one $L$-bit offset $R$, uniform when honest. The commitment is $G\oplus zR$,
opened by showing the bit and a valid matrix, secrets and bounded errors realizing
this value. For uniform $R$, except with probability $S^2/2^L$, no string has openings
to different bits, even if $R$ is reused polynomially many times. Indeed the bad
offsets are contained in the XOR difference set. Conversely for \textbf{every} fixed
offset, including one supplied maliciously, the two commitments with fresh coins are
computationally indistinguishable by the two switches through uniform. This holds for
arbitrary auxiliary input to the test supplied \emph{before} the commitment. We use a
fresh copy of $G$ every time, not a long-lived public matrix in that argument.

\subsection{The actual dialogue}
\label{sec:1.4}

Call the sender Alice and the receiver Bob; these names do not denote the two
laboratories. Generate matrices by tossing their serialization bits one at a time,
opening and verifying before the next toss. On detected failure stop; all messages are
classical.

\begin{enumerate}
\item
  Alice sends an H offset. \textbf{Bob} is first speaker in \S\,\ref{sec:1.2} using H,
  Alice responds. Form $K$.
\item
  \textbf{Alice} is first speaker in \S\,\ref{sec:1.2} using K, Bob responds. Form
  $D$.
\item
  Bob can now commit to a classical string using D. It will not be opened directly to
  Alice. Proofs about its openings are described below.
\end{enumerate}

The direction switch is important. Let $L_K,L_D$ be the two polynomial bit lengths.

\smallskip
\noindent
\textbf{Bob corrupt.} Except on a bad H offset, each validly opened first-stage coin
has its first bit fixed before Alice's reply. Thus the mass of each completed $K$ is
at most $2^{-L_K}$: induct over the prefix; allowing a refusal after a reply can only
decrease this upper bound. Consequently the integral of $\delta(K)$ over completed
first stages is at most $\delta_0+S^2/2^L$. This argument is about a classical
conversation with possibly quantum private states, not about the conditional
distribution given completion.

Keep that stage real. In stage two force independent uniform bits for $D$ by
\S\,\ref{sec:1.2} with the fixed-key statistical bound. This changes the joint output
in norm by at most $8L_D(\delta_0+S^2/2^L)$. Now feed the actual forcing machine the
trapdoor distribution of D instead. This costs at most $\delta_D$ in distance by data
processing, \textbf{before} using its secret. The machine aborts on any failed forcing
and is otherwise exact on the target. This gives a statistical setup simulation with a
secret rounder for every D commitment, at bounded polynomial cost. We may first
compare continuations that ignore the trapdoor, then use the exact valid-opening
property in this experiment. In particular no substitution of a computationally
different key is made here. Reversal of Bob's response circuit is needed only during
the setup.

\smallskip
\noindent
\textbf{Alice corrupt.} In stage one use \S\,\ref{sec:1.2} with H and uniform targets.
The operator error is negligible for every offset and prefix, by the fresh-instance
hiding of H and the advice convention. The forced experiment with uniform targets is
thus statistically close. Next replace the \textbf{input} $K$ of this efficient
machine by LWE samples. This step is only computational: at the switch no secret is
used anywhere, and the remainder of the experiment as tested must be efficient.

In this experiment we can instead sample an independent uniform target $D$ and reply
on bit $i$ in stage two by $D_i\oplus \operatorname{Dec}_K(C_i)$ for Alice's
commitment $C_i$, using the now available secret of K. For every prefix this is
exactly a fresh fair reply because $D_i$ has not been used. A malformed
message gives the prescribed default or abort. On successful opening the coin equals $D_i$ by \S\,\ref{sec:1.1}. Continue also on selective stops according to the
real protocol.

This construction can be run on an externally supplied uniform $D$ without knowing any
D secret. It realizes an efficient embedding for the \textbf{column LWE} challenge in
\S\,\ref{sec:1.1}, including the probability of completing setup. Polynomially many
unopened D commitments may therefore be changed one bit at a time whenever the rest of
the efficient test does not need openings to the changed bits. The experiment just
described, retaining its K secret privately, can be used in a simulator. No claim of
statistical indistinguishability is made on this side.

The comparisons are between full experiments. Giving dummy responses after failure,
omitting the unused targets on abort, and recording the adversary's private outputs as
in the original experiment are common channels. All small implementation errors can be
taken $\operatorname{poly}(\lambda)2^{-\lambda}$ in total, including within the
constant-attempt rewind. The lengths of all keys are fixed before tossing.

\section{Noninteractive sourceless PKE with everlasting certified deletion}
\label{sec:2}

Encryption sends one transmission under a classical public key. The
sender retains private verification data for an optional one-way
certificate. Its producer already sees the extraction seed. We compare
an efficient scalar through certification, then prove secrecy with the
actual decryption material disclosed.

\subsection{Algorithms and games}
\label{sec:2.1}

Use $s_0=\lceil\log_2\lambda\rceil$, $n=\lambda^4$, $k'=s_0^2$, $s=2^{-78}$,
$\omega=(2+\sqrt{2})/4$, $w=\omega-s$, $\tau=2^{-62}$, $T=\lfloor\tau n\rfloor$. All
sums of bits and bit strings are XOR. Lower counts are rounded up and upper allowances
down. The algebraic score cutoff can be compared to a rational by sign checks and
squaring. The construction is uniform for large enough $\lambda$.

\begin{itemize}
\item
  \textbf{Key generation.} Generate a fresh \S\,\ref{sec:1.1} K-system LWE matrix and
  corresponding secret. This one key suffices for a polynomial list; the list length
  is not a key parameter.
\item
  \textbf{Preparation.} For each encryption use one new isolated pair of sequential
  laboratories. At each slot independently draw a fair flag (test or generation), a
  fair setting $x$ and on tests a fair setting $y$. The first laboratory receives only
  $x$ and gives one bit $a$. On tests the second gets the test instruction and $y$ and
  gives a bit $b'$; win if $a+b'=xy$. On generation the second receives a release
  instruction and gives a system instead. Each laboratory may keep arbitrary local
  quantum memory throughout the slots but sees no future questions. Neither receives
  the key, plaintext, encryption coins, other laboratory transcript or any feedback
  from the holder. The first never receives the current flag. The sender retains the
  first laboratory and controller record. The holder may have the whole second
  transcript.

  Require at least one test, test score at least $w$ and at least $n/8$ generations of
  \textbf{each} setting. Reject on failure. All questions and these checks are
  independent of which message is encrypted. Write $\theta$ for the generation
  settings and $r_0$ for the first answers on setting-zero generations, both padded to
  length $n$ with zeros elsewhere. All flags but not the tally are public on passage.
\item
  \textbf{Encryption.} Sample a fresh public seed $s_f$ for a $2n$-wise independent
  $F_{s_f}:\{0,1\}^n\to\{0,1\}^{k'}$. Use $2n$ uniform coefficients of a polynomial of
  degree below $2n$ in a binary field of dimension the least power of two $\ge n$.
  Embed inputs by zero extension in a binary basis, evaluate and keep $k'$
  coordinates. Interpolation at any at most $2n$ distinct points gives independent
  uniform values before projection.

  To build the field from $\mathbb{F}_2$, at dimension $h$ double by adjoining a root
  of $X^2+X+a$ for a basis element $a$ of absolute trace one.
  The trace polynomial $\sum_{i<h}X^{2^i}$ is fixed by squaring
  since $x^{2^h}=x$ (permute nonzero elements by multiplication).
  It is nonzero of degree below $2^h$, so the binary linear trace is
  onto. The map $X\mapsto X^2+X$ has kernel of size two and hence
  image the trace-zero space, proving irreducibility. Testing the basis by repeated
  squaring and the successive quadratic arithmetic take polynomial time (a constant
  number of half-size multiplications per multiplication, to logarithmic depth). For
  the $k'$-bit message $m$ form
  \[
    Y=m+F_{s_f}(r_0).
  \]
  Send the flags, releases, seed and fresh independent bitwise K encryptions of
  $(\theta,Y)$, with \textbf{no syndrome}. Retain the private data for checking and
  the stated openings.
\item
  \textbf{Decrypt or delete.} Decryption reads the fields with the secret, measures
  generation releases at the indicated settings (observable $Z$ for zero, $X$ for
  one), forms the padded zero-setting word and unmasks $Y$. No correction is required
  in the noiseless honest implementation. Deletion instead measures all generations at
  setting one, without the secret, returning a classical word $\pi$ padded by zeros on
  tests. Accept only the specified length and padding with at most $T$ disagreements
  with the first answers on setting-one generations. There is no test of the
  zero-setting answers in verification.
\end{itemize}

\smallskip
\noindent
\textbf{Common nomination.} At a public polynomial batch length $q_P\ge1$, after
seeing the public key the chooser nominates all pairs $(m_i^0,m_i^1)$, retaining
arbitrary allowed state. A fair independent bit $c$ selects the common column. Encrypt
each selected message with fresh randomness and distinct groups. Only on valid
nomination and passage of all preparations (event $V$) send the batch. Otherwise use a
common abort. Devices may share arbitrary initial entanglement across all groups and
with the exterior, independent of the fresh keys and coins, with no cross-group
output-to-input links. This is a fresh-encryption game allowing repetitions of
plaintexts, not multiple copies of a sampled ciphertext, interleaved nomination or
adaptive key exposure. Holder and chooser can be one strategy.

Until the specified endpoint all processing depending on the fresh computational
instance, including nomination, uses the finite interface above. Preparation
independent of the key need not have a circuit implementation. In particular the
honest controller can run preparations privately ahead of time; the questions and
ports do not depend on nomination. Classical data from failed paths can be filled by
defaults in a forced experiment, then the original predicates imposed. This gives the
actual substate on passage and does not condition any fresh question on passage.
The preparation test is input-free in the causal sense above. Its
outcome can reflect correlations in the initial state. The event $V$
also checks the chooser's nomination, a separate condition on whether
the batch is sent.

\begin{itemize}
\item
  \textbf{Ordinary hiding:} before disclosure, compare acceptance probabilities for an
  efficient binary test on the two columns, including aborts and joint processing of
  releases.
\item
  \textbf{Deletion:} the efficient holder may process the entire batch jointly, with
  full header access, and fix a classical certificate per group. A stop, malformed
  submission or missing certificate fails. Let $A$ mean $V$ and acceptance of the
  \textbf{entire} list. For each column retain its positive functional $\Phi_c$ on $A$
  with its actual mass. Allow disclosure of the \emph{actual} secret key,
  bit-encryption subsets, ciphertext fields, seeds, $(\theta,Y)$ openings and
  certificates, with the retained joint holder state and exterior.

  The observer becomes unrestricted as soon as the certificates are fixed. There is no
  additional disclosure of first answers, separate hash outputs, private verification
  record or private device. The requirement is
  $\tfrac{1}{2}\|\Phi_0-\Phi_1\|\le\epsilon_{\mathrm{del}}(q_P)$ negligible.
  An extra qualification must be the same efficient classical rule in
  both columns, applied by certificate time to permitted holder data,
  public records and independent labels. It can reject, for example,
  if the holder did not opt into deletion. It has no separate access to
  $c$, the selected plaintext or private verification data. Include
  this rule in the certificate producer, with rejection on failure.
  The comparison retains the original mass.
\end{itemize}

\begin{theorem}[Encryption and deletion under common nomination]\label{thm:pke}
  The algorithms satisfy both games under \S\,\ref{sec:1.1} and the stated interfaces,
  with overwhelming honest decryption and certification success in the respective
  honest runs. This holds in the normal commuting model, with sequential memory in
  \textbf{both} laboratories. In particular it is not a result requiring an array of
  independent first-side devices.
\end{theorem}

\smallskip
\noindent
\textbf{Ordinary hiding and completeness.} Replacing encrypted fields by encryptions
of zeros one bit at a time costs at most $q_P(n+k')\epsilon_P$ by \S\,\ref{sec:1.1},
including nomination, and gives a common efficient view. Compare both columns to this
view. No such replacement is claimed on the post-disclosure view. For honest
preparation take independent $(|00\rangle+|11\rangle)/\sqrt{2}$, first observables
$Z,X$, second test observables $(Z+(-1)^y X)/\sqrt{2}$ and release the other half on
generation. Here $Z,X$ are the Pauli reflections, with answer sign $(-1)^a$.
Correlators on tests are $(-1)^{xy}/\sqrt{2}$, so the win probability is $\omega$.
Matching-basis errors vanish, and the bounded-error K law decrypts every subset
correctly. Per group an upper bound on honest rejection is
\[
  p_{\mathrm{prep}}(n,s)=e^{-n/8}+2e^{-n/32}+e^{-ns^2/2}.
\]
The expected fractions are $1/2$ for tests and $1/4$ for each generation
type. Bound falling below $n/4$ tests or $n/8$ of either type by the
first two terms, then use at least $n/4$ independent tests for the last.
Indeed the centered Bernoulli log moment generating function has zero
value and derivative at zero and second derivative at most $1/4$ by
tilted variance. Integrating twice and using Markov at tilt $-4u_1$
bounds a downward deviation $u_1$ of a mean of $b_1$ independent trials
by $\exp(-2b_1u_1^2)$. Sum over groups and add implementation errors.
This honest implementation is needed only for completeness.

\subsection{A common tree and exact complementary reflections}
\label{sec:2.2}

We now prove deletion. For each column compare successive hybrids replacing a single
$Y$ by an independent uniform $k'$-bit field \textbf{still encrypted normally and
opened as sent}, until all masks are uniform. Fix one such target. Run the other
groups first with their true correlations, imposing their conditions as necessary. In
norm calculations keep separate orthogonal labels for different classical histories
with square roots of probability weights on vectors, including the inputs. Within a
single history add operators coherently. A classical label in the analysis need not be
released. At this point there is no assertion that the holder acts independently of
the target's encrypted fields.

\paragraph{Causal paths and remote effects.}
Represent the normal state by a vector, amplifying if needed. For the
unital map from a direct sum of outcome algebras, a remote element
embedded diagonally and its adjoint have zero Schwarz defects by locality.
Thus the Stinespring isometry~\cite{Stinespring} intertwines both actions
(the squared intertwining error is the defect). Restricting to one
summand gives the remote bimodule identity for each outcome. Iteration gives
the product pairing of separated path effects, also under amplification.

For fixed questions the effects of a finite local history form a tree,
with children summing to the parent for every next question. A second-side
generation has one classical child, with its release on the extension.
Each tree admits a simultaneous dilation to nested projections in a
local matrix amplification. Here is a construction. Let $V$ be the
current embedding, $P_h$ a parent projection with $V^*P_h V=E_h$.
For a chosen next question the child effects $E_i\le E_h$ give positive
contractions on the support of $E_h$ by the forms
\[
       \langle E_h^{1/2}\xi,T_i E_h^{1/2}\eta\rangle
                     =\langle\xi,E_i\eta\rangle .
\]
The bound and extension follow from positive-form Cauchy--Schwarz.
The $T_i$ sum to the support unit. They lie in the local von Neumann
algebra, for example by the strong limit of
$(E_h+\varepsilon I)^{-1/2}E_i(E_h+\varepsilon I)^{-1/2}$ on the
support (sandwich $T_i$ by the converging support contractions).
Transport by the partial isometry of $P_hV$ and fill the unused portion
of the parent with a default outcome. This gives a POVM in the corner.
Its square-root column $W$ is isometric there. On the sum of its domain
and range spaces the block matrix
\[
          \begin{pmatrix}0&W^*\\ W&I-WW^*\end{pmatrix}
\]
is unitary by multiplication. Conjugating the output coordinate
projections, assigning the spare summand to one outcome, gives the
children. Use a fresh finite ancillary coordinate and extend all earlier
projections by identities. Alternatives use the same initial embedding,
with their own unitary completions. The construction can be iterated over
the finite tree. The two local amplifications commute. It implies no
commutation of alternatives in the same laboratory.
In detail, at a fixed second transcript let $\xi$ be the projected vector and $\eta$
the extended vector including the releases. Equality of the whole first functional
gives identical Grams for $A\xi$ and $A'\eta$ as $A$ ranges over the amplified first
algebra. The resulting isometry on the cyclic subspace extended by zero intertwines
this algebra (the subspace reduces it). A remote effect can be compressed as a whole
by this contraction into its commutant. In particular a modified first operator acting
on this path is paired with the \textbf{same} remote operation as for the physical
path.

Compress each whole effect at once. Products of separate compressions
need not agree. A remote instrument can record outcomes on orthogonal
Stinespring labels. Its effects sum to identity on the extension and
at most identity on compression. With first embedding $V$, second
effect $F_g$ and joint state $\phi$, the unrestricted first functional
$\rho_g(T)=\phi((V^*TV)F_g)$ splits over completed remote outcomes
$\pi$ into positive normal $\rho_{g,\pi}$ by commutation on the extension.
Their masses sum over $g,\pi$ to one. This also covers normal memory
after certification.

\paragraph{Signed continuations.}
For $\rho=\rho_{g,\pi}$ take the inner product $\rho(A^*B)$ modulo
null vectors. Sum orthogonally over paths with square roots of question
weights, keeping mixed products within a leaf. A remote signed test gives
a Hermitian form $\nu(A^*B)$ with $-\rho\le\nu\le\rho$. Positivity of
$\rho\pm\nu$ and Cauchy--Schwarz give descent through the null space.
Polarization and the diagonal bound give a contraction. Changing a
column of norm at most one by $e$ therefore costs at most $(2+e)e$ in
full output norm by changing its two arguments separately.

\paragraph{Exact complementary reflection.}

In each first history corner let $Z,X$ now denote its actual two reflections, with
projections $Z_a,X_a$ for signs $(-1)^a$. Set
\[
  \begin{gathered}
    u=\alpha=2^{-23},\quad D=(ZX+XZ)/2,\quad J=1_{\{|D|>u\}},\quad G=I-J,\\
    \Delta_e=\frac{\sqrt{2}-\sqrt{1+\sqrt{1-u^2}}}{4}>2^{-51}.
  \end{gathered}
\]
The unit is the parent corner unit. Both alternatives commute with $D$. For the
commuting-opposite test reflections $B_0,B_1$, the square of $Z(B_0+B_1)+X(B_0-B_1)$
is $4I-[Z,X][B_0,B_1]$. Since $|[Z,X]|^2=4(I-D^2)$ and $\|[B_0,B_1]\|\le2$, the win
effect (half the identity plus one eighth of the unsquared operator) is at most
$\omega I-\Delta_e J$ by restriction to the two sectors. Rationalization gives
$\Delta_e\ge u^2/(16\sqrt{2})\ge u^2/24>2^{-51}$.

We need an \textbf{exact exchange} $X'$ anticommuting with $Z$ and commuting with $J$.
On $G$ take
\[
  X'=(X-DZ)(I-D^2)^{-1/2}.
\]
The numerator anticommutes with $Z$ and squares to $I-D^2$. The norm difference from
$X$ on $G$ is at most $u+1-\sqrt{1-u^2}\le2u$. On $J$ use a local doubling: in two
copies take $(Z,X)$ and $(-Z,-X)$, with the initial ancillary label zero; the exchange
on $J$ swaps copies. Use the good-sector formula on the doubled good part. This can be
done at each depth with a new ancilla, taking the direct sum of the original
continuation and a trivial continuation on unused copy-one children before the next
doubling. Earlier tree operators extend by identities. Choices of operators at a given
depth are in the respective current history corners. At identity insertions every
physical branch is unchanged. In what follows all operator estimates are on the whole
enlarged space, not just the original copies.

\subsection{Ordered coefficients with a hidden-header estimate}
\label{sec:2.3}

Call a setting-zero generation a mark. At each mark insert, immediately
\textbf{before} the first answer projection, the operator
\begin{equation}
  (G+zJ)(X'_{\pi_i}+vX'_{1-\pi_i}),\qquad X'_b=(I+(-1)^bX')/2,
  \tag{D1}\label{eq:D1}
\end{equation}
where $\pi_i$ indexes the certificate answer of that slot. Use chronological order,
each next corner determined by the actual question/answer prefix. This is a polynomial
indexed by the \textbf{final} classical path, not an instruction to a laboratory.
Write $U(z,v)=\sum_{i,j}z^iv^j U_{ij}$ for the resulting all-accepted vector column.
At $(1,1)$ it is physical. Every field used by the holder on a row is still computed
from the answers labelling that row. When the certificate is produced from zero
encryptions in place of the $H_{\mathrm{enc}}=n+k'$ header bits, call this the
hidden-header column. Use this auxiliary case only to estimate an efficiently
comparable scalar; no final observer is run in the computational comparison.

At $v=1$ summing the two complementary projections removes all certificate dependence
from the insertion. Drop remote restrictions and sum unrestricted outcomes. Tilt each
test in squared norm by $1+s(1_{\mathrm{win}}-w)+s^2$, at least
$\exp(s(1_{\mathrm{win}}-w))$ by the exponential series. Their product dominates one
on passage. At $|z|^2=1+2s\Delta_e$ the excess on marks is $2s\Delta_e J$ with
probability $1/4$, cancelling the test loss $s\Delta_e J$ with probability $1/2$. The
same $J$ is used since the first side is blind to the flag. Backwards induction
through the two histories, bounding the future by a scalar times each parent and
averaging the fresh questions, bounds the squared norm by $(1+s^2)^n$. Thus, by
Parseval on that circle and Cauchy--Schwarz,
\begin{equation}
  \begin{gathered}
    \left\|\sum_{i>\alpha n}\sum_j U_{ij}\right\| \le\sqrt{n+1}\,e^{-nB_e/2},\\
    B_e=\alpha\log(1+2s\Delta_e)-\log(1+s^2)>0.
  \end{gathered}
  \tag{D2}\label{eq:D2}
\end{equation}
Indeed $\log(1+x)\ge x/(1+x)$ for $x\ge0$ gives $B_e>\alpha s2^{-51}-s^2=15s^2$. Logs
in exponential estimates are natural. This bound sums \textbf{all} mismatch degrees at
one before removing the large spectral degrees.

For the hidden header fix flags, second data and certificate outcome before averaging
the fresh first generation settings. This is legitimate with passage temporarily
forced: even joint processing with other groups, the public seed and encrypted zeros
is a remote instrument with no target first input. Its outcome effect is used on the
whole path and summed after the first-side estimate. Drop first score and count
restrictions, penalize each checked disagreement by $1/2$ in squared norm, and
compensate by $2^T$. At $|z|^2=1/2, |v|^2=3/2$, write $P=X_{1-\pi_i}$ and
$P'=X'_{1-\pi_i}$. Summing actual answers and averaging the two generation settings
gives the one-step bound
\[
  \tfrac{1}{2}(G+J/2)(I+P'/2)+\tfrac{1}{2}(I-P/2)\le(1+u/4)I.
\]
On $G$ use $\|(P'-P)G\|\le u$; on $J$ the two terms cost at most $3/8$ and $1/2$. Sum
first test answers freely and induct backwards, then sum the original remote effects.
Parseval on both circles yields
\begin{equation}
  \begin{aligned}
    \sum_{i,j}2^{-i}(3/2)^j\|U_{ij}\|^2&\le 2^T e^{un/4},\\
    \sum_{i\le\alpha n,\ j>n/1024}\|U_{ij}\|^2&\le2^{T+\alpha n}e^{un/4}(3/2)^{-n/1024}\le e^{-n/4096}.
  \end{aligned}
  \tag{D3}\label{eq:D3}
\end{equation}
Use $\log2<7/10$, $\log(3/2)\ge1/3$ and $(\tau+\alpha)7/10+u/4+1/4096<1/3072$. On the
two unit circles the hidden-header coefficient squares sum to at most one: the
insertions are unitary in their respective corners and at fixed remote outcome the
unrestricted first column is contractive. No sum of worst-case bounds over all
certificates was taken.

\subsection{A filter with polynomial comparison cost}
\label{sec:2.4}

For the proof only choose a fixed positive integer $d_{\rm pr}$ and put $a=d_{\rm pr}s_0$. Work
separately on each schedule with $m_*\ge n/8$ marks (otherwise the accepted column is
zero). On a vector of formal mismatch bits $e\in\{0,1\}^{m_*}$ put $j=|e|$,
$t(e)=1-2j/m_*$ and
\begin{equation}
  \begin{aligned}
    f(e)&=\sum_{i=a}^{2a}\binom{2a}{i}t(e)^{2i}(1-t(e)^2)^{2a-i}\\
        &=\sum_{S\subseteq[m_*]} w_S (-1)^{\sum_{i\in S}e_i}.
  \end{aligned}
  \tag{D4}\label{eq:D4}
\end{equation}
The $w_S$ are normalized Walsh coefficients (expectations with the uniform signs).
This function lies in $[0,1]$ and depends only on $j$. If $j\le n/1024$, then
$1-t^2\le4j/m_*\le1/32$, so $1-f(e)\le4^a(1/32)^a=8^{-a}$. Moreover
\begin{equation}
  \begin{gathered}
    \sum_S|w_S|\le 3^{2a},\\
    \sum_S |w_S|^2=\mathbb{E}_e f(e)^2\le 16^a\mathbb{E}_e t(e)^{4a}\le(16a/m_*)^{2a}.
  \end{gathered}
  \tag{D5}\label{eq:D5}
\end{equation}
For the first inequality use convolution under symmetric difference: the absolute
coefficient sums of $t$ and $1-t^2$ are at most one and two. For the second,
$f(e)\le4^a t(e)^{2a}$. In the moment of the sum of $m_*$ independent fair signs, only
tuples admitting a pairing survive; at most $(4a)^{2a}$ pairings and $m_*^{2a}$
assignments suffice before division by $m_*^{4a}$.

Define the retained column $U_R$ by keeping $i\le\alpha n$, multiplying $U_{ij}$ on
each schedule by the value of \eqref{eq:D4} for weight $j$, and summing at one. On a
schedule $j>m_*$ has zero coefficient. In the hidden-header experiment \eqref{eq:D2},
\eqref{eq:D3}, the two-unit-circle bound and Cauchy--Schwarz over at most $(n+1)^2$
coefficients give
\begin{equation}
  \|U(1,1)-U_R\|\le e_0=\sqrt{n+1}e^{-nB_e/2}+(n+1)(8^{-a}+e^{-n/8192}).
  \tag{D6}\label{eq:D6}
\end{equation}
The schedule dependence here acts diagonally on orthogonal classical labels. The
high-$i$ part was evaluated first at $v=1$.

At fixed $|z|=1$ the filtered mismatch sum has a useful \textbf{signed} form. Expand
$X'_{\pi_i+e_i}=(I+(-1)^{\pi_i+e_i}X')/2$ at each mark. Taking $X'$ exactly on $S$ in
this ordered product gives coefficient
\[
  2^{-m_*}\sum_e f(e)(-1)^{\sum_{i\in S}(e_i+\pi_i)}=w_S(-1)^{\sum_{i\in S}\pi_i},
\]
using the certificate restricted to the marks in their order. The remaining path has
just $(G+zJ)(X')^{1_{i\in S}}$ before the actual answer on each mark. It uses
\textbf{no} certificate bit. Each such unrestricted first column, including all first
answers, has norm at most one by unitarity before the projections. Extracting one
$z$-coefficient can be done by the discrete Fourier formula on $n+1$ roots of unity,
of absolute weight one since the degree is at most $n$. Keeping and summing up to
$\alpha n$ costs at most $n+1$. Including the unmodified column, the absolute sum of
weights for the residual is bounded by
\[
  C_0=1+(n+1)3^{2a}.
\]

\paragraph{Scalar transfer to the real header.}
For the real mask and also for the
uniform mask we claim, with the actual encryption of the target fields,
\begin{equation}
  \|U(1,1)-U_R\|\le E=\sqrt{e_0^2+2C_0^2 H_{\mathrm{enc}}\epsilon_P}.
  \tag{D7}\label{eq:D7}
\end{equation}
Expand the \textbf{squared} norm into pairs of the signed terms. Fix the schedule
(questions and flags), the two term indices and all key-independent classical path
labels, including the actual answers for computing fields. On this block the common
remote effect is the following signed test: run nomination, the batch encryption with
these records, and the holder through fixing all certificates, including
any permitted qualification as part of that same instrument. Evaluate the
verification and validity indicators times the two certificate parities. A term with
no sign uses parity sign $+1$. Stop or refusal gives zero when it would fail.

The test is efficient on the given finite wires: the two subsets are just $O(n)$-bit
classical descriptions; no synthesis of a first operator, a complex weight or a
release by the test is needed. No disclosure or post-certificate distinguishing
operation occurs in this scalar. Rescaling from $[-1,1]$ to $[0,1]$ and applying
\S\,\ref{sec:1.1} bit by bit shows that the difference of its averaged effects for
true versus zero target encryptions has norm at most $2H_{\mathrm{enc}}\epsilon_P$.
Other fields, including ones under the same public key, can be encrypted by the test.
A field may depend on a nomination made \textbf{after} the key; neither the nominated
pair nor the certificate is being fixed as independent advice.

For clarity, on a common row the mixed inner product after a certificate outcome is
the pairing of the two sign-free input vectors with its outcome effect, multiplied by
the two signs. Classical histories are dephased, so no different record enters this
pairing on the other side. The first vectors and their extensions before the test are
independent of the new key and have no certificate dependence. Thus the wire norm
bound, with multiplicity, multiplies just their two norms. Sum over common records by
Cauchy--Schwarz: each sign-free unrestricted path column is contractive, with the true
second-path and other preparation weights. The indices and absolute weights can be
fixed \textbf{conditional on the question schedule} before this step (the unrestricted
norm bound holds at fixed questions); average those schedules at the end. The absolute
pair weights cost at most $C_0^2$.

This proves \eqref{eq:D7} without preparing a mixed-term vector as circuit advice,
without copying an unknown state and without applying a computational comparison to an
unrestricted observer. The comparison can be made on purifying columns of the actual
certificate instrument, retaining keys and coins as classical labels: recording
independent key/coin labels does not change the squared norm. It therefore bounds the
norm error \emph{before} tracing out the holder's private memory or revealing the true
classical openings.

\subsection{A small row for every fixed data word}
\label{sec:2.5}

Fix questions, second data and a certificate. For $|z|=1$ write $B_{S,r}$ for the
\textbf{first-side} sign-free column just described, restricted to histories with
padded data word $r_0=r$, with no remote effect included. For $S\ne S'$,
\begin{equation}
  B_{S,r} B_{S',r}^*=0.
  \tag{D8}\label{eq:D8}
\end{equation}
Indeed in a block entry compare two first histories. Until the first differing answer
or differing insertion, the common prefix times its adjoint is the current parent
projection: a corner unitary followed by an answer projection maps onto that child,
inductively. If an answer first differs with the same insertion, the children are
orthogonal. At the first differing insertion the mark answer $b$ is common because $r$
is fixed, and the middle product is $Z_b(G+zJ)X'(G+\bar{z}J)Z_b=Z_bX'Z_b=0$.
Subsequent factors multiply a zero. Deleting restricted leaf rows does not affect this
argument. The order in \eqref{eq:D8} matters; there is no assertion about a tensor
product of input qubits shared by different words.

Let $A_{h,\pi}$ denote the first operator on a history $h$ after the signed sum and
spectral coefficient extraction. For the permitted first leaves (counts, passage and
certificate check at this fixed $\pi$) put
\[
  H_{r,\pi}=\sum_{h:\,r_0(h)=r,\ h\ \mathrm{permitted}} A_{h,\pi}^* A_{h,\pi}.
\]
These positive operators include \textbf{neither} the mask equation \textbf{nor} the
remote certificate effect. At fixed $\pi$ they are independent of $s_f$. For one $r$
the column with coefficients $c_S=w_S(-1)^{\sum_{i\in S}\pi_i}$ has product with its
adjoint bounded by $\sum_S|w_S|^2 I$, by \eqref{eq:D8}. For the whole column over $r$
use the absolute sum in \eqref{eq:D5}. Taking $z$ coefficients costs at most $n+1$ in
norm in either estimate. Hence
\begin{equation}
  \begin{aligned}
    \sum_r H_{r,\pi}&\le K_0 I, & H_{r,\pi}&\le \epsilon_0 I,\\
    K_0&=(n+1)^2 3^{4a}, & \epsilon_0&=(n+1)^2(128a/n)^{2a}.
  \end{aligned}
  \tag{D9}\label{eq:D9}
\end{equation}
These are operator bounds on the first algebra before it is evaluated on the extended
vector. When a certificate depends on the public seed we cannot just fix that
certificate and average a two-wise hash as if independent.

\subsection{Extraction with a seed-dependent certificate}
\label{sec:2.6}

For a nonzero character index $z'\in\mathbb{F}_2^{k'}$, let $d=n$ and
\[
  M_{s_f,\pi}=\sum_r(-1)^{z'\cdot F_{s_f}(r)}H_{r,\pi}.
\]
For each fixed $\pi$,
\begin{equation}
  \left\|\mathbb{E}_{s_f} M_{s_f,\pi}^{2d}\right\| \le (2d)^{2d} d! (K_0\epsilon_0)^d.
  \tag{D10}\label{eq:D10}
\end{equation}
Here is the noncommuting moment calculation. Distinct signs in each word of length
$2d$ are independent, so only partitions of positions into equal-label classes of even
sizes survive. For one such partition first allow arbitrary labels, not necessarily
distinct, on its classes. Reading the operator word from right to left, open a class
by the column $(H_{r,\pi})_r$, close it by the row, and at an intermediate occurrence
act diagonally with the label in that register. Permute registers as necessary; each
such permutation is isometric. This is exactly the sum of the ordered products: each
opened register is summed once, and none of the operators on the original space has
been interchanged. The row and column norms are each at most $\sqrt{K_0\epsilon_0}$
because $\sum_r H_{r,\pi}^2\le\epsilon_0\sum_r H_{r,\pi}$. Intermediate occurrences
cost at most $\epsilon_0$.

To enforce distinct labels between classes, sum over permutations of the classes with
the sign of the permutation, identifying classes along each cycle. The signed sum on
the stabilizer of a fixed labelling is one for distinct labels and zero otherwise
(pair by a transposition of a repeated label). Every merged partition still has even
sizes. For $j\le d$ resulting classes its bound is
$(K_0\epsilon_0)^j\epsilon_0^{2d-2j}\le(K_0\epsilon_0)^d$ since eventually
$\epsilon_0\le K_0$. Counting at most $(2d)^{2d}$ partitions and $d!$ permutations
proves \eqref{eq:D10}.

Fix the questions, second path and other key-independent preparation labels with their
true weights. Feed the remote process the fields for a \textbf{proposed} target $Y$
and the actual fixed settings, generating all encryptions and openings from those
values. With the proposed value it needs no further first data from the target, except
the first-leaf restrictions already in $H_{r,\pi}$. Include all other groups'
conditions as remote restrictions. The target certificate branches give normal
functionals $\rho_{s_f,\pi}$ on the first algebra (dependence on the proposed $Y$
suppressed) whose sum is dominated by the same prior $\rho_*$ independent of $s_f$.
Indeed complete all stops and sum unrestricted remote effects first. The other pass
conditions, key and nomination labels may be handled within that remote instrument.

A final signed contraction including the real \textbf{disclosed} fields, keys, subset
coins and any private remote state gives on each branch a functional between
$\pm\rho_{s_f,\pi}$. Its absolute pairing with $M_{s_f,\pi}$ is bounded by
$\rho_{s_f,\pi}(|M_{s_f,\pi}|)$, by separating positive and negative parts. In
particular the test need not be efficient. For a normalized prior, H{\"o}lder on the
spectral measures with their joint outcome weights gives
\[
  \begin{aligned}
    \mathbb{E}_{s_f}\sum_\pi\rho_{s_f,\pi}(|M_{s_f,\pi}|) &\le\left(\sum_\pi\rho_*(\mathbb{E}_{s_f}M_{s_f,\pi}^{2d})\right)^{1/(2d)}\\
    &\le 2^{n/(2d)} ((2d)^{2d}d!)^{1/(2d)}\sqrt{K_0\epsilon_0}.
  \end{aligned}
\]
The first step uses total mass at most one and domination on positive powers. There
are at most $2^n$ certificate words. For smaller prior mass scale the bound linearly
by normalization. The high moment, not a claim of conditional independence, is what
pays for a certificate chosen \emph{after} the seed.

Now sum proposed values and impose the mask equation exactly once by
\[
  1_{Y=m+F_{s_f}(r)}=2^{-k'}\sum_{z'}(-1)^{z'\cdot(Y+m)}(-1)^{z'\cdot F_{s_f}(r)}.
\]
The first sign can be applied on the remote classical nomination branch. The constant
character gives exactly the retained-column uniform-$Y$ experiment, including its
genuine openings. The proposed values cancel the normalization and there are fewer
than $2^{k'}$ remaining characters. Sum the original branch weights, of total at most
one. Since $((2n)^{2n}n!)^{1/(2n)}\le 2n^2$, \eqref{eq:D9} gives a half-distance bound
for this retained-column comparison of
\begin{equation}
  e_{\mathrm{ext}}=2n^2(n+1)^2\,2^{k'+1/2}(1152a/n)^a.
  \tag{D11}\label{eq:D11}
\end{equation}
The final test is on the allowed remote output algebra, \textbf{not} the private
history labels. Classical histories are summed as separate squares to obtain the
$H_{r,\pi}$ used here. In particular nothing has identified two different first
records at the level of a coherent amplitude.

Returning to the actual columns costs at most $(2+E)E/2$ in half distance on each side
by \eqref{eq:D7}: the physical column has norm at most one and the other norm at most
$1+E$, so change the ket and bra separately. Restriction to the allowed output algebra
and any further common normal processing are contractive. Replace each target once per
column, with arbitrary initial entanglement but fresh isolated groups, using the
maximum per-bit comparison size needed over targets. The experiment with all $Y$
uniform is common. This proves
\begin{equation}
  \tfrac{1}{2}\|\Phi_0-\Phi_1\|\le\epsilon_{\mathrm{del}}(q_P) :=2q_P\big((2+E)E+e_{\mathrm{ext}}\big).
  \tag{D12}\label{eq:D12}
\end{equation}
More precisely \eqref{eq:D12} is a family of upper bounds, one for each proof constant
$d_{\rm pr}$; one can take their infimum over valid estimates, or use the actual supremal
distance at the given circuit size bounded by each. For any fixed sufficiently large
$d_{\rm pr}$, $\log_2(n/(1152d_{\rm pr}s_0))\ge2s_0$ eventually, so
$\log_2 e_{\mathrm{ext}}\le O(\log n)+(1-2d_{\rm pr})s_0^2$. For any desired inverse power,
take $d_{\rm pr}$ large enough to absorb the polynomial batch and $(n+1)8^{-d_{\rm pr}s_0}$ in
\eqref{eq:D6}. The multiplier of $\epsilon_P$ in \eqref{eq:D7} remains polynomial for
that \textbf{fixed} $d_{\rm pr}$, so its square root is negligible by qualitative hardness.
The algorithms do not use $d_{\rm pr}$. This proves negligibility uniformly for each
polynomial test-size and list bound, including on small accepted mass.\qed

This theorem concerns hiding and certified deletion, not a general two-receiver
decision guarantee after key disclosure. The latter is not used for transfer,
computation or the erasure option.

\section{Two classical checks, with different secrecy requirements}
\label{sec:3}

Both compilers reuse the first check. Use XOR for bit sums, ceilings
for required counts, floors for budgets and natural logs in exponents
unless marked. Fix polynomial caps before use, draw fresh coins per
commitment and reject extra fields, out-of-range challenges and
additional opening attempts.

\subsection{Repeated openings of linear forms}
\label{sec:3.1}

For each adaptive public affine claim we need a single assignment
across checks and privacy beyond the disclosed value. Reduce to a
constant and distinct variables. We extend the paired sums and common
challenge of Cr\'epeau, van de Graaf and Tapp's binary-commitment XOR
(BCX) method~\cite[pp.~112--113]{CGT95} with a spending budget,
majority assignment, output-packet receipt
law, and final opening proof.

\paragraph{Parity and spending lemma.}
Use elementary commitments with the opening properties below.
\begin{itemize}
\item
  Let $l=16\lambda$. Let $F$ bound the total number of individual affine assertions,
  including those involving new bits registered later. For each new bit $x$, make
  $P=8l(F+1)$ pairs of elementary commitments, using an independent fair bit $r$ for
  each pair, to $(r,r+x)$. Label each pair and keep its openings. A registration is
  complete before any challenge involving it. In an extraction experiment with fixed
  elementary bits the value assigned at registration is the \textbf{majority} of the
  $P$ pair sums, ties to zero.
\item
  The claimed value must be fixed first. Subtract the public constant. Check an empty
  subset directly. Otherwise repeat $l$ times. For each variable involved the verifier
  chooses one as yet unused pair of that variable, independently uniformly, and sends
  the indices. The prover sends the two sums of the left and of the right entries over
  the selected pairs. Check that their sum is the claim. The verifier sends a fresh
  fair bit and requires opening all the selected entries on that side, checking the
  indicated sum. Burn \textbf{both} sides of those pairs forever. A malicious verifier
  must also respect disjointness. Failure ends the protocol. A polynomially bounded
  rejection sampler for uniform indices has negligible total failure (use the next
  power of two and $2\lambda$ trials); count this in the error bounds.
\end{itemize}

\smallskip
\noindent
\textbf{Consistency.} Suppose every elementary commitment has a fixed extracted bit
agreeing with any successful opening, even if it has no valid opening. At most $P/8$
pairs of a variable have been spent. Among unused pairs the probability of disagreeing
with the original majority is at most $4/7$. Conditional on any past, for the
independent fresh indices the probability that the XOR of the sampled pair sums equals
the XOR of the assigned bits is
\[
  \tfrac{1}{2}(1+\prod_j (1-2p_j))\ge 3/7,
\]
where $p_j\le4/7$ are the disagreement probabilities. A negative product has magnitude
at most $1/7$. For a false assertion, on at least this probability the two purported
sums cannot \textbf{both} be opened. At the fresh challenge, at most one can succeed.
This uses only classical messages fixed before the next random choice. The probability
of accepting any false assertion is at most $F(1-3/14)^l$ plus elementary errors. No
inference that the pairs are all consistent, or that a special test position must be
typical, is needed.

\smallskip
\noindent
\textbf{Privacy.} With value-independent receipts and openings available
on demand, sample the two sums as a fair bit and that bit plus the claim.
For either side chosen even after seeing both sums, sample the opened vector
uniformly subject to its indicated sum. Translation by the true bit vector
bijects the parity classes. Each unused split is still fresh since both
entries of every selected pair are retired. This proves equality on
adaptive prefixes, including partial checks, invalid challenges and stops.

\smallskip
\noindent
\textbf{K realization in transfer.} Use \S\,\ref{sec:1.1} K commitments. With the LWE
K and its secret, the consistency hypothesis holds by rounding. In the other
direction, for each fixed K, replacing an honest elementary receipt by an independent
uniform ciphertext costs at most $\delta(K)$, \textbf{even accounting for later
openings} in the following analytical comparison. For a fixed bit the real joint law
can be sampled as the real receipt followed by a conditional distribution of opening
coins given the receipt and the bit; extend this kernel arbitrarily on zero mass. Keep
that same kernel after uniformizing the receipt. The distance for the whole pair is
still at most $\delta(K)$.

Do this independently for the elementary commitments, but invoke the kernels only for
requested openings. Once receipts are uniform the parity sampler above can therefore
be followed by the respective opening kernels. The same comparison works for ordinary
individual K commitments opened in full. A union bound costs the number of commitments
times $\delta(K)$, integrated on the completed setup mass as in \S\,\ref{sec:1.4}. The
bounded forcing machine does not change which K's enter its second stage.

This \textbf{is not} an efficient equivocation algorithm. It is only a distance proof
between executions in which the actual efficient simulators can make honest
commitments and proofs on their own true strings. The analytical kernels can also be
used on intervening public claims, without asserting validity of a proof on a false
statement. All these equalities concern classical sampling followed by arbitrary
channels on the samples, so apply to a verifier with quantum private memory.

\subsection{A single hidden predicate of D openings}
\label{sec:3.2}

Bob will assert that there exist \textbf{valid openings of all} his D commitments
satisfying a public Boolean circuit. The assertion will use the public audit sample,
not any sender-private test record. The following direct circuit proof adapts the three-view MPC-in-the-head paradigm
of Ishai, Kushilevitz, Ostrovsky and Sahai~\cite{IKOS07} and the binary
multiplication gate equation of Giacomelli, Madsen and Orlandi (ZKBoo)~\cite{GMO16},
instantiated with H from \S\,\ref{sec:1.3} together with fresh masks on XOR gates,
separate commitments, a duplicated two-bit challenge, and finite-circuit quantum
simulation without Fiat--Shamir. This avoids any reliance on an external quantum
zero-knowledge compiler. Use a fixed polynomial-size XOR/AND circuit with fixed public input and
constant wires, private input wires, and a required final output of one. Negations can
use XOR with one. Every gate has a new output wire.

Alice sends a fresh H offset. Repeat $\lambda$ times \textbf{sequentially}, with new
commitment randomness and shares. In one repetition:

\begin{enumerate}
\item
  Using an accepting computation, assign each wire $x$ an independent uniform triple
  $(x_0,x_1,x_2)$ of XOR sum $x$; indices are cyclic mod 3. For $z=x+y$ set
  $f_i=x_i+y_i$. For $z=xy$ set $f_i=x_i y_i+x_i y_{i+1}+x_{i+1}y_i$. Then
  $\sum_i f_i$ is the correct output in each case. At each gate choose a fresh uniform
  solution $(r_0,r_1,r_2)$ to $z_i=f_i+r_i+r_{i+1}$ for all $i$. The image of
  $(r_i)\mapsto(r_i+r_{i+1})$ is the even parity space with kernel the all-equal
  triples. Commit with H to every share and every mask.
\item
  Alice sends two fair bits interpreted as $0,1,2,3$. Use index $i$ equal to the
  challenge for the first three, and $0$ for challenge 3. Open all shares of every
  publicly constrained wire, checking its value, shares $i,i+1$ of every other wire,
  and masks $r_i,r_{i+1}$ at each gate. Check every indicated local equation and every
  opening. Reject and stop on failure.
\end{enumerate}

Except on the bad offset event of probability $S^2/2^L$ in \S\,\ref{sec:1.3}, the
first message fixes the bits of all possible successful openings. Success for all
indices would yield a valid computation by summing the three equations. A false
instance therefore has acceptance mass at most $S^2/2^L+(3/4)^\lambda$, also against
arbitrary normal provers. The two-bit duplication of index zero is just to give a
convenient exact rewinding probability. With a D rounder, if the rounded string fails
the predicate, the public assertion is false. No extraction of a witness from the
proof conversation is used.

\smallskip
\noindent
\textbf{Computational simulation.} For a guessed two-bit challenge prepare only the
bits to be shown, setting hidden bits to zero, and use fresh H commitments. The
indicated two shares per private wire are independent fair bits; publicly constrained
wires have independent triples uniform subject to their values. The indicated mask
pair of each gate is uniform subject to its one equation, independently conditional on
these shares. These laws follow from the one-dimensional kernel, and are exactly the
revealed-bit marginals in the honest computation. They are defined even without a
witness. A malformed challenge uses a fixed internal value and a separate stop flag,
with no actual response. On the successful guess respond as prescribed.

Here the same full response and adjoint access covers the verifier's two-bit
challenge, including its retained private work. Let $U$ implement a coherent
uniform guess, this first message, and the verifier through its challenge.
The embedding $V$ inserts the fresh zero work, $Q=UV$, $P$ is guess-match and
$A=PQ$. Then $\|A^*A-I/4\|\le\eta$ for negligible $\eta$: with the guess fixed, the
response test for its value is computationally unchanged on replacing \textbf{all}
fresh H bits by commitments to zeros, one bit at a time. In that comparison the first
message is independent of the guess and the mean match probability is exactly $1/4$.
This argument bounds the effect for every input state by the fresh-advice convention,
for each fixed public instance, offset and prefix. No response openings are needed by
this test. Apply the unitary reflections $(2QQ^*-I)(I-2P)$ to $Q$ before testing the
projection. For $G=A^*A$ the two projected operators after the reflections are
\[
  A(3I-4G),\qquad (I-P)Q(I-4G).
\]
The first differs from $2A$ by at most $4\eta$ in norm, the second has norm at most
$4\eta$. Implement $2QQ^*-I$ by $U(2VV^*-I)U^*$, never reflecting about a private
input state. On failure take a fixed stop action. The simulated map differs from four
times the successful-guess \textbf{submap} by $O(\eta)$ in full functional norm by
changing ket and bra separately. As in \S\,\ref{sec:1.2}, keep copies implementing
classical channels and discard them at the correct endpoint. In particular the
measured challenge and the guess are classical labels on the comparison submap.

On a true statement one can replace the zero bits on \emph{unopened} commitments in
that submap by the real hidden bits. For each fixed guess generate an honest
computation with the same distribution of revealed bits, test the guess match and
continue only there. The changed bits are never needed for an opening; H hiding
applies with all other work generated by the efficient test. Multiplication by four
costs only a constant. With honest first messages the guess is independent, so four
times the matched submap is the real round, including on a malformed challenge.

Hybridize over repetitions with actual bounded efficient continuations, \textbf{not} a
product of scaled, trace-increasing maps. A witness and other private classical data
can be included in the efficient comparison independently of the fresh H instances.
This proves computational simulation against the specified finite verifier interface.
The simulator itself needs no witness and is a total circuit even on false statements.
We use this fact \textbf{after} simulating true proofs and \textbf{before} changing D
commitments. No indistinguishability on a false instance is assumed.

\section{The ordered estimate used for transfer and for private communication}
\label{sec:4}

Here a fresh matrix follows the early instrument. The hypothesis is
statistical, supplied by Section~\ref{sec:1} on Bob's side or by private
random questions alone.

\subsection{Experiment}
\label{sec:4.1}

Use the preparation of \S\,\ref{sec:2}, now with test threshold $w=\omega-2^{-20}$, at
least one test and $n/8$ generations of each setting. Denote a first setting and
answer by $x_j,a_j$. For $b=0,1$ write $a^{(b)}$ for the length-$n$ word equal to
$a_j$ at generations with $x_j=b$, zero elsewhere. Allow an arbitrary normal remote
instrument receiving the releases, flags and second record, \textbf{before} it has any
other target first information except a forced pass. Its output contains $d\in\{0,1\}$
and a padded word $p$. It can retain a system of arbitrary dimension. Other isolated
groups, their entire first records and an exterior can be included on the remote side.
Its actual $d$ may also be prescribed in advance. Impose these conditions on the
substate:

\begin{itemize}
\item
  the first counts and test requirement pass;
\item
  there are at most $\tau n$ errors $a_j\ne p_j$ on generations $x_j=d$, where
  $\tau=2^{-62}$.
\end{itemize}

The target raw word is $r=a^{(1-d)}$. All generation settings can now be public. The
following hold uniformly on this substate, not conditional on its mass:

\begin{enumerate}
  \renewcommand{\labelenumi}{(\theenumi)}
\item\label{item:guess}
  Even a remote normal procedure now told the settings guesses $r$ with success mass
  at most
  \[
    \epsilon_{\mathrm{row}}=K_* e^{-nh}+(2+e_n)e_n.
  \]
\item
  Let $u$ be any additional at-most-$s$-bit classical function of the first leaf,
  fixed for each early branch independently of a new random matrix $L$; it can use
  other independent coins and all the settings. Even with $u$ public, $Lr$, for a
  fresh fair $k\times n$ binary matrix $L$, can be replaced by a uniform independent
  $k$-bit string, keeping $L$, at half distance at most
  \[
    \epsilon_{\mathrm{hash}}(s,k)=(2+e_n)e_n+2^{s+k}K_*e^{-nh/2}.
  \]
\end{enumerate}

A fixed-length padding or a prescribed fixed list of coordinates conditional on the
earlier labels is understood. In (\ref{item:guess}) no further first answers or their
functions are given out. For both claims extra leaf restrictions can be imposed for
fixed early outcome and questions before the final operation, independent of the fresh
seed; the guesses in (\ref{item:guess}) still cannot depend on a further first
disclosure. The constants are
\[
  \begin{aligned}
    t&=2^{-12},\quad \Delta=(\sqrt{2}-\sqrt{8/5})/4>37/1000,\\
    B&=\log(1+t\Delta)/64-\log(1+t(\omega-w+t)/2)>0,\\
    e_n&=\sqrt{n+1}\exp(-nB/2)+(n+1)2^{\tau n/2}(3/2)^{-n/8192},\\
    K_*&=(n+1)^4,\qquad h=\log(40/37)/64-\log(4)/4096>0.0008 .
  \end{aligned}
\]
These deliberately loose constants follow from $\log(1+a)\ge a/(1+a)$,
$\log(1+a)\le a$ for $a\ge0$, $\log 2<7/10$ and $\log(3/2)\ge1/3$. In particular the
first bound and the second for $s+k\le2^{-15}n$ are $\exp(-\Omega(n))$.

\subsection{History representation}
\label{sec:4.2}

Use Section~\ref{sec:2.2} with the whole early outcome (including
$d,p$) as remote label. Suppress first restrictions when forming the
unrestricted functional, then apply it to the modified first squares.
This representation grants no equipment access to the simulator.

In each first-history corner write $A_0,A_1$ for the current reflections with outcomes
of sign $(-1)^a$ and $P_a^x$ for their projections. Put
\[
  C=(A_0A_1+A_1A_0)/2,\qquad J=1_{\{|C|>4/5\}},\qquad H=I-J.
\]
Both alternatives commute with $C$. On $H$,
$P_a^{1-d}P_p^d P_a^{1-d}\le(9/10) P_a^{1-d}$: compression of the other reflection is
the signed $C$ in this subspace. For commuting opposite test observables $B_0,B_1$
(commuting with the first, not necessarily with each other), squaring the CHSH
operator gives $4I-[A_0,A_1][B_0,B_1]$. Use $|[A_0,A_1]|^2=4(I-C^2)$ and the other
commutator norm at most two. The win effect is $I/2$ plus the CHSH operator divided by
eight, hence at most $\omega I-\Delta J$. This bound is valid at each pair of
histories. Not seeing the flag on the first side is what gives the \textbf{same} $J$
on a generation.

\subsection{Two tails and a row}
\label{sec:4.3}

\paragraph{Ordered tail and row lemma.}
We give the argument also for Section~\ref{sec:amplify}. Write
$F(z)=I-R+zR$ for a positive contraction $R$ in the current first
corner commuting with both alternatives. Assume the test win effect is
at most $\omega I-\kappa R$ with $\kappa>0$. Use the same first alternatives on a
generation. The first application takes $R=J$, $\kappa=\Delta$.
In chronological order, just before each first generation answer insert
\[
 F(z)\begin{cases}
 P^d_{p_j}+vP^d_{1-p_j} & x_j\ne d,\\
 I &x_j=d .
 \end{cases}
\]
The earliest factor acts first, on the right. The early outcome indexes
paths analytically. It sends no instruction to the first lab. Let
$V(z,v)=\sum_{i,j}V_{ij}z^iv^j$ be the permitted column with the weights
of Section~\ref{sec:2.2}. At $(1,1)$ it is physical. Keep the sum $V_*$
over $i\le n/64$, $j\le n/4096$, evaluated at one.

Use squared-norm bounds backwards from the empty suffix of cost one.
In each parent corner sandwich the scalar bound times each child unit
by its projection and insertion, then sum children and fresh questions
with their weights. This proves the next suffix bound by the one-step
inequality. No projections at different times need commute.

\paragraph{Spectral degree.}
Set $v=1$ first, summing \emph{all} mismatch degrees. The insertions
lose their remote dependence. Keep only the score, sum remote outcomes
and use both trees. Give each test weight $1+t(1_{\rm win}-w)+t^2$,
$t=2^{-12}$, dominating $\exp(t(1_{\rm win}-w))$ by the series remainder
for arguments of absolute value at most $t$. The product dominates one
on passage. At $|z|^2=1+t\kappa$, $F^*F\le I+t\kappa R$ by $R^2\le R$.
Fair flags cancel this excess against the test loss $t\kappa R$.
Writing $b=1+t(\omega-w+t)/2$, suffix induction and Parseval give
\[
 \sum_i(1+t\kappa)^i\Big\|\sum_j V_{ij}\Big\|^2\le b^n .
\]
Cauchy--Schwarz on $i>n/64$ gives the first term of $e_n$.

\paragraph{Disagreement degree.}
Now fix flags, second path and early outcome. Take $|z|=1,|v|^2=3/2$,
discard score and counts and weight generation disagreements at $x=d$
by $1/2$ in squared norm. Compensate by $2^{\tau n}$, or by one for
exact agreement. Since $F$ contracts and commutes with $P'=P^d_{1-p_j}$,
the costs summed over actual answers are bounded by $I+P'/2$ at
$x\ne d$ and $I-P'/2$ at $x=d$. Average the fresh setting. Their mean
is bounded by $I$ and test answers sum freely. Induct on the first
tree before applying each outcome's own functional. Summing original
masses and applying two-variable Parseval gives
$\sum_{ij}(3/2)^j\|V_{ij}\|^2\le2^{\tau n}$, with no count of words.
For $i\le n/64$, $j>n/4096$, Cauchy--Schwarz on at most $(n+1)^2$
terms gives the second part of $e_n$, hence $\|V(1,1)-V_*\|\le e_n$.

\paragraph{Fixed data.}
Fix all questions, early labels and independent extra coins. Sum retained
coefficients coherently within each first leaf $f$ to obtain $A_f$,
omitting question weights and remote effects. Let $H_{r,u}$ sum
$A_f^*A_f$ on permitted leaves giving $r,u$ and $H_r=\sum_u H_{r,u}$.
On both unit circles suffix induction bounds the unrestricted first
operator column by one, hence each coefficient by one by Fourier averaging.
At $|v|=1/2$, $0<|z|^2=c_0<1$, suppose $m$ answers fixed by $r$ each
cost at most $c_0$ in squared norm. Other steps contract. Deleting rows
only decreases the square sum. Fourier extraction on these circles
therefore bounds coefficient $(i,j)$ by $c_0^{(m-i)/2}2^j$ in norm.
Summing at most $(n+1)^2$ terms before squaring gives
$\sum_r H_r\le K_* I$ and $H_r\le K_*c_0^{m-n/64}4^{n/4096}I$.

Here $r$ fixes at least $n/8$ opposite answers on passage. Use
$m=n/32$ as a lower bound and $c_0=37/40$. Compress the insertion
times its adjoint by the fixed answer projection. On $H$ the cost
is at most $9/10+(1/10)/4=37/40$ by Section~\ref{sec:4.2}, and on
$J$ the $z$ factor suffices. Thus at $|v|=1/2,|z|^2=37/40$ each
retained coefficient costs at most $(37/40)^{(n/32-i)/2}2^j$ in norm, giving
\begin{equation}
  \sum_r H_r\le K_* I,\qquad H_r\le K_*e^{-nh}I.
  \tag{1}\label{eq:1}
\end{equation}

\subsection{Remote observation}
\label{sec:4.4}

For each fixed early branch as above the remote process induces a positive normal
functional $\rho$ on the first algebra, of mass the unrestricted branch weight before
imposing the first restrictions. Summed with input weights these masses total at most
one. The same $\rho$ pairs with the modified first squares by \S\,\ref{sec:4.2}. For a
guess of $r$ after the settings, the functionals $\rho_r$ sum to at most $\rho$. Thus
$\sum_r\rho_r(H_r)\le K_*e^{-nh}\rho(I)$. Returning to the physical column costs at
most $(2+e_n)e_n$ in full norm, by changing the ket and bra of a column of norm at
most one. This proves the first claim.

For $z'\ne0$ in $\mathbb{F}_2^k$ let $M_L=\sum_r(-1)^{z'\cdot Lr} H_{r,u}$, with $u$
fixed. A uniform row parity cancels every cross term for distinct $r,r'$ without
commuting the operators. Hence
\[
  \begin{gathered}
    \mathbb{E} M_L^2=\sum_r H_{r,u}^2\le K_*^2e^{-nh}I,\\
    \mathbb{E}\rho(|M_L|)\le\rho(I)K_*e^{-nh/2}.
  \end{gathered}
\]
The second bound uses scalar Cauchy--Schwarz on spectral measures. A remote signed
contraction, even one depending on $L,u$ and the proposed output, gives a self-adjoint
functional between $-\rho$ and $\rho$. Its pairing with $M_L$ is bounded by
$\rho(|M_L|)$ by the positive and negative parts. Expand
$1_{y=Lr}=2^{-k}\sum_{z'}(-1)^{z'\cdot(y+Lr)}$. The constant term
gives a uniform output. Summing over $y$ cancels $2^{-k}$, leaving
fewer than $2^k$ characters and at most $2^s$ values of $u$. Sum true
branch masses. Returning to physical columns costs $(2+e_n)e_n/2$
on each side in half norm. This proves the second claim for a fresh
matrix. In Section~\ref{sec:2} the holder sees the seed before certifying,
so this cancellation cannot replace \eqref{eq:D7}--\eqref{eq:D10}.

\section{Directional certified-deletion OT}
\label{sec:5}

\subsection{What is transferred}
\label{sec:5.1}

Delivery certifies loss of the other branch. Erasing both encrypted
alternatives is a separate option in Section~\ref{sec:9}. A separated
receivers bound on two PKE headers would not enforce a single choice.

Committing before basis disclosure goes back to Bennett, Brassard,
Cr\'epeau and Skubiszewska~\cite{BBCS}. See also Unruh~\cite[\S\,1.2]{UnruhUC}.
We use Section~\ref{sec:1}'s matrices. One audit decision and the
predicate proof precede the parity. Affine checks on paired tables
then enforce one effective pair of strings.

There may be any publicly bounded polynomial batch of $q_T$ transfers. Honest parties
use fresh private randomness. Honest Alice has pairs $m_0,m_1$ of $k$-bit strings,
honest Bob has classical choices $c$, one per transfer. All claims include a passive
quantum reference and the corrupted private output. The ideal service can be stopped
before delivery, and a corrupted recipient that has already obtained its allowed data
can stop without confirming completion. As usual one cannot force a corrupt recipient
not to read a delivered output. For an honest receiver, all syntax/proof failures
before final delivery give a common batch abort, not a choice-dependent decoding
complaint. The service hands out no feedback about the value decoded by Bob.

In this section point-to-point communication is authenticated, timed and dephased for
classical messages. Against a single corrupt party all messages are visible to that
party. Section~\ref{sec:6} explains privacy against an outside observer on public
authenticated classical links with \textbf{neither} controller corrupt.

The simulator uses the same physical ports once on the supplied joint
state, with the prescribed input-free questions. It has no access to
honest input registers, apparatus description, internal state, inverse,
copy or trusted private cross-party data. With no corruption a common
abort may depend causally on setup through Section~\ref{sec:5.3}'s audit
before the late choice, including Section~\ref{sec:6.3}'s initialization
on public links. Inherited input correlations remain.

Honest Alice uses Section~\ref{sec:4}. Honest Bob may have one joint
uncharacterized instrument for the batch, isolated from the exterior
after reception with output only to his controller. All requests and
answers precede fresh setup. A corrupt endpoint need neither measure
nor isolate. Use Section~\ref{sec:1}'s finite comparison and coherent
rewind interfaces. Disjoint groups can share one initial normal state.

\subsection{Parameters and the public syndrome}
\label{sec:5.2}

Use $g=\lambda$ groups per transfer, $n=\lambda^2$ slots per group, $k=\lambda$,
$A=2^{-20}$ for the audit probability. More generally take polynomial $n\ge\lambda^2$
large enough that $k\le 2^{-20}n$ for any desired polynomial $k$. This last inequality
holds eventually at the stated default. Use \textbf{one parity for the entire string},
not independently selectable chunks. Use the threshold and counts of \S\,\ref{sec:4}.
Take a deterministic binary linear syndrome $S_*$ of at most
$\ell=\lfloor 2^{-22}n\rfloor$ rows with efficient recovery through
$\lfloor\tau n\rfloor$ bit errors, padding its length. We recall a construction to
specify this part completely.

Put $b=\lceil\log_2(n+1)\rceil$, $K_b=\lceil n/b\rceil$, and pad to $K_b$ blocks of
$b$ bits. Greedily take the $b$ columns of a binary inner check with
$\lfloor b/2^{24}\rfloor$ rows, avoiding dependencies of size at most
$\lfloor b/2^{31}\rfloor$. The condition is vacuous for $b<2^{31}$. Otherwise at most
$2^{b h_2(2^{-31})}$ columns are excluded at a step, by the binary volume bound
(weight the binomial sum by the Bernoulli probabilities at $2^{-31}$). Since
$h_2(2^{-31})\le33\cdot2^{-31}<2^{-25}$ there is room. Enumeration is polynomial in
$n$. Each block syndrome determines by enumeration the unique correction within
$\lfloor b/2^{32}\rfloor$ errors if there is one, with a default if none.

With the promised total errors, at most $2^{-30}n/b$ blocks can remain wrong. Treat
blocks as symbols over $\mathbb{F}_{2^b}$; a defining irreducible can be found by
enumeration in polynomial time. At distinct field points $\xi_i$ add the $2t_b$ check
sums $\sum_i z_i\xi_i^j$, $0\le j<2t_b$, $t_b=\lceil K_b/2^{25}\rceil$, of the
original symbols $z_i$. This is binary linear. The total length is at most
$K_b\lfloor b/2^{24}\rfloor+2bt_b\le 2^{-22}n$ eventually.

For recovery subtract the sums for the tentative corrected symbols. For differences
$u_j$, solve for a monic degree-$t_b$ polynomial $P(X)=\sum_{a=0}^{t_b}P_aX^a$ with
$\sum_a P_a u_{j+a}=0$ for $0\le j<t_b$. The product over the true erroneous positions
of $X-\xi_i$, padded by a power of $X$, works. Every solution vanishes at the error
points by Vandermonde independence applied to the error magnitudes times $P(\xi_i)$.
On the at most $t_b$ roots among evaluation points recover magnitudes by the same
independence. This is a total polynomial decoder with a fixed default on failure.
Finite initial parameters may be defaulted as in \S\,\ref{sec:1}.

\subsection{Messages in order}
\label{sec:5.3}

Subscripts $i=1,\ldots,g$ refer to groups in one transfer. The steps are batched:
\textbf{all} messages of each step precede the next step. All checks, syntax rules,
challenges and answer lengths are determined by public data. Use dummy internal
completions where convenient in analysis. Every deviation from a required check stops
an honest party.

\begin{enumerate}
\item
  \textbf{Input-free preparation.} Alice runs \S\,\ref{sec:4}'s preparations. On
  passage of all groups send the flags and generation releases; the second records may
  be known to Bob. Withhold the generation settings $\theta_i$ and all first answers.
  Pad settings and answers with zeros on tests; denote the padded generation answer
  word by $a_i$. Require legal schedules. Bob independently chooses a fair bit $d_i$
  per group and requests basis $d_i$ on all generations of that group, getting padded
  answers $p_i$. This can be one vector request with one vector reply. Honest
  implementation uses $Z$ or $X$ as appropriate. All releases and these operations are
  finished before step 2.
\item
  \textbf{Bind the early records.} Execute one \S\,\ref{sec:1.4}. Alice sends
  individual K commitments to the $\theta_i$ and to a uniform audit tape of 20 bits
  per slot. She registers the bits of $a_i$ using the K procedure of \S\,\ref{sec:3.1}. Bob
  sends D commitments to every bit of the vector of $d_i,p_i$, and then sends a fresh
  uniform $20n$-bit tape per group, matching Alice's 20 bits per slot.
  No generation settings have yet been opened.
\item
  \textbf{Audit.} Alice opens her tape. Mark a slot if its 20 XOR tape bits are all
  zero. Reject if any group has more than $2An$ marks. Let $T_i$ be its marked
  generations. Alice opens $\theta_i$; check padding and both generation counts. She
  discloses and proves the registered $a_i$ entries on $T_i$ by \S\,\ref{sec:3.1}. Bob
  checks whether in \textbf{every} group at most $A\tau n/2$ audited generations with
  $x_j=d_i$ have $a_{ij}\ne p_{ij}$, using the disclosed entries. There is just
  \textbf{one} continue/stop indication for the whole batch, with no failing index.

  On continue Bob proves by \S\,\ref{sec:3.2} that there exist valid openings of all
  the D commitments satisfying these public audit inequalities and padding. No opening
  coins of D, no $d_i$ and no $p_i$ are disclosed. Alice requires acceptance. This
  interactive classical proof with the early D commitments is the deletion
  certificate. Until now neither side needs the transfer inputs.
\item
  \textbf{Late choice.} For each transfer Bob sends independent uniform
  $u\in\mathbb{F}_2^g$ and
  \[
    h_0=c+u\cdot d.
  \]
  No proof that the choice has a particular value is needed. Alice checks the format
  only.
\item
  \textbf{Tables.} Alice now draws independent fair binary $k\times n$ matrices
  $L_{ij}$, $j=0,1$. Let $D_m=m_0+m_1$. Choose fresh uniform $k$-bit words $z_i$
  subject to $\sum_i z_i=m_0+h_0D_m$. Register $D_m$ and all $z_i$ by
  \S\,\ref{sec:3.1}. Send the matrices and, for $j=0,1$ in every group, the two fields
  \begin{equation}
    s_{ij}=S_* a_i^{(j)},\qquad T_{ij}^{\mathrm{tab}}=L_{ij}a_i^{(j)}+z_i+(u_i j)D_m.
    \tag{2}\label{eq:2}
  \end{equation}
  Here $a_i^{(j)}$ is obtained by the public coordinate projection described in
  \S\,\ref{sec:4}. Prove every bit equality in \eqref{eq:2} by \S\,\ref{sec:3.1} on
  the registered variables. These are affine functions because the matrices, $u$ and
  the coordinate projections are public. The input pair itself is not registered.
  Arbitrary well-sized matrices are allowed from a corrupt Alice.
\item
  \textbf{Local output.} Only after checking the entire batch, Bob corrects $p_i$
  restricted and zero padded to $x=d_i$ with $s_{i,d_i}$ to get $\tilde{a}_i$. Output,
  per transfer,
  \[
    \sum_i(T_{i,d_i}^{\mathrm{tab}}+L_{i,d_i}\tilde{a}_i).
  \]
  There is no final report about the output or correction. If all corrections succeed
  with the asserted values this equals $\sum_i z_i+(u\cdot d)D_m=m_c$.
\end{enumerate}

\subsection{Sampling and correctness}
\label{sec:5.4}

With both early records fixed and an independent audit tape, a group with more than
$\tau n$ matching errors has probability at most
\begin{equation}
  e_a=\exp(-A\tau n/8)
  \tag{3}\label{eq:3}
\end{equation}
of having at most $A\tau n/2$ sampled errors, by the lower half-mean binomial bound.
With one honest uniform tape and the other already fixed the same bound holds before
any refusal to open. With both controllers honest this proves that a non-abort
incorrect output has probability at most $q_T g e_a$, \textbf{even for hostile
hardware}, including a joint measurement apparatus. The sampling proof does not
require its answers to have any product law. An interface must always supply one bit
per prescribed position, with a local default for a missing device answer; in
particular no device-dependent timing channel is assumed.

With ideal equipment matching errors vanish. By Section~\ref{sec:2.1}
the rejection bound per group is $p_{\mathrm{prep}}(n,\omega-w)$
plus audit overflow $\exp(-2nA^2)$ by Hoeffding. Add bounded sampler
errors and sum over groups for overwhelming acceptance.

These specifications require no calibration for the security claim. For example the
same completeness proof permits independent per-slot test wins with mean at least
$\omega-2^{-21}$ and independent audited matching-error indicators of mean at most
$A\tau/4$ per slot conditional on the basis choices, by replacing the score gap by
$2^{-21}$ and adding $\exp(-2n(A\tau/4)^2)$ per group. No positive rate of the whole
protocol is asserted.

\begin{batchot}[Directional batch string transfer]\label{thm:ot}
For every publicly bounded polynomial batch with at most one static
corruption under Section~\ref{sec:5.1}, Section~\ref{sec:5.3} realizes
one choice of a whole $k$-bit string per transfer with abort. Use one
parity per string and Section~\ref{sec:5.2}'s decoder through
$\lfloor\tau n\rfloor$ errors. Bind both early records before the audit,
make one batch decision, certify, then send the late choices and tables.
Failures of syntax or proof before delivery cause common batch abort.
There is no decoding feedback. Keep the corrupt output and a passive reference.
\begin{itemize}
\item Against corrupt physical Bob efficient through certification,
the simulator uses one ideal choice $c_*=h_0+u\cdot d$ per valid
transfer as in \eqref{eq:4}. The statistical error in half predual
norm is at most $\epsilon_{5B}$ of Section~\ref{sec:5.5}, allowing
arbitrary normal processing thereafter.
\item Against corrupt physical Alice the simulator stops or submits both
$m'_0=\sum_i z_i+h_0D_m$ and $m'_1=m'_0+D_m$ per transfer as in
\eqref{eq:5}, without $c$. Every admissible binary test, including
honest outputs, has advantage at most $\epsilon_{5A}$ of Section~\ref{sec:5.6}.
\end{itemize}
Use Section~\ref{sec:1}'s serial response access in setup and for the
two-bit challenge against Alice. Both bounds include implementation costs
and are negligible at polynomial sizes. With honest controllers the setup
abort is input-free in the causal sense of Section~\ref{sec:5.1}.
Incorrect delivery without abort has probability at most $q_Tg e_a$
even for hostile equipment.
Specified equipment succeeds overwhelmingly.
\end{batchot}

\subsection{Statistical simulation for corrupt Bob}
\label{sec:5.5}

The simulator runs Alice's actual input-free preparation, performs \S\,\ref{sec:1.4}'s
Bob-corrupt setup simulation, and rounds the D commitments on receipt. Complete
defaults on stopped paths. For each valid step 4 message, request just the following
ideal choice (one per transfer):
\begin{equation}
  c_* = h_0+u\cdot d
  \tag{4}\label{eq:4}
\end{equation}
using the rounded vector. Put the received string at $c_*$, zero at $1-c_*$, and
actually run step 5, including the registrations and honest checks on that pair. Stop
as Alice would on a malformed message. No forced-opening kernel, measurement of Bob's
private input or second ideal query is needed. If Bob is efficient the simulator is
efficient with the same kind of access to the preparation as the honest controller.
Only the responses in the second coin stage require coherent access. In particular the
\textbf{statistical} privacy argument from the certificate on includes arbitrary
normal processing, not just a polynomial-size measurement of Bob's output. Even the
proof and audit responses after setup can be arbitrary instruments when comparing
continuations at their given cost.

\begin{enumerate}
\item
  Keep Alice's pair real first. The change to the forced trapdoor setup costs at most
  $8L_D(\delta_0+S^2/2^L)+\delta_D$ by \S\,\ref{sec:1.4}. Use the statistical K
  comparison of \S\,\ref{sec:3.1} on Alice's post-setup commitments and checks. If
  $N_K$ is their polynomial bound the cost is at most $N_K(\delta_0+S^2/2^L)$. In this
  comparison all those receipts are independent uniform strings. Full openings of the
  settings and tape involve just the actual disclosed values and conditional kernels.
  The affine check transcripts depend on no private variable beyond their assertions.
  The kernels may cause unusual opening failures; leaving the prescribed reactions to
  the actual messages in the remote instrument handles this, with no conditioning on
  well-formed receipts.
\item
  With this D the assertion by Bob cannot have valid witnesses if the rounded vector
  fails the audit predicate. Impose that the rounded vector passes, at cost at most
  $S^2/2^L+(3/4)^\lambda$ on continuing mass by \S\,\ref{sec:3.2}. The uniformized
  Alice receipts give \textbf{no information about her tape} before Bob supplies his.
  Thus \eqref{eq:3}, summed over $q_T g$ groups, allows restriction to at most
  $\tau n$ errors on \emph{all} $x=d_i$ generations per group, not just the audit.
  This is a restriction on continuing mass only. All stopped paths before step 5 use
  no sender input. One may force the pass signals and use normalized default
  continuations, imposing the actual acceptance restrictions afterwards. The tape and
  records were already fixed before they were compared; accepting a proof does not
  require conditioning the tape distribution on acceptance.
\item
  Fix a target group. All other groups' complete first records can be taken first as
  analytical labels with their actual weights, by their isolation, independently of
  the target's fresh questions. Only the prescribed parts are given to Bob. All
  operations up to the rounded D vector and Bob's audit tape, including the forcing
  machine, are now a remote instrument of \S\,\ref{sec:4}: no target first information
  except flags and a forced pass was used. Its outcome includes $d_i,p_i$. Include the
  tapes and other independent classical coins as labels. Their choice does not require
  the target answers. Apply the target restrictions in \S\,\ref{sec:4} and the count
  cutoff for the audit. A sufficient additional disclosure about this first leaf,
  besides the settings, is
  \begin{itemize}
  \item
    at most $2An$ audit answers,
  \item
    the two syndromes, at most $2\ell$ bits,
  \item
    $L_{i,d_i}a_i^{(d_i)}$, at most $k$ bits, with its own independent matrix.
  \end{itemize}

  Pad the audit list to the public bound. This information suffices to generate the
  entire remaining transcript up to and through the tables, given the unmatched hash
  as an additional input: the predicate proof is about public entries, the actual
  audit reaction uses these entries, the late choice can be an arbitrary subsequent
  remote operation, and the affine proof transcripts already have their public
  distribution. Taking the matrices early as independent private analytical coins, giving
  out their values only when due, makes this factorization explicit. In particular Bob
  cannot choose any audit data in response to an unmatched seed. The analysis does
  \textbf{not} send a new instruction to an existing first laboratory. For a target
  the hash cost in \S\,\ref{sec:4} is
  \[
    \epsilon_{\mathrm{hash}}(s,k),\qquad s=\lfloor2An\rfloor+2\ell+k,\qquad s+k\le 2^{-15}n.
  \]
  Apply that comparison, then the remaining transcript channel. This works as well
  when some other unmatched hashes have already been replaced, since those other
  groups and the extra coins are among the exterior data. Telescope over $q_T g$
  targets. There is no exponential sum over possible accepted vectors or $u$'s.
\item
  With independent uniform unmatched hashes, the unmatched tables are uniform even
  given all matched ones. For each fixed earlier branch, the string vector
  $z_i+(u_i d_i)D_m$ is uniform subject just to having sum $m_{c_*}$. This is a
  translation of an affine space. Therefore the joint distribution, including any
  stopping in the final proofs, agrees exactly with that using the simulator's pair.
  The analytical parity sampler may have been applied to arbitrary intermediate values
  in \eqref{eq:2}; at the two physical ends it is used \textbf{only on honestly formed
  assertions}. Reverse the hash, good-event and K comparisons with the simulator's
  pair, now an allowed function of the early labels and step 4 transcript. The
  equalities of channels include the ideal answer at the simulator, which need not be
  handed to the distinguisher separately.
\end{enumerate}

Take $\epsilon_{5B}$ to be the setup cost plus twice
\[
  N_K(\delta_0+S^2/2^L)+S^2/2^L+(3/4)^\lambda+q_T g\big(e_a+\epsilon_{\mathrm{hash}}(s,k)\big)
\]
plus polynomially accumulated sampling and implementation errors. This part is
information-theoretic: even the H \textbf{binding} bound is a support count, not the
LWE indistinguishability assertion. No unbounded final observer participates in a
computational hybrid. The certificate concerns the effective choice \eqref{eq:4}; a
deviating recipient is not required to have intended that choice at the start. For
honest Bob, \eqref{eq:4} equals his actual choice. Proof of loss of the other input
does not depend on honestly measuring a quantum system at Bob.

\subsection{Computational simulation for corrupt Alice}
\label{sec:5.6}

Simulate true proofs first, switch K without its secret, then embed D
and change unopened commitments to zeros. Assign both strings before
removing the private basis from the late parity. This order keeps Bob's
arbitrary joint measurement outside every fresh-instance test.

\begin{enumerate}
\item
  Use Bob's real random $d$ and measurement record $p$, obtained before setup. While
  retaining the real D commitments, replace his proof on the continuing branch by
  \S\,\ref{sec:3.2}'s simulator. It was a true statement whenever attempted, even if
  Alice's audit data were malicious. The measurement record, branch labels and the
  reference used in an efficient test of the honest output can be included as
  instance-independent input. No device operation depends on the new H commitments.
  Stop behavior is included.
\item
  Use \S\,\ref{sec:1.4}'s Alice-corrupt simulation, changing K to the LWE law
  \textbf{computationally}. During the switch perform the real second-stage replies
  without the secret. Then use the secret and a uniform target D as in
  \S\,\ref{sec:1.4}. With this embedding change every D commitment to one to zero,
  retaining the real record only in Bob's private computations, and using the already
  simulated proof. No D openings have to be produced; the assertion can now be false.
  These are efficient comparisons including current honest output computation and all
  framing. For the D switch the only secret used in setting up D is the independent K
  secret. D targets unused on selective stops need not be exposed. The remaining steps
  take place in this last experiment, \textbf{not} in a purported statistical
  replacement of the real setup.
\item
  Round all individual Alice commitments with the K secret and assign registered bits
  by the majority rule of \S\,\ref{sec:3.1}. On continuing paths the tape and settings
  must equal these individual values, and the audit assertions and final \eqref{eq:2}
  claims must hold for these registered bits except with probability $F(1-3/14)^l$ and
  sampling errors. Impose these checks by an extra rejection on inconsistency. Here
  the challenges of \S\,\ref{sec:3.1} are still Bob's genuine fresh coins. The
  settings and assigned answer words were fixed before Bob's independent audit tape,
  so \eqref{eq:3} costs at most $q_T g e_a$ for the matching errors, even for an
  adaptively stopping sender. Registered values on test coordinates need not enter any
  equation. If the computed late choice was $h_0=c+u\cdot d$, replace Bob's final
  output on success by entry $c$ of the pair
  \begin{equation}
    m'_0=\sum_i z_i+h_0 D_m,\qquad m'_1=m'_0+D_m .
    \tag{5}\label{eq:5}
  \end{equation}
  Here $z_i,D_m$ are the extracted, possibly malicious values. This change is correct
  except at the above cost by correction and \eqref{eq:2}. \textbf{Do not retain} a
  new rejection based on the full unobserved matching-error count. It is only used in
  bounding the output discrepancy. Bob's actual $p$ is no longer needed after the
  single audit decision.
\item
  Replace the late masks $h_0$ by independent fair bits. This step is statistical in
  the last experiment. Before the one continue/stop decision, suppress that decision
  and ignore Bob's unused $p$. The entire remote marginal, including the sender, K
  extraction labels and a reference, is independent of the vector of $d$'s. Indeed,
  Bob's isolated apparatus has a nonselective operation fixing that algebra, all D
  commitments are now to zero, and no earlier response used his record.

  On the continuing branch the subfunctionals $\nu_d$, conditional on fixing $d$ but
  \textbf{not} on continuation, therefore satisfy $0\le\nu_d\le\rho$ for a common
  normal state $\rho$. Earlier stops can be completed for this comparison. The
  simulated predicate proof and further processing up to the parity request are a
  common channel and preserve domination. This argument permits the audit decision to
  be maximally selective; claiming the $d$'s remain conditionally uniform would be
  incorrect.

  For one transfer, fix all other $d$'s, and use $N=2^g$. In a vector representation
  $\psi$ of $\rho$, the forms $\nu_d(X^*Y)$ on the cyclic subspace give positive
  commutant contractions $C_d$ by domination: Cauchy--Schwarz bounds the form by
  $\|X\psi\|\,\|Y\psi\|$, and moving a multiplier from the second entry to the first
  gives commutation. Thus the norm of the signed functional
  $N^{-1}\sum_d(-1)^{u\cdot d}\nu_d$ is bounded by
  $\|N^{-1}\sum_d(-1)^{u\cdot d}C_d\psi\|$. The mean square of this last norm over $u$
  is
  \[
    N^{-2}\sum_d\|C_d\psi\|^2\le1/N.
  \]
  The two output-bit blocks differ from their uniformized counterparts by opposite halves
  of the signed functional, up to the fixed input sign. This gives half distance at
  most $1/(2\sqrt{N})$. Fixing the other choices and bases first and replacing one at
  a time costs at most $q_T/(2\sqrt{N})$. Other $h_0$ values, real or replaced, then
  do not use the unknown basis of this transfer. The argument includes inputs and an initially
  correlated reference by conditioning on classical input labels independent of the
  fresh private coins. After \eqref{eq:5} the rest uses no private $d,p$; it is a
  common continuation given the inputs, public transcript and retained extraction
  labels.
\end{enumerate}

The actual simulator runs the dummy-D experiment with the setup and proof simulators,
the one genuine apparatus call and audit decision, and the independent late masks. It
checks extraction consistency, requests common abort on failure and otherwise submits
\textbf{both} values \eqref{eq:5} without knowing $c$. It never needs to evaluate on
two incompatible instructions to a port. All algorithms including the proof
repetitions have polynomial overhead and a bounded number of coherent attempts per
rewound move. This gives the stated computational simulation. Step 2 is not a norm
estimate on the full outgoing state. The entropy constraint in \S\,\ref{sec:8} is a
separate reason not to promote this to bilateral everlasting delivery.

For $\epsilon_{5A}$ sum the matched-submap and fresh H comparison
costs of Section~\ref{sec:3.2}, setup forcing, one K comparison overall and
two column switches per dummy D bit, all at full test sizes. Add the
affine, sampling and implementation costs, $q_Tg e_a$ and
$q_T2^{-g/2}/2$. This completes Theorem~\ref{thm:ot}.

\section{When the authenticated classical conversation is public}
\label{sec:6}

With two honest controllers and hostile devices, we protect classical
traffic against the exterior. The pad comparison assumes both endpoints
honest. Section~\ref{sec:6.3} treats a corrupt endpoint separately.

\subsection{A key before computation}
\label{sec:6.1}

Fix a public polynomial bit cap $C_{\mathrm{msg}}$ including padding, all later
classical messages in both directions, stop signals sent inside the protocol and all
checks. Set $m\ge 2^{20}(C_{\mathrm{msg}}+\lambda)$, polynomial. Before the other
preparations, use an additional fresh group of $m$ slots with \S\,\ref{sec:4}'s
checks. Transfer the flags and quantum releases to Bob on passage. Allow hostile
processing of the link. Require completion of reception and closing of the receiver
measurement interface to remote input \textbf{before} disclosing any generation
settings.

Alice then publicly sends the padded settings. Bob requests those settings
on every generation. Write $p$ for Bob's generation word and $r$ for
Alice's. Both have length $m$ with zeros at every test position.
Bob's apparatus can be joint. During this measurement Bob and the outside
observer are separated in the commuting sense for all choices. No answer or signal
goes to the exterior from that apparatus. Later uses employ disjoint apparatus.
Missing answers can be filled with local defaults. There is no requirement to have two
Bell verifiers.

After the record is fixed, draw and publish a fair
$(\lambda+C_{\mathrm{msg}})\times m$ binary matrix $L$. Alice sends the first
$\lambda$ bits of $Lr$. Bob confirms if they match the same bits of $Lp$, else stop.
On confirmation use the remaining bits as one-time pads in disjoint positions for the
prescribed conversation. If $p\ne r$, confirmation has probability $2^{-\lambda}$ at
most, independently of the state before $L$. With honest implementations $p=r$ and the
test failure estimates of \S\,\ref{sec:5.4} apply. This initialization is for
noiseless honest completeness. It is input-free; refusal, overflow or initialization
failure ends the session. Public authentication and the timing/isolation condition are
required; unauthenticated key establishment is not asserted.

\subsection{The exterior marginal in a general von Neumann algebra}
\label{sec:6.2}

On the substate of passage and $p=r$ \textbf{before} the fresh matrix, let $\mu_r$ be
the positive functionals of the exterior, including the public transcript through the
settings and unused devices. They obey
\begin{equation}
  p_{\mathrm{g}}:=\sup_{(E_r)\,\mathrm{POVM}}\sum_r\mu_r(E_r)\ \le\ \exp(-2^{-16}m).
  \tag{6}\label{eq:6}
\end{equation}
We prove this as a sequential two-receiver search bound below. The word-indexed
effects of the exterior and the isolated apparatus must both be correct on the same
word: they commute and their joint success mass with passage is $\sum_r\mu_r(E_r)$.
The split, including any early hostile processing, got no target first information
except flags and a forced pass. Both recipients can learn the \textbf{whole} setting
word. No test tally is sent. The search proof uses only $\omega-w<1/5000$, so applies
here. The extra unused preparation systems are commuting spectators on the exterior
side, not the private first or receiver workspaces. The estimate is on joint mass, not
guessing after conditioning on an unlikely equality.

For a finite ensemble of positive normal $\mu_r$ on any von Neumann
algebra, $\rho=\sum_r\mu_r$ of mass $p\le1$ and a fresh fair $b\times m$
binary matrix, the conversion is
\begin{equation}
  \frac{1}{2}\mathbb{E}_L\sum_y \left\|\sum_r(1_{Lr=y}-2^{-b})\mu_r\right\| \ \le\ \tfrac{1}{2}\sqrt{2^b p_{\mathrm{g}}} .
  \tag{7}\label{eq:7}
\end{equation}
\paragraph{Modular Gram lemma.}
Write the blocks as $a_X$, their sum as $\rho$, and their guessing
mass as $G$. The zero case is immediate. Compress to the support of
$\rho$, losing no block by Cauchy--Schwarz on the null projection.
In the faithful normal GNS representation of this corner $M$ use the
cyclic separating vector $\psi$ of squared norm $p$. As in
Section~\ref{sec:5.6}, $a_X(T)=\langle\psi,C_X T\psi\rangle$ with
$C_X\in M'$ positive and $\sum_X C_X=I$. The assignment from dominated
functionals is additive and order preserving by its defining forms.

For the modular conjugation $J$ and operator $\nabla$ the
Tomita--Takesaki identities~\cite{Takesaki,TakesakiII} give
$J\psi=\psi$, $JM'J=M$, $J\nabla^{1/2}T\psi=T^*\psi$ for $T\in M$
and $J\nabla^{-1/2}C\psi=C^*\psi$ for $C\in M'$. Thus
$\nabla^{-1/2}C_X\psi=JC_XJ\psi$.
Set $D_X=D_\rho(a_X)=JC_XJ$, $f_X=\nabla^{-1/4}C_X\psi$. The $D_X$ form a POVM,
transported back by the faithful representation and completed on the null
corner. Spectral calculus gives
\[
  \begin{gathered}
   \langle f_X,f_Z\rangle=a_X(D_Z)\ge0,\qquad
   \sum_X\|f_X\|^2\le G,\qquad
   \sum_{X,Z}\langle f_X,f_Z\rangle=p,\\
   \left\|\sum_X h_X a_X\right\|\le\sqrt p\left\|\sum_X h_X f_X\right\|
  \end{gathered}
\]
for real $h_X$. Indeed move both negative quarter powers onto $C_Z\psi$
to get $\langle C_X\psi,D_Z\psi\rangle=a_X(D_Z)$. The diagonal sum
tests the POVM and the full sum evaluates $\rho(I)$. For the last
inequality test on self-adjoint contractions $T$. Pair $f_X$ with
$\nabla^{1/4}T\psi$, whose squared norm is
$\langle T\psi,JT\psi\rangle\le\rho(T^2)\le p$. Each move holds first
on spectral cutoffs $[1/L,L]$, then by the stated half-power domains.
This representation requires no standard-form hypothesis on the labs.

For \eqref{eq:7} take $a_X=\mu_r$, $G=p_{\mathrm g}$ and
$h_r=1_{Lr=y}-2^{-b}$. Summing over $y$ and averaging $L$ cancels
all off-diagonal terms in the vector square, leaving
$(1-2^{-b})\sum_r\|f_r\|^2$. Apply Cauchy--Schwarz over seeds and
$2^b$ outputs. Compare~\cite[Corollary~17 and Proposition~21]{BFS16}.
For two endpoint seeds we will need the positive cross entries as well.

For clarity, the underlying search reduction in \eqref{eq:6} works as follows. Fix
flags, test questions, the second transcript and the split with its pre-question
classical labels at their unrestricted weights. Do \textbf{not} fix first answers, the
test tally or passage. Normalize nonzero priors here; use arbitrary defaults for a
null label. For each string of generation settings, on one receiver's algebra let
$\mu_a$ now be the unrestricted subfunctionals indexed by the first generation word,
and $\nu_a\le\mu_a$ the subfunctionals also requiring passage and the other receiver
correct. The same vector inequality applied to $\nu_a$ and guessing effects $E_a$
gives
\[
  (\sum_a\nu_a(E_a))^2\le\sum_a\nu_a(D_\rho(\nu_a))\le\sum_a\nu_a(D_\rho(\mu_a))
\]
for normalized prior, where $D_\rho$ denotes the additive order-preserving
commutant-to-algebra assignment above. For the first inequality sum by Cauchy--Schwarz
using $\|\nabla^{1/4}E_a\psi\|^2\le\rho(E_a)$; for the second use positivity. The
prior $\rho=\sum_a\mu_a$ is independent of the generation settings. Unrestricted
prefix sums of $\mu_a$ depend only on the generation question prefix, by locality and
causality: sum all later first answers, including test answers, to remove the suffix
operation. In $\nu_a$ the correctness of the other receiver can use its full question
string; this is an effect in a commuting algebra, hence $\nu_a\le\mu_a$. So
$D_\rho(\mu_a)$ give a causal POVM tree, completed on the null corner.

Replace one receiver by this tree, then repeat for the other keeping the first
replacement inside $\nu_a$. For each fixed full setting the first inequality then the
order comparison give at least the square of the pre-replacement joint success at each
step. The replacement effects are in the original respective receiver algebras; no
remote action is required. Average by Jensen: causal receivers can achieve at least
the fourth power of joint success. Dilate these two POVM trees locally as in
\S\,\ref{sec:2.2}. This is a mathematical comparison, not an online instruction to
devices.

In the accepting column for the causal trees insert $H+zJ$ at each generation as in
\S\,\ref{sec:4}. Let $q_s=(1+\sqrt{9/10})/2$, $U_s=(1+q_s)/2$. On $|z|^2=q_s$ keep
only recipient one's success at setting zero and recipient two's at setting one. In
each parent corner those two success projections have product norm at most
$\sqrt{9/10}$ on $H$, by decomposing over the commuting recipient outcomes and using
the first overlap. The norm of their sum is at most one plus the product norm by the
two-column Gram bound. The $z$ weight supplies the same average bound $q_s$ on $J$.
Here $J$ commutes with the two acceptance projections; the latter can be formed in the
joint representation \textbf{before} any compression of remote effects. Keeping both
correct can only decrease the single-step effect. Sum first tests freely and induct
backwards with the second path fixed, since each next generation setting is fresh for
both causal trees. This costs $q_s$ per generation; the sum of the unrestricted second
weights is one at fixed flags and questions. Averaging the flags gives squared norm at
most $U_s^m$.

At $|z|^2=1+t_s\Delta$, $t_s=1/128$, sum out the recipients \textbf{first} (their
trees may depend on all the fixed test and second data) and use the \S\,\ref{sec:4}
test tilt to get squared norm at most $D_s^m$, $D_s=1+t_s(\omega-w+t_s)/2$. The column
is a vector polynomial with precisely the same leaves at both radii before dropping
restrictions.

Three circles (subharmonicity of log modulus on the annulus and the harmonic
interpolant affine in log radius), applied after pairing with a norming vector at one,
bounds the fourth power of the original success by $U_s^{m\xi}D_s^{m(1-\xi)}$, with
$\xi=\log(1+t_s\Delta)/(\log(1+t_s\Delta)-\log q_s)$. Indeed $97/100<q_s<39/40$,
$-\log q_s<1/30$, $-\log U_s>1/80$, $\log(1+t_s\Delta)>t_s/31$, so $\xi>1/135$.
Finally $1/(135\cdot80)-t_s(1/5000+t_s)/2>4\cdot2^{-16}$. This recovers \eqref{eq:6}
for our thresholds.

\subsection{Composition of the pads}
\label{sec:6.3}

On $p=r$ the two keys agree and the confirmation is constant. With
$b=C_{\mathrm{msg}}+\lambda$, \eqref{eq:6}--\eqref{eq:7} give a negligible error even
after releasing the tag. To compare with a uniform secret suffix \textbf{keeping the
true tag marginal}, compare both worlds through a uniform full hash, paying
\eqref{eq:7} twice by contraction. The other confirmed paths cost at most
$2^{-\lambda}$ in a replacement by agreed uniform keys with the original public data.
On failures use no input. This proves statistical agreement/secrecy including all
other untouched, possibly entangled laboratory interfaces in the exterior.

Substitute these pads for the later classical messages. With two honest controllers
the public ciphertexts of padded messages are independent uniform bits even
adaptively, since the parties do not use the pad values for anything else. Use fixed
padded traffic even for internal aborts. All quantum communication is input-free and
precedes any input-dependent action.

The exterior simulator runs this initialization and the input-free
procedures once on the supplied joint state, using uniform masked traffic
(or dummy inputs with fresh pads). It may signal a common setup abort to
the ideal service causally from that input-free history. It has no direct
access to honest input registers. Correlations of the abort with the inputs
inherited from the initial joint state are permitted.
Except for the agreement error of \S\,\ref{sec:5.4} and classical
implementation errors, on success the honest private outputs can be set to the ideal
ones. This gives a \textbf{statistical} comparison with a hostile exterior and two
honest controllers. The pad bound includes all future devices before they are used,
not just the public transcript. In the no-corruption case with private point-to-point
links this extra initialization is unnecessary.

With a corrupt party, do \textbf{not} assume any secrecy or agreement of these pads
from that party. The single-corruption simulator runs the honest initialization on the
same interfaces. Its local classical record including its pad is available before any
fresh instance of \S\,\ref{sec:1}. Apply the subsequent simulations to plaintexts at
this endpoint, including the actual XORs and classical channel actions in the modeled
finite interface, also inside any rewound move. Arbitrary messages from the corrupt
endpoint, even using a different pad, are permitted. The other endpoint's private pad
is never needed.

Passive copies of classical messages can be made on the completed transcript, not
released to an intervening outside process during a rewind. There is no claim for a
dephased channel with additional concurrent control by an online outsider. Cost and
length bounds are polynomial: compute $C_{\mathrm{msg}}$ on the \textbf{unwrapped}
later protocol, not on this initialization itself.

\section{From one offline batch to sequential active computation}
\label{sec:7}

We prove statistical security directly in the bit-OT hybrid for at
most one static corruption with abort. Use authenticated links and
dephase classical messages and ideal requests. Simulate their laws,
including failures, with the original corrupt operations, private
quantum outputs and reference.

\subsection{Random-to-chosen calls}
\label{sec:7.1}

For a public polynomial cap on the number of calls, first run \S\,\ref{sec:5}
\textbf{once} using uniform independent pairs of strings and uniform independent
choices at the honest interfaces. Treat a failure of this offline phase as an abort.
Do not begin the application until the proofs for the batch are finished. Reserve one
correlation per call and never reuse even part of a pad. An input-dependent
application need not issue another instruction to a quantum device. The simulation in
\S\,\ref{sec:5} applies with all the honest random outputs retained at their proper
interfaces. For security of an outer protocol we can absorb the whole adversary at the
offline endpoint into the simulated offline state.

\paragraph{One-use conversion lemma.}
In the simulated offline state suppose the complementary pad is fresh
against Bob and the honest choice can be deferred against Alice, even
through readiness. Use Beaver's precomputation~\cite{Beaver95,WW06}.
The following identities hold on each prefix, including refusals.
\begin{itemize}
\item
  For fresh $(r_0,r_1;v,r_v)$ and desired inputs $(m_0,m_1;c)$ Bob sends $e=c+v$.
  Alice returns $z_j=m_j+r_{j+e}$ for $j=0,1$. Bob adds $r_v$ to $z_c$.
\item
  With corrupt Bob, use the offline extracted $v$; the offline simulation required
  only $r_v$, which is uniform. Upon his $e$ request $m_{v+e}$ from the online ideal
  call, form this response component with $r_v$, and use a uniform string for the
  other. The unused honest pad is independent even given prior calls and the simulated
  offline view. Bob need not have decoded anything correctly.
\item
  With corrupt Alice, let $(t_0,t_1)$ be her two effective offline strings. The honest
  $v$ is uniform and absent from the offline simulated sender state. Send independent
  uniform $e$ and submit $(z_0+t_e,z_1+t_{1+e})$ in the online ideal call. Conditioned
  on $e,c$ the real offline choice is $e+c$, giving precisely that output. There is no
  further feedback. Malformed responses give common abort. Bit calls can use the first
  position of a string call with the other positions set to zero and ignored.
\end{itemize}

If direction reversal is needed, for a bit OT from Bob to Alice on $(b_0,b_1)$ and
choice $a$, we use the one-call OT reversal of Wolf and
Wullschleger~\cite[Theorem~1 and Protocol~3]{WW06}: Alice supplies $(s,s+a)$ to a
forward call with uniform $s$. Bob selects
$b_0+b_1$ and sends the result plus $b_0$. Alice adds $s$. For corrupt Alice
submitting $(s_0,s_1)$ in the forward ideal call, request $b_{s_0+s_1}$ and send it
plus $s_0$. For corrupt Bob selecting $j$, supply a uniform received bit $w$, then on
his return $z$ submit $(w+z,w+z+j)$ to the reverse service. Indeed $s=w+aj$. Refusals
are permitted before completion. \textbf{Reversal changes the functional direction,
not which physical corruption has a statistical simulator.} Bitwise reversal will not
be used to pretend that many independently selectable bits are an atomic string OT.

\subsection{A hidden register with verifiable affine operations}
\label{sec:7.2}

Use ideal forward bit calls and Section~\ref{sec:7.1}'s reversals.
An honest owner may have to open a bit learned only at output.
\paragraph{One-use bit tables.}
For each elementary bit $x$ the verifier offers $m_0=3\lambda$ independent
fair bit pairs. The owner selects $x$ in each bit OT. To open, show
$x$ and all corresponding returns. Allow one attempt and no individual
error reports. Assign a corrupt owner the majority of its actual choices,
ties zero. An opposite opening requires at least $\lceil m_0/2\rceil$
unseen entries. Even for adaptive choices these entries are fresh since
none has affected an earlier observation. The first false opening thus
costs at most $2^{-\lceil m_0/2\rceil}$ per table. Against a corrupt
verifier the simulator records both inputs to each call. No choice was
revealed, so it supplies tags for either bit at the one disclosure.

Apply Section~\ref{sec:3.1} with these tables. Keep affine expressions
as coefficient vectors with a constant. For $N_E$ elementary receipts
and $F$ assertions, enforcing assignments and equations on successes
costs at most $N_E2^{-m_0/2}+F(1-3/14)^l$ plus index sampling. Simulate
honest disclosures from their values, checking partial failures as they
occur. The simulator's table access belongs to the ideal interface.

One can also prove a \textbf{local product} $w=xy$ of private affine expressions on
one side. Register $w$ if new. In each of $\lambda$ repetitions the prover registers
fresh fair $a,b$ and $f=ab$. A fair verifier challenge asks either for openings of
$(a,b,f)$, verifying the product, or for $\alpha=x+a,\beta=y+b$ followed by the
assertion
\begin{equation}
  w+f+\beta a+\alpha b+\alpha\beta=0 .
  \tag{8}\label{eq:8}
\end{equation}
These disclosures are affine given the preceding public bits. The left
side is $w+f+xy+ab$ by substitution. If $w\ne xy$, no
fixed triple can pass both challenges. Sequential failure probability for soundness is
at most $2^{-\lambda}$ per product beyond the affine errors. The opened data have a
public-law simulator: a fresh random multiplication triple in the first case, two
independent uniform bits and the successful zero claim in the second. Receipts
preceding the challenge are independent of those bits. A malicious verifier obtains at
most one response per repetition.

\subsection{A checked cross-party product}
\label{sec:7.3}

An OT input can differ from its registration. We need to check each
cross product while hiding the masks even after a selective test.
The required registered correlation is
\begin{equation}
  \text{Alice: }p,d,\qquad \text{Bob: }v,t,\qquad t=p+dv.
  \tag{9}\label{eq:9}
\end{equation}
Against corrupt Alice we will need $v$ uniform and hidden, against corrupt Bob $d$
uniform and hidden, up to the time that correlation is used. We do not require
uniformity of the corrupt side's contributions. All steps below can precede
application inputs. Execute separately with fresh coins for each cross gate. Use only
forward ideal bit OTs and the registers of \S\,\ref{sec:7.2} (which themselves use
both logical directions).

\paragraph{Checked product and one-use masks.}
Put $s=\lambda+1$, $N=s^3$. Prepare $4N$ candidates.
Honest Alice selects independent fair $p_i,d_i$, offering $(p_i,p_i+d_i)$. Honest Bob
selects an independent fair $v_i$, getting $t_i$. Both parties register all their
declared values before testing. Choose independent fair test flags by having one party
register uniform mask bits, the other send a uniform tape, and the first open the
masks; XOR the tapes. A missing or inconsistent opening stops. Open all declared
values on test positions and check \eqref{eq:9} for each. If fewer than $N$ untested
positions remain, abort. Otherwise keep the first $N$ untested in public order. With
honest parties the shortage costs at most $e^{-N/2}$ by Hoeffding. The following
analysis treats affine consistency as enforced, as allowed by \S\,\ref{sec:7.2}.

Fix the corrupt ideal calls and assigned declarations before the flags.
A defect at Alice means her offered pair differs from $(p_i,p_i+d_i)$.
At Bob it means his choice or return differs from $(v_i,t_i)$.
The simulator sees these records. Against Alice the choices remain
independent fair bits, so a tested defect fails with probability at
least $1/2$. Against Bob a changed return at the same choice always
fails. For a changed choice the declared return has to match an unseen
independent fair bit. Even with adaptive choices and quantum memory
these hidden bits can be deferred since neither receipts nor earlier
observations used them.

Force the tests with assigned masks even on refused openings. Either
the honest tape is fresh after registration or the registered honest
masks are still hidden. Thus each defect independently has probability
at least $1/4$ of detection given the fixed data. Selective stops only
remove mass. Impose a simulation stop on success with at least $\lambda$
initial defects at cost $(3/4)^\lambda$. The same proof applies to
any hidden independent flag tape and defects detected surely on test.
Some surviving candidates may still be defective.

\smallskip
\noindent
\textbf{Check blocks.} Make an $s\times s$ array of blocks, each of $s$ candidates.
Each block has a nondefective candidate, and fewer than $\lambda$ blocks contain a
defect. In each block use the first candidate as anchor (subscript $0$ locally). For
each other $i$, open and check the affine expressions
\[
  \begin{aligned}
    \delta_i&=d_0+d_i, & \gamma_i&=v_0+v_i,\\
    P_i&=p_0+p_i+\gamma_i d_0, & Q_i&=t_0+t_i+\delta_i v_i .
  \end{aligned}
\]
Alice opens $\delta_i,P_i$, Bob opens $\gamma_i,Q_i$, the differences before the last
two. Require $P_i=Q_i$. The difference of these values is the sum of the two error
bits $p+t+dv$. Since one error in the block is zero, all passing candidates satisfy
\eqref{eq:9}. Retain the anchors.

For secrecy give the whole contents of blocks containing any defect to the analysis,
not to a real party. In each \textbf{clean} block, against Alice, $v_0$ remains
independently fair after all these checks. The $\gamma_i$ are relative differences of
independent fair bits, and $Q_i=P_i$ gives no additional information. Against Bob,
given his choices and selected outputs, $d_i$ in a clean block are independent fair
bits and $p_i=t_i+d_i v_i$. The $\delta_i$ are just relative differences, and
$P_i=Q_i$ again supplies no extra information. In particular $d_0$ remains
independently fair.

This holds on prefixes. Defects were marked from corrupt data before
sampling. Relative differences and corrupt data suffice for each clean
disclosure. Checks in marked blocks, proof challenges and selective
stops therefore need no clean anchor bit. A single global anchor could
itself be defective.

\smallskip
\noindent
\textbf{Combine.} Write $p_{ij},d_{ij}; v_{ij},t_{ij}$ for the anchors, now with row
and column indices. Set $d_i=d_{i1}$ and open $\delta_{ij}=d_{ij}+d_i$
at Alice for $j>1$, taking $\delta_{i1}=0$. Put
\[
  p_i=\sum_j p_{ij},\qquad v_i=\sum_j v_{ij},\qquad t_i=\sum_j(t_{ij}+\delta_{ij}v_{ij}).
\]
Set $v=v_1$, open $\gamma_i=v_i+v$ at Bob for $i>1$, put $\gamma_1=0$ and take
\[
  d=\sum_i d_i,\qquad p=\sum_i(p_i+\gamma_i d_i),\qquad t=\sum_i t_i.
\]
All expressions are affine in the local registers after the disclosures. The row
relation is $t_i=p_i+d_i v_i$, so the final relation is \eqref{eq:9}. Against Alice
each row has a clean block, so the row sums $v_i$ are independently fair; the last
differences do not determine $v$. Against Bob at least one whole row is clean, so its
common $d_i$ remains fair after the row differences, leaving $d$ fair. The last
differences are Bob's own data. This remains true even with the other rows' hidden
bits fixed in the latter argument. Thus each surviving correlation has the required
hidden mask.

Equivalently sample differences first, deferring one common row-sum bit
against Alice or one clean row base against Bob. The final mask is a
bijection of this free bit with other components fixed. Fresh disjoint
preparations preserve these independent bits on the enforced prefixes,
including selective stopping.

\smallskip
\noindent
\textbf{Use once.} Using the binary case of Beaver's masked-multiplication
preprocessing~\cite{Beaver91} (paired with the active sampling and consistency
checks above), for Alice's private affine bit $x$ and Bob's private affine bit $y$
open $\alpha=x+d$ and $\beta=y+v$, respectively, and use output shares
\begin{equation}
  s_A=p+\beta d+\alpha\beta,\qquad s_B=t+\alpha v .
  \tag{10}\label{eq:10}
\end{equation}
They sum to $xy$. The honest opening is uniformly masked at this use, even given the
full previous disclosed history and corrupt-side registers. The wire expressions $x,y$
must come from the prescribed circuit, independent of this unused correlation; do not
allow an adversary to choose a new expression referencing other hidden preprocessing
cells. If Alice sends $\alpha$ first, a corrupt Bob's $\beta$ is still checked against
a fixed expression, and conversely an early refusal is simulated with the same uniform
honest disclosure. The corrupt output share is now known to the simulator. No
subsequent use of the same correlation is allowed except through its designated output
shares.

\subsection{General circuits, authenticated opening and simulation with abort}
\label{sec:7.4}

\noindent
\textbf{Functionality and timing.} Fix a public polynomial-size, topologically ordered
Boolean circuit $C$ with two fixed classical input lengths and two ordered lists of
output wires. The lists may be empty, overlap, or have repetitions. We write its value
as $(C_A(x_A,x_B),C_B(x_A,x_B))$. Use XOR, AND and constants (in particular NOT is XOR
with one); use fresh output wires for gates, not for fan-out. We require privacy of a
party's output even from the other party, except for what the latter's own interface
implies. An output intended for both is put on both lists. Lengths and the circuit are
public, not functions of secret inputs. Inputs may have a joint classical-quantum
distribution with the initial state and a passive reference, independent of fresh
private randomness. They are not supplied to equipment. The honest controller uses its
input only starting at input registration.

With one static corruption $P$, the ideal circuit service holds the honest input. It
allows a stop with honest output $\bot$ before computation. Otherwise it takes
\textbf{one} effective classical input for $P$, gives the simulator $C_P$ privately,
and allows it to deliver $C_{\bar{P}}$ to the honest party or suppress it, yielding
$\bot$. There is no other query and no report of $C_{\bar{P}}$ to the simulator. The
simulator controls what, if anything, the corrupt machine actually sees of $C_P$.
Deadlines have stop defaults. With neither party corrupt the service
gives both prescribed results or permits a common abort determined
causally by the input-free initialization history on the supplied joint
state. The simulator cannot read honest input registers. Initial
correlations may therefore persist in the abort event. Availability
with arbitrary devices, fairness and guaranteed delivery against a corrupt party are
not requirements. This is security \textbf{with abort}, not a service that makes
partial outputs on a failed check available to an honest user.

Here are exact rules in the bit-OT hybrid of \S\,\ref{sec:7.1}. The real
instantiation, with a single offline batch, is specified below. Use the bit-only
registers of \S\,\ref{sec:7.2}. Call the $m_0$ independent two-entry tables of a
verifier for one elementary bit its \textbf{one-use MAC key}, and the vector of $m_0$
selected bits its tag. This is authentication by OT receipts, not an additional MAC
assumption. Table positions are indexed by session, owner, registration, pair, side
and call number. There is no sharing of keys between elementary bits. The interactive
affine checks authenticate computation on these registers; the last packets below use
tags directly. A register value is never changed in place.

\smallskip
\noindent
\textbf{Scheduling convention.} Process lists in public order, Alice first where no
other order is prescribed. The only legal registers, coefficient lists, recipients,
challenges, lengths and uses are the ones specified by the circuit and the
subprotocols. Coefficients computed from a disclosure are used only \textbf{after}
that disclosure has been checked. Reduce affine expressions by XOR-cancelling
identical coordinates, and handle the empty vector by its public constant. For
disclosures use \S\,\ref{sec:3.1}, completing \emph{all} checks of one claim before
passing to the next. Where a particular value is required (e.g. zero), enforce that
value.

For an honest verification the only reaction to a detected failure is a generic stop;
no retry, position of a bad tag, or bit-by-bit report on a packet. The fixed schedule
can implement an expected next action following a check by a continue token and the
action, with a stop token in its place on failure. A stopped party has no further live
actions; any remaining traffic is padding. These conventions apply also to calls
inside preprocessing. At no point does an honest verifier evaluate a test of a
received claim against its \emph{own application input} or an expected application
output.

\smallskip
\noindent
\textbf{Preprocessing.} Prepare two distinct correlations \eqref{eq:9} for each AND,
in gate order, using \S\,\ref{sec:7.3}. Use Alice as the registrar of the test mask
tape and Bob as the second speaker. Open the mask bits, then the test positions in
increasing order, checking \eqref{eq:9} on each after its four openings. Use
lexicographic order for blocks, positions and combinations, with
$\delta_i,\gamma_i,P_i,Q_i$ in this order inside a block. A self-difference is the
constant zero. Do this before application registration; on any shortage or failure
abort. Both correlations for an AND have exactly the direction in \eqref{eq:9}.

\smallskip
\noindent
\textbf{Evaluation.} A wire $X$ has two private shares, denoted $X_A,X_B$, its value
being $X_A+X_B$. Each share is represented by a \emph{public affine expression on that
party's private register}. Local evaluation of such an expression is free; the
expression, not a separate self-reported bit, is the input of a check. In particular
keep vectors of coefficients, not recursively duplicated subcircuits.

\begin{enumerate}
\item
  Each party registers just its own input bits in order. For such a bit take that cell
  as the owner's share and zero as the other share. This is allowed because the cells
  themselves are hidden. Put constants on Alice's side and zero on Bob's. Complete all
  input registrations before the first gate. A party need never provide evidence of an
  external intended input.
\item
  For XOR take the two local sums. For $Z=XY$, each side $i=A,B$ registers a new $W_i$
  and proves by \S\,\ref{sec:7.2} that $W_i=X_iY_i$. Now use \eqref{eq:10} first for
  $(x,y)=(X_A,Y_B)$, then for $(x,y)=(Y_A,X_B)$, using the two designated fresh
  correlations. In each use Alice opens $\alpha$ and Bob opens $\beta$, both by
  checked affine disclosure. Denote the resulting shares by $s_i^{(1)},s_i^{(2)}$. Set
  \begin{equation}
    Z_i=W_i+s_i^{(1)}+s_i^{(2)}.
    \tag{11}\label{eq:11}
  \end{equation}
  No message claiming a new free value of $Z_i$ is accepted. The coefficients in
  \eqref{eq:10}, not the private correlation values, are public after the openings;
  \eqref{eq:11} is again affine on the respective register. In particular no choice of
  an operand, of a mask, or of a proof repetition is left to an application message.
\item
  \textbf{Bind both output lists before opening either.} For each occurrence of $X$
  for recipient $i$, the opposite party $j$ registers a fresh copy $b$ of $X_j$ and
  proves the affine assertion $b+X_j=0$. Use a different cell even for two occurrences
  of the same wire. These are the \emph{only} uses of the copies until the final
  packets. There is no opening of the recipient's own share to the other endpoint.
  Abort on any failure before proceeding.
\end{enumerate}

\smallskip
\noindent
\textbf{Output packets.} For a sent copy, transmit the bit $b$ and, for \textbf{every
unspent pair of this copy}, open both elementary bits with their entire tags. Check
all tags against their own tables, require the sum of each pair to be $b$, and require
the exact list determined by the prior checks. Never open a spent pair again, not even
its previously unopened half. Bundle the whole list for one recipient into one
dephased packet. A list of length zero still requires its canonical ready packet. A
recipient accepts only a complete valid packet and reconstructs each bit as the
received bit plus its own evaluated share. No test depends on this sum.

\begin{itemize}
\item
  Alice sends the packet for Bob first. On failure to receive and accept it, honest
  Bob aborts and sends a stop in place of his packet. On acceptance, Bob sends the
  packet for Alice and commits his private result at this send, with \textbf{no
  further condition} on Alice. The authenticated channel has ordinary delivery from an
  honest party to an honest party.
\item
  Honest Alice outputs her vector only on a valid second packet; otherwise she aborts.
  There is no response to the second packet. In particular neither side awaits
  acknowledgement of an output value. No honest partial result is released to a caller
  before the indicated output point.
\end{itemize}

This final use of unspent pairs avoids a need to equivocate an opening of a previously
used elementary tag, or to simulate a value-dependent complaint. Either recipient, if
corrupt, can of course inspect whatever part of a packet it receives.

\subsubsection{Public caps and integrity}
\label{sec:7.4.1}

Write $I$ for total input bits, $O$ for total output occurrences, and $a_C$ for the
number of ANDs. Let $B_\times=2a_C$ be the number of cross uses and
$B_{\mathrm{loc}}=2a_C$ the number of local products. In addition to
$s=\lambda+1,N=s^3,m_0=3\lambda,l=16\lambda$, take the following caps \textbf{for the
compiler}, distinct from the caps used internally by the transfer:
\begin{equation}
  \begin{aligned}
    R&=I+20N B_\times+(1+3\lambda)B_{\mathrm{loc}}+O,\\
    F&=(25N+2) B_\times+3\lambda B_{\mathrm{loc}}+O,\\
    P&=8l(F+1),\qquad N_E=2PR,\\
    Q&=\max\{1,\ 4N B_\times+m_0 N_E\}.
  \end{aligned}
  \tag{12}\label{eq:12}
\end{equation}
Indeed each cross preparation registers $16N$ declarations and $4N$ mask bits. The
tape and sampled declarations take at most $20N$ affine disclosures. Block checks take
$4s^2(s-1)$ and the two combination stages $s(s-1)+(s-1)$, together at most $5N$. Add
two disclosures per use. Each local proof registers one product and $\lambda$ triples
and makes at most three disclosures per repetition. Each output copy costs one
registration and one disclosure; final packets use the existing tables.

Each assertion has at most $R$ distinct cells. There are at most $lFR$ index samples
and at most $lF<P/8$ spent pairs in any cell. Reversal uses one forward call, so $Q$
forward \textbf{string} transfers used each for one bit suffice; leave any
overprovision unused. One can reserve positions for all calls by their public block
and ordinal, independent of actual test counts. All these sizes are polynomial with no
recursion through the batch's own checks. Serialize every packet with this schedule,
including deadlines and stops, before bounding any transport pad.

Consider the following enforced experiment in the bit-OT hybrid. It stores the actual
corrupt-side inputs/returns of all calls, including choices for all tags, not a
readout of the adversary's private state. Assign elementary bits and register values
by the two majorities of \S\S\,\ref{sec:7.2} and~\ref{sec:3.1}. Run ordinary checks
even on bad data. At an otherwise successful check, stop additionally if an opened
elementary bit differs from its assignment, an affine assertion differs from the
assigned evaluation, or a completed local proof asserts a false product. At passage of
a cross sample (including adequate count), stop also for $\lambda$ or more initial
defects. These changes, relative to the original experiment, cost in total at most
\begin{equation}
  \begin{aligned}
    \epsilon_{\mathrm{cir}}&={}N_E 2^{-\lceil m_0/2\rceil}+F(11/14)^l
            + B_{\mathrm{loc}}2^{-\lambda}+B_\times(3/4)^\lambda+\epsilon_{\mathrm{idx}},\\
    \epsilon_{\mathrm{idx}}&\le lFR\,2^{-2\lambda}.
  \end{aligned}
  \tag{13}\label{eq:13}
\end{equation}
Here and throughout, use bounded exact-on-success sampling as in \S\,\ref{sec:3.1},
charging the indicated exhaustion if compared with ideal sampling. The first term
follows by exposing the \textbf{first} different-bit attempt at a given receipt,
including attempts in the final bundle. At least $\lceil m_0/2\rceil$ unselected
independent table bits are required; they were never involved in earlier
verifications. A failed attempt cannot lead to another. No claim about independence of
different forgery events is necessary. The second and third terms are the conditional
challenge bounds of \S\S\,\ref{sec:3.1} and~\ref{sec:7.2}. For the fourth use
\S\,\ref{sec:7.3} with the \emph{actual} offered pairs or selected returns and
assigned declarations. One can first run all forced tests on these records with the
fresh tape before discarding stops. The estimate does not charge the event of a single
defective candidate.

These extra stops concern only new bad successes. The comparison lemma
in the introduction gives \eqref{eq:13} on their common prefixes,
including any reference, at original mass.

On a passing final copy all unspent pair sums must be its transmitted bit in the
enforced experiment. There are more than $P/2$ of them, so this is the assigned
majority, which by the earlier affine proof equals the prescribed share. Conversely an
honest sender always passes these checks with honestly supplied tables. For every
completed gate the enforced evaluations satisfy the circuit equations: \eqref{eq:9}
follows after the block checks and combination, and in \eqref{eq:10}
\[
  s_A+s_B=dv+\beta d+\alpha v+\alpha\beta=(d+\alpha)(v+\beta)=xy.
\]
Adding the two cross terms and the two enforced local products gives
$(X_A+X_B)(Y_A+Y_B)$. Induction includes constants, repeated operands and shared
subcircuits. Thus \textbf{every honest delivery} in this experiment is a correct
output on the honest input and the corrupt party's assigned input, whether or not that
party computed anything locally. This conclusion requires no assumption of honest
set-up contributions from the corrupt party beyond the enforced relations.

\subsubsection{Straight-line simulator in the bit-call hybrid}
\label{sec:7.4.2}

For either corruption run the original strategy on its supplied state.
Implement the bit calls internally, reading only the corrupt endpoint's
dephased requests. Only the circuit service remains in the ideal world.

\begin{itemize}
\item
  In preparation it may do the honest computations and samples in full. It keeps all
  corrupt assignments, OT inputs and returns, checks tags as an honest verifier, and
  uses the extra stops of \S\,\ref{sec:7.4.1}. For honest registrations keep instead
  the verifier's effective tag pairs. Use the parity sampler of
  Section~\ref{sec:3.1} with recorded tags and spent sets on every
  prefix, including adaptive indices, challenges and interruptions.
  An empty subset consumes nothing. A singleton has a unique opening
  vector for the requested parity.
\item
  Simulate honest input registrations without their bits. Extract all corrupt inputs
  at completion of their registrations. No ideal value is needed yet. For each gate
  maintain the corrupt affine descriptions \textbf{and their values}, and the honest
  descriptions only. On a corrupt local proof actually run the verifier, including the
  consistency stops, using the recorded choices and honest random tables. On an honest
  local proof use the two public laws following \eqref{eq:8}, supplying fresh
  registration interfaces and affine transcripts as above.

  On a cross use give the honest masked bit an independent fair value and use it for
  the entire checked disclosure. Verify the corrupt one against the designated
  expression as in the enforced process, with the true timing of extra stops. Compute
  the new corrupt share by \eqref{eq:10} and \eqref{eq:11}. If Alice is honest her
  disclosure is sent first, even if Bob stops before his; if Bob is honest and Alice
  fails her disclosure, he sends no live disclosure. In particular the simulator does
  not try to obtain two answers to a single challenge. For output binding, supply the
  honest registrations and proofs of zero, and enforce the corrupt ones as for a gate.
\item
  Stop with honest abort on a pre-output failure. Otherwise submit the extracted input
  once, getting just the corrupt output list. For an honest packet to $P$, set each
  transmitted bit to
  \begin{equation}
    b=C_P[\text{position}]+X_P,
    \tag{14}\label{eq:14}
  \end{equation}
  with $X_P$ the evaluated corrupt share. In every unspent pair of that copy sample a
  fresh fair left entry, take the right entry to be that bit plus $b$, and give both
  tags from the stored tables. Make a \textbf{joint} packet using the entire single
  ideal output. For a purported packet from $P$ run the honest checks, including the
  consistency convention.

  With corrupt Bob send the simulated first packet; request honest delivery exactly on
  passing the second. With corrupt Alice check the first packet; if it fails, send the
  prescribed stop, request abort and give no honest packet. If it passes, request
  delivery and send the second, with no opportunity for a subsequent Alice action to
  suppress Bob's output. The last case could equally postpone submission of Alice's
  input until her packet passes. This handles timeouts, refusals and empty lists. In
  no case is a report on the reconstructed honest value used.
\end{itemize}

For the distribution argument fix classical inputs only analytically,
carrying their subnormalized states. Apply the parity and spending lemma
of Section~\ref{sec:3.1} at each honest disclosure, using the actual
corrupt verifier tables even if adaptively correlated. Honest verifier
tables are independent of the application and used literally for failures.
This gives equality on prefixes. The fresh cells of each local product
have no other use, so the branch sampler of \eqref{eq:8} applies as soon
as its challenge is received.

At each cross use retain the preparation disclosures and corrupt data.
Section~\ref{sec:7.3} leaves one free bit, even if the simulator sampled
it internally during literal preparation. The honest operand depends
only on inputs and earlier used cells and coins. Translation therefore
gives a fresh fair disclosure even on a prefix ending there. Correctness
and the corrupt share then determine the honest share for analysis.
This share may recur in later operands, while the spent correlation
faces no further challenge. Induction uses a new correlation or proof
triple each time and requires no uniformity of intermediate wires.

At output binding the true honest assertions disclose only zero; in particular a spent
pair of a copy is not also used for its final opening. All its remaining pair coins
are fresh even conditional on the earlier proof. By wire correctness the vector of
honest shares sent to the corrupt party is precisely \eqref{eq:14}, including any
deterministic relations between repetitions or between the two lists. The corrupt
party can choose to fail after inspecting the entire vector if the order permits it.
The honest verification of the other packet uses no honest reconstructed value. The
ideal release rule thus gives the correct joint distribution of the honest output,
including $\bot$, and the entire corrupt view. This proves equality of the simulator
with the enforced experiment.

Summing over classical inputs and histories is valid with quantum side information:
each simulated next classical law multiplies the same incoming positive functionals
and the same outcome maps of the corrupt strategy are applied. The independence
statements were about these functionals, not about a classical hidden variable
description of quantum operations. Together with \eqref{eq:13} this gives a
statistical hybrid theorem for either corruption, including arbitrary subsequent
normal observations.

\subsubsection{Instantiation and end-to-end theorem}
\label{sec:7.4.3}

\noindent
\textbf{Real protocol.} Use \S\,\ref{sec:6} first if public authenticated links are to
protect against an exterior with two honest controllers. Compute its traffic bound by
serializing the remaining finite protocol with padding. Run \textbf{one}
\S\,\ref{sec:5} batch of $q_T=Q$ transfers for the random strings and choices of
\S\,\ref{sec:7.1}, for instance with $k=\lambda$ and $n=\lambda^2$ eventually. Require
completion before processing any of the random correlations; exchange canonical
batch-ready flags, with failure or missing ready treated as a stop. These flags attest
only to local protocol completion, never to a decoded value.

Execute preprocessing and evaluation above, replacing every call by \S\,\ref{sec:7.1}
using its unique position. For a reverse bit call send the extra reply of
\S\,\ref{sec:7.1} only after a completed forward call. Require the prescribed sizes
(use the first bit of the string as specified there; an honest receiver ignores other
decoded bits). Malformed transport or abort can stop a call before it has an effect on
further computation. The resulting two algorithms do \textbf{not} take a corruption
flag as input. All randomness for tags, test coins, sharings and proofs is fresh in
addition to that for the transfer. No further quantum interaction is required of an
honest endpoint.

\begin{theorem}[Directional active evaluation with abort]
\label{thm:directional}
  Under the locality, channel, advice and circuit conditions of this manuscript, this
  protocol realizes the circuit service of \S\,\ref{sec:7.4} against a static
  corruption with the following comparisons, for any polynomial family with public
  size caps. Let $\epsilon_{5B}$ be the statistical bound of \S\,\ref{sec:5.5} and
  $\epsilon_{5A}$ the distinguishing bound of \S\,\ref{sec:5.6} at the size including
  the continuation. Each includes its implementation errors. With the specified
  equipment access there are bounded-overhead simulators such that

\begin{itemize}
\item
  for corrupt physical Bob, the half distance on the joint outputs is at most
  $\epsilon_{5B}+\epsilon_{\mathrm{cir}}$, allowing unrestricted normal observation.
  The coherent-access requirement on Bob in the statistical setup remains in force.
  From certification onward even the continuation can be arbitrary normal processing
  on his side, at its given cost, with the prescribed classical message bounds;
\item
  for corrupt physical Alice, the difference for every admissible binary test is at
  most $\epsilon_{5A}+\epsilon_{\mathrm{cir}}$. The LWE comparisons include the
  \textbf{whole efficient continuation through this test}, with the honest output and
  framing. In particular this claim does not put an unbounded final test after her
  setup.
\end{itemize}

  The bounds are negligible. In the computational bound, more explicitly, one may sum
  the polynomially many \S\,\ref{sec:3.2} matched-submap errors and fresh H
  comparisons, the \S\,\ref{sec:1.4} forcing error, one public-sample comparison for K
  and the two column switches per dummy D bit (all at the complete compiled test
  sizes), plus the affine and sampling terms of \S\,\ref{sec:5.6}, $Qg e_a$ and
  $Q2^{-g/2}/2$. No term is multiplied by the inverse mass of an abort pattern. There
  is one use of the \textbf{batch} comparison, not one rewind of a setup per gate. For
  efficient adversaries all extra computational work of the simulators is polynomial.
  Their uses of input-free resources are exactly of the kind specified in
  \S\,\ref{sec:5.1}.
\end{theorem}

\begin{proof}
\begin{enumerate}
\item
  Work at the honest controller's plaintext endpoint, simulating the initialization
  literally on a single corruption as in \S\,\ref{sec:6.3}. In the first comparison
  leave the \emph{actual} subsequent application and test in place. Replace the
  offline batch by Theorem~\ref{thm:ot} with classical ideal random
  transfers. Include the ready exchange in the continuation. Keep all honest random
  input registers required in \S\,\ref{sec:7.1} and any classical channel work, but do
  not export the honest controller's private proof randomness or devices. On a failed
  batch the honest continuation only stops.

  For Bob's corruption, arbitrary use of the simulated state is covered by
  contraction. For Alice's, the entire later protocol, including the honest party's
  use of the random strings, can be run by the test at the key switches. This is where
  doing all honest equipment work \emph{before} fresh setup matters. Test input
  registers, classical application data and commuting spectators are covered by the
  finite-interface hypothesis; no algorithm for synthesizing an initial normal state
  is needed. In particular this comparison does not rely on replacing an honest random
  choice even \emph{conditionally} on a rare offline success.
\item
  Verify the hypotheses of Section~\ref{sec:7.1} in this replaced
  experiment. With corrupt Bob the offline simulator used just the
  extracted choice and its sampled string. Neither readiness nor any
  earlier call touches the complementary string at a reserved position.
  With corrupt Alice the simulator retains both effective strings.
  Neither the view nor any ready or abort decision uses the honest choice.
  Defer that fair bit until use. Consume each position once, even on
  interruption. Known padding supplies the remaining selected bits.

  The two samplers and the reversal in Section~\ref{sec:7.1} now give
  the exact corrupt-side records of Section~\ref{sec:7.4.2}, inductively
  for adaptive inputs. In particular $w$ precedes Bob's possible refusal.
  For a corrupt tag holder use the extracted choice and fresh verifier
  table, and for a corrupt verifier retain both entries until disclosure.
  These identities cost zero even on interrupted registrations and
  require no hidden online inputs or inversion of the conversion.
\item
  Apply \eqref{eq:13} and \S\,\ref{sec:7.4.2} to this classical call interface. The
  sole remaining ideal operation on application secrets is one circuit submission, or
  none on early abort. Ordinary triangle inequality on tests in the Alice case, and on
  functionals in the Bob case, proves the bounds. Reversing a call internally has not
  interchanged the physical roles in any computational comparison.
\end{enumerate}

With both controllers honest, couple the completed random transfers to correct ones at
cost $Qg e_a$ by \S\,\ref{sec:5.4}. With correct transfers all checks and decoding are
exact, except for explicit aborts. The additional honest shortage probability is at
most $B_\times e^{-N/2}$. Charge any sampler exhaustion by the corresponding union
bounds, in particular \eqref{eq:13}'s index term, rather than treating a possible
secret-dependent sampler failure as an ideal abort. Honest hardware completion follows
from \S\,\ref{sec:5.4}, with the initialization term of \S\,\ref{sec:6.1} if used.
With hostile equipment the non-abort error is still bounded by the transfer error plus
the pad-agreement and implementation errors.

In the private-channel case everything accessible externally before the classical
computation is input-free and no further device interaction is made. In the
public-channel case \S\,\ref{sec:6.3} substitutes uniform pads jointly with the
remaining interfaces. Up to the charged errors, only input-free initialization, test
and shortage aborts remain. Thus the exterior simulation there applies to the
\emph{entire} padded traffic and both private output lists. A corrupt party, by
contrast, was never assumed ignorant of a channel pad.

\smallskip
\noindent
\textbf{Sequential scope.} For a public polynomial cap on sequential uses one may
allocate a single larger offline batch, disjoint masks, tables, pad intervals and port
sets, with the sum of the call bounds \eqref{eq:12}. One can finish all input-free
preprocessing before the first application. Use distinct session labels and a fixed
public rule on abort (for example, stop the remaining schedule). Deferral of the
unused random correlations and independent masks in the proofs is then relative to
every earlier simulated prefix. A next classical input may be selected by a permitted
continuation of prior outputs with fresh coins still private.

Run the circuit simulators successively, with the same corrupt memory and one service
call at most per live application. In the statistical comparison sum \eqref{eq:13}
over applications by contraction; in the computational comparison include all later
dependence on the fresh instance in the original efficient test, then sum the
statistical errors. Equivalently a single circuit may contain arbitrarily many
sequential gate layers. This is not a concurrent, adaptive-corruption or general UC
claim, nor a license to introduce an unrestricted challenge-dependent device in a
later computational test.
\end{proof}

\section{Delivery, erasure, and an entropy constraint}
\label{sec:8}

In the plain two-party interpretation there is an obstruction to two-sided everlasting
delivery independent of any particular reduction. It concerns \textbf{simultaneous
specifications} of the two output marginals. It is independent of the computational
assumption, the Bell analysis and the length of a certificate. This is the
purifiability obstruction familiar from quantum two-party security (Lo~\cite{Lo}; see
also Unruh on everlasting security~\cite{UnruhEver}). Here is a direct entropy proof,
including the classical-channel and certification qualifications. It needs no
efficiency assumption on an operation taking one purification to another; no such
operation is used.

\subsection{Scope of the obstruction}
\label{sec:8.1}

Use classical-input bit OT, with the sender having \textbf{no output depending on the
choice}, the receiver getting its chosen bit, with abort. Use a passive reference, no
feedback from honest delivery and no side information about the inputs at setup.
Suppose:

\begin{itemize}
\item
  \textbf{Completion.} With honest implementations on independent fair sender bits
  $X_0,X_1$ and either fixed choice $c$, the probability of abort or incorrect
  delivery is at most $e<1/2$. A receipt required on a successful honest execution
  must also be produced with overwhelming probability.
\item
  \textbf{Purifiable endpoints.} There exists such an honest implementation with a
  finite pure initial resource distributed to the two sides (local ancillas included),
  local efficient algorithms, and ordinary quantum or authenticated classical
  messages. Each endpoint in the corruption class may retain its own local
  purification of its efficient computation, including private coins, and may
  internally generate its own input. Neither case requires retaining the other
  endpoint's purifying registers. A public classical message may have copies outside
  both parties; only a passive outside transcript is needed here. A prescribed public
  schedule can include stopping flags and padding.
\item
  \textbf{Everlasting privacy at delivery.} For a corrupted sender, its final view,
  without a report on the receiver output, must be within half distance $a$ of a
  common ideal marginal for either $c$. For a corrupted receiver its view jointly with
  the two independent classical input bits kept by the reference must be within half
  distance $b$ of an ideal experiment with at most one classical OT query. These are
  only \textbf{necessary} privacy consequences of statistical simulation of the
  residual state after efficient interaction, not full simulation definitions. The
  same machine/simulator must work without being told the honest secret. An
  unrestricted final observation in the predual norm is important.
\end{itemize}

The second bullet holds in the ordinary bare model of the proposed protocols. Honest
quantum implementations, including EPR sources and measurement circuits, have finite
efficient dilations. Local classical processing has a reversible implementation with
saved histories. An honest party can be required to maintain physical isolation among
its own devices. That requirement does \textbf{not} grant a trusted functionality at
the other, corrupt endpoint. The local purification condition concerns only operations
possible when that endpoint itself is corrupt.

A protocol relying on a compulsory, nonpurifiable action at \textbf{even a corrupt
endpoint} must specify the physical resource enforcing it. So must a protocol with a
third trusted classical controller of joint private data. Untrusted state distribution
alone does not supply such a resource. A finite tensor-product honest implementation
suffices for this argument about a class including all normal commuting strategies; no
approximation conjecture is involved.

\subsection{Quantitative necessary condition}
\label{sec:8.2}

Write $D(\rho,\sigma)=\|\rho-\sigma\|_1/2$ on finite registers,
$S(\rho)=-\mathrm{Tr}(\rho\log_2\rho)$ and $H(U|V)=S(UV)-S(V)$. Write $h_2$ for binary
entropy in bits and
\[
  g_d(t)=2t\log_2 d+(1+t)h_2(t/(1+t)).
\]
Under the bullets above one must have
\begin{equation}
  \boxed{1\ \le\ 2h_2(e)+g_2(\min(2a,1))+g_4(b).}
  \tag{O}\label{eq:O}
\end{equation}
Here and below normalized-state distances can always be capped at one. In particular,
the three errors cannot all tend to zero. To see this we give the details.

\begin{enumerate}
\item
  For states at half distance $t$, conditional entropies $H(U|V)$ differ by at most
  $g_{\dim U}(t)$. Indeed the positive and negative parts of the difference both have
  mass $t$. Adding the missing part to each state and dividing by $1+t$ gives two
  binary mixtures representing the same state. Dropping the classical mixing flag
  increases conditional entropy by between zero and the binary entropy of the flag, by
  strong subadditivity and the bound on the conditional mutual information with a
  classical flag. Use $|H(U|V)|\le\log_2\dim U$ for the two auxiliary states and
  multiply by $1+t$. The case $t=0$ is immediate. The function $g_d$ is increasing.
  Only finite systems are needed; one can test the real finite output registers and
  discard all other ideal systems.
\item
  For each fixed $c$, consider the mathematical pure vector $|\Psi_c\rangle_{AB}$ of
  the purified honest computation. The sender has an initial coherent uniform input
  with immutable orthogonal labels of the two bits, used as classical controls. Keep
  copies of \textbf{each} classical message at \textbf{both} endpoints, using the
  computational-basis copying isometry, with fresh immutable records. This is not an
  assertion that the classical channel transmits coherence. In either reduced state,
  different classical transcripts have zero cross terms because the other endpoint has
  an orthogonal record. Dephasing the channel, or making additional passive public
  copies, therefore leaves the needed marginal unchanged. Locally discarded histories
  at the traced endpoint can also be kept until tracing, by dilation and absence of
  later operations on the discarded registers. This gives two interpretations of the
  \emph{same} vector:
  \begin{itemize}
  \item
    $\rho_A^c$ is the sender marginal with private local purifications and the
    internally generated input, facing an ordinary honest receiver. In particular
    $D(\rho_A^0,\rho_A^1)\le 2a$.
  \item
    Reading both immutable input labels and tracing the rest of $A$ gives exactly the
    joint classical input and receiver state $\sigma^c_{X_0 X_1 B}$ with an ordinary
    honest sender and retained local receiver computation. Reading just one label
    gives its corresponding marginal. The unobserved other label is orthogonal on the
    traced side. This is also why a \textbf{classical} reference to a uniformly
    sampled input, not a coherent external OT input, suffices.
  \end{itemize}

  Both local computations through the endpoint have polynomial cost. In the first
  interpretation, using a private coherent input is allowed even if the prescribed
  external input interface is classical: the corrupt machine need not use an
  externally supplied input in its private computation. In the second interpretation
  there is no coherent choice requirement.
\item
  Let $\mathcal{D}_j$ pinch $A$ by the immutable label $X_j$. For either $c$,
  \[
    H(X_j|B)_{\sigma^c}=S(\mathcal{D}_j\rho_A^c)-S(\rho_A^c).
  \]
  Indeed projecting on one label leaves a pure conditional vector on $AB$, with equal
  marginal entropies. Include the Shannon entropy of that label in both block-diagonal
  entropies. Equivalently the right side is \textbf{minus} $H(Q|A)$ after
  isometrically copying this label of $A$ into one new qubit $Q$: tracing $Q$ pinches,
  while the joint entropy is unchanged. Step 1 thus bounds the variation of this
  quantity between choices by $g_2(\min(2a,1))$, without any factor for the workspace
  dimension.
\item
  Correctness and data processing give $H(X_j|B)_{\sigma^j}\le h_2(e)$: reading the
  prescribed output with a default bit on abort gives binary error at most $e$, so
  apply the binary Fano inequality. Use step 3 for $j=1$, retain $j=0$ as is, and use
  strong subadditivity. At choice zero this yields
  \[
    \begin{aligned}
      H(X_0 X_1|B)_{\sigma^0}&\le H(X_0|B)_{\sigma^0}+H(X_1|B)_{\sigma^0}\\
      &\le 2h_2(e)+g_2(\min(2a,1)).
    \end{aligned}
  \]
\item
  In the ideal one-query marginal the same joint conditional entropy is \textbf{at
  least one}. Prior to the query, the choice and private state are independent of two
  fresh uniform bits. Even retaining the query, its answer and all independent work
  leaves the other bit fair. Making no query, discarding information, postprocessing
  and abort cannot decrease that lower bound on the \emph{full} state. Step 1 with
  $d=4$ gives the lower bound $1-g_4(b)$ in the real marginal. This proves
  \eqref{eq:O}.
\end{enumerate}

\subsection{Which certificates are covered?}
\label{sec:8.3}

If the comparisons are stated on a subnormalized acceptance event with real missing
mass at most $r$ and half distance $s$ to a substate of the stated full ideal
experiment, the ideal missing mass is at most $r+2s$. By triangle inequality, the full
states then have half distance at most $r+2s$. This applies separately to the two
marginals above: local purification preserves the honest public distribution including
the certification decision. Thus a receipt accompanying ordinary honest successful
delivery, for example one for loss of the \textbf{unchosen} message, does not avoid
\eqref{eq:O} if both sides demand everlasting privacy on those runs. Nor does delaying
an unrestricted observation until the end of some additional efficient honest
conversation with this property.

By contrast a \textbf{delete instead of deliver} option need not satisfy completion of
a chosen output in the certified branch. Ordinary PKE deletion has exactly such a
distinction. Also, a statement that only the sender's data enjoy statistical
protection while choice privacy is computational supplies no vanishing $a$ in
\eqref{eq:O}. The inequality excludes neither sort of construction. It says nothing
about secrecy against an external eavesdropper when both controllers follow the
protocol. It is not a claim about every possible physical or ideal setup.

A universal two-party circuit evaluator with the proposed two-sided everlasting
privacy would in particular evaluate the Boolean multiplexer with no result at the
sender. A single session already has the above necessary conditions, with no
concurrency, no setup reuse and no ideal-world scheduling difficulty. Hence
strengthening sequential composition to UC cannot supply the missing simultaneous
delivery property. The obstruction is a property of the specification, not a claimed
failure of a directional construction.

\section{Erase \emph{instead of} deliver}
\label{sec:9}

The decision follows one common transmission. Certified erasure releases
the classical decryption material. Delivery uses the same masked fields
and one batch of Theorem~\ref{thm:ot}, without a second decryption
measurement. A receiver cannot read first and then certify erasure.
Section~\ref{sec:7} needs no such option.

\subsection{Interface and construction}
\label{sec:9.1}

Keep the batch, lengths and physical roles of Section~\ref{sec:5}.
After the prefix Bob issues one public batch command, \textbf{delivery}
or \textbf{E} (erasure receipt without output), or stops. Neither
command permits transition to the other, even on failure. A new invocation
requires fresh secrets, coins and devices. An honest command is independent
of private controller records. Delivery choices stay private.

The erasure receipt is the verifier's private acceptance decision, not publicly
verifiable evidence against a dishonest verifier. Section~\ref{sec:bilateral}
gives a different protocol for publicly endorsing directed transmissions.
Here a public status bit may be sent.
With a corrupt verifier the bit means only its report. There is no secret application
output or choice test in E. Stops in the prefix or E give no application result. On delivery
the abort and no-feedback conventions of \S\,\ref{sec:5} apply. In particular there is
no second delivery attempt after inspecting an output.

For the ideal comparison a corrupt Bob can elicit a delivery batch with one effective
choice per pair, or erase/stop with \textbf{no} input data returned, and may stop as
in \S\,\ref{sec:5}. A corrupt Alice learns the public command when issued, can stop or
report a status in E, and can supply one effective batch of \textbf{pairs} on delivery. The
public readiness/status messages and all corrupt outputs are simulated. No ideal
consistency between effective inputs in two counterfactual executions of a corrupt
sender is required. An honest sender uses the very same encrypted data in the two
branches. In addition to directional simulation we require indistinguishability on the
certified E substate with the actual classical secrets specified below. We allow the
full difference of input lists, not just a change of an unchosen string.

\smallskip
\noindent
\textbf{Common prefix.} Write $k'=\lceil\log_2\lambda\rceil^2$, $b=\lceil k/k'\rceil$
for $k\ge1$, and $q_E=2q_T b$. Use fresh \S\,\ref{sec:2} preparations of
$n_E=\lambda^4$ slots each, one per chunk of each alternative, with a single fresh
\S\,\ref{sec:2} key independent of \S\,\ref{sec:5}. Take the fixed canonical ordering
by transfer, alternative, chunk. Pad each $m_j$ by zeros to $bk'$ bits and write $M_h$
for the resulting chunks ($h=1,\ldots,q_E$). Alice generates the \S\,\ref{sec:2} key
pair and \textbf{independent} fair $k'$-bit unlocking strings $B_h$ for all chunks,
kept secret. Transmit the public key and the complete \S\,\ref{sec:2} encryptions, on
common passage, of
\begin{equation}
  M_h+B_h,\qquad Y_h=M_h+B_h+F_{s_h}(r_h).
  \tag{15}\label{eq:15}
\end{equation}
Here $r_h$ is the padded setting-zero word of that group and $Y_h$ is the actual
masked value \emph{inside} its encrypted fields. This includes all releases, flags,
public seeds and encrypted settings, with the allowed second-side information. As
usual the first records stay private. Check lengths, schedule syntax and the public
field formats before the command; failure or timeout stops. No incoming ciphertext is
routed to a first laboratory.

The prefix is a genuine encryption of both strings: with the classical key and $B_h$,
ordinary \S\,\ref{sec:2} decryption and addition of $B_h$ recover $M_h$ on honest
hardware. In particular a holder that merely stored a pristine honest transmission and
received these secrets could read \textbf{both} alternatives. There is no request for
a subset of their keys. The prefix key is sampled privately and used only for this
invocation, never supplied by the holder. The public key and header can be sent
together; \S\,\ref{sec:2} permits the chooser to ignore the key at nomination.

\begin{itemize}
\item
  \textbf{E.} Bob deletes by the \S\,\ref{sec:2} measurement prescription on every
  chunk and sends the whole ordered certificate list, with no prior release of any
  $B_h$, private key, settings, $Y_h$ openings or decision on a component. The honest
  verifier accepts exactly at complete, timely syntax and acceptance of \textbf{all}
  \S\,\ref{sec:2} checks (at most $\lfloor 2^{-62} n_E\rfloor$ checked disagreements
  per group). Only then return success and disclose \textbf{all} $B_h$, the actual
  \S\,\ref{sec:2} secret key, the actual encrypted field plaintexts including every
  $Y_h$, and the bit-encryption subset coins.

  There is no disclosure of $r_h$, its hash separately, $M_h+B_h$ separately, or an
  independent first record. These exclusions are not missing classical decryption
  keys. A refusal, failure or malformed command releases no secrets. Acceptance is
  fixed before disclosure; Bob cannot undo this event by refusing to read a response.
  No \S\,\ref{sec:5} correlation or application input is then sent. An honest Bob
  needs no delivery choice; he supplies the certificate only, and has no reaction to a
  final status beyond recording the report (invalid framing means stop).
\item
  \textbf{Delivery.} Never give the $B_h$ list. Alice opens the \textbf{existing} K
  encryptions of the $Y_h$ fields with their subset coins. Bob checks all these
  openings against the stored prefix with the public encryption equation before
  continuing. No decryption by his apparatus or complaint about a decoded choice is
  used. Write $Y_j^*$ for concatenation and truncation to the original $k$ positions
  of the chunks of alternative $j$ of a transfer. Use one fresh \S\,\ref{sec:5} batch
  of string OTs, at Bob's actual choices, on the sender's masks
  \begin{equation}
    W_j=m_j+Y_j^*=\operatorname{trunc}_k\big((B_h+F_{s_h}(r_h))_{h\text{ of }j}\big).
    \tag{16}\label{eq:16}
  \end{equation}
  On completion Bob adds $Y_c^*$ to the received mask at each choice $c$. This uses an
  opening of the prefix and the selected unlocking mask, not separate fresh
  ciphertexts of the two messages. Bob's E equipment and the further \S\,\ref{sec:5}
  ports are distinct. The unused prefix releases can be isolated without reading them
  on delivery. Put no prefix data in a \S\,\ref{sec:5} laboratory; the new preparation is
  input-free as in \S\,\ref{sec:5.1}. Even if a corrupt sender used a key permitting
  nonunique openings, only the actually verified $Y^*$ is used. A bad opening or
  failed call causes common abort. There is no future E disclosure on this branch.
\end{itemize}

Use private authenticated links, or the \S\,\ref{sec:6} protection with a cap
including this prefix, the maximum branch traffic and all secret disclosures, and the
corresponding timing and fixed padding. Use a single initialization \textbf{before}
the prefix. With one corruption the corrupt endpoint can of course see all plaintext
traffic to it. The finite circuit/advice requirement of \S\,\ref{sec:2} applies
through the command and, on E, through fixing the whole certificate (use a rejecting
completion for all non-E paths in this test). No secret key is available to the holder
at that point. On delivery the setup and continuation requirements of \S\,\ref{sec:5} apply
to the fresh batch. As in the other protocols, a joint initial normal state is
allowed, the ports are disjoint and the simulator uses the same input-free interfaces.

\subsection{Security and completeness}
\label{sec:9.2}

Combine Theorem~\ref{thm:ot} on delivery with the accepted-list
comparison of Theorem~\ref{thm:pke} on erasure.

\begin{theorem}[Delivery or certified erasure of both alternatives]\label{thm:option}
  For this protocol the statistical simulation error at corrupt Bob is at most
\begin{equation}
  \epsilon_{5B}+\epsilon_{\mathrm{del}}(q_E)
  \tag{17}\label{eq:17}
\end{equation}
  with the respective \S\,\ref{sec:5} and \S\,\ref{sec:2} bounds and their
  implementation allowances. In particular the certified E substate by itself has the
  no-query simulation with error $\epsilon_{\mathrm{del}}(q_E)$, with unrestricted
  observation and the above disclosures. At corrupt Alice the delivery comparison is
  computational with the \S\,\ref{sec:5} bound at the enlarged size; erasure by the
  honest controller requires no private choice and its responses can be simulated
  exactly. The two kinds of security have the same physical direction as before. Here
  and in \eqref{eq:17} use the supremal accepted distance at the given size, with the
  family of bounds \eqref{eq:D12}, not a claim that one fixed proof multiplier works
  for every inverse power.
\end{theorem}

\smallskip
\noindent
\textbf{Proof for corrupt Bob.} The simulator makes the common prefix literally on
\emph{zero} message chunks, with its own genuine key and uniform $B'_h$. It processes
E, including verification, stops and actual successful disclosure, literally. It makes
no delivery query in E. On delivery it opens its $Y$'s and uses the \S\,\ref{sec:5.5}
simulator. For a valid late choice \eqref{eq:4} it requests the corresponding ideal
message, adds $Y_{c_*}^*$ for the effective selected mask in \eqref{eq:16}, and needs
only a dummy for the opposite mask. Follow the prescribed stops. This is one machine,
not an ex post choice of which simulation to run.

To compare, split the joint functional by the classical command and the acceptance
event, \textbf{without renormalizing}.

\begin{enumerate}
\item
  Up to any disclosure of $B$, the prefix and its $Y$ openings have an exact coupling
  by $B'_h=B_h+M_h$. These are still independent uniform strings given the inputs and
  prior state. All device operations and header coins may be identical in this
  coupling. The command, failure behavior and E decisions use no $B$ separately. Thus
  prefix stops and all unsuccessful E branches agree, including any retained releases.

  On delivery the opening transcript agrees as well. Conditional on such a history the real
  delivery mask is the true $m_j$ translated by the common $Y_j^*$. Apply
  \S\,\ref{sec:5.5} with these classical labels and any entangled remainder of the
  preparation, before averaging over histories. The new questions and setup coins are
  fresh. Only the translated selected string is needed. This costs at most
  $\epsilon_{5B}$ on delivery. In particular it is \textbf{not} necessary to assert
  everlasting secrecy of an ordinary undeleted public-key ciphertext with its key
  withheld. The extra uniform $B$ and its nondisclosure on delivery are
  essential to this comparison.
\item
  On certified E do \textbf{not} use that coupling of $B$'s. Instead keep the
  \emph{same} independent list $B$ in the two experiments and use \S\,\ref{sec:2} with
  the two nominated lists $(M_h+B_h)_h$ and $(B_h)_h$. The prefix was made with one
  independent key. The certificate producer selects the command from
  its permitted view, with no separate access to the selected plaintext.
  The common rule rejects every command except E and requires the whole
  list to pass. The comparison keeps the original command mass. The list
  $B$ may be a private independent label carried to the end and then disclosed, as may
  other independent coins.

  For fixed classical external inputs the nomination can be hardwired with these
  labels independently of the fresh key. A correlated input-reference ensemble follows
  by the uniform comparison and summation. The simulator's E substate with the
  disclosed $B'$ has the second law. Thus the cost, \textbf{including the probability
  of obtaining the receipt}, is at most $\epsilon_{\mathrm{del}}(q_E)$. In particular
  the two accepted substates for any two lists at a common prior can also be compared
  directly by nominating their two $B$-translates. The certificate can have depended
  jointly on every ciphertext and every public seed. Summing the branch costs proves
  \eqref{eq:17}.
\end{enumerate}

\smallskip
\noindent
\textbf{Proof for corrupt Alice.} The simulator receives the same prefix on the same
interfaces, checks it as prescribed, and uses the public command. In E it makes the
actual prescribed measurement request on the provided equipment and sends the
certificate. No sender honesty, specified distribution of that equipment's answers, or
delivery choice is needed. A corrupt verifier can misreport acceptance or send
malformed disclosures; the simulator records the same report or stop. On delivery the
simulator verifies the openings, then runs \S\,\ref{sec:5.6} and on success submits
both effective strings
\[
  (W'_0+Y_0^*,\ W'_1+Y_1^*)
\]
per transfer, with $W'_j$ given by \eqref{eq:5} for the fresh batch. The prior prefix
and openings are just auxiliary history for that batch. The \S\,\ref{sec:2}
finite-interface restriction through E certification concerns the holder of an honest
encryption, not the honest Bob apparatus used against a corrupt Alice. Translation of
the final output and any allowed test are efficient continuations of its computational
comparisons. The simulator has not used the private choice and there is no
choice-dependent failure report. This argument deliberately does not test an alleged
sender's decryption secret on a private receiver state.

\smallskip
\noindent
\textbf{Honest controllers.} For honest hardware, add $q_E$ times the \S\,\ref{sec:2}
honest rejection bound to the applicable initialization and \S\,\ref{sec:5} bounds.
All certified words have zero checked errors, and \eqref{eq:16} is exact. On delivery even
hostile equipment cannot introduce a new accepted error at the translation: only
correct classical openings are used, so \S\,\ref{sec:5.4}'s $q_Tg e_a$ bound applies,
in addition to any pad-agreement error. In E acceptance may fail under sabotage, but
never creates a chosen output.

With private channels the apparatus receives only the prescribed key-independent
instructions, and all transmissions to outside quantum equipment are input-free. With
public transport the exterior argument of \S\,\ref{sec:6.3} includes the \emph{entire}
future port collection and the confirmation/abort traffic: after pad replacement the
exterior sees independent masked classical traffic, and only the public command if
made visible. In E the certificate measurement uses only the schedule and setting one;
on delivery all further quantum actions are input-free.

Honest stops can be simulated without application secrets up to the already charged
errors. Thus there is no additional secrecy assumption on the source. As throughout,
no release of a first laboratory or its record, no later publication of both delivery
masks, and no reset of the mode decision is promised. This is precisely the
distinction from simultaneous everlasting \textbf{delivery} in \eqref{eq:O}.\qed

\section{Bilateral certified deletion}
\label{sec:bilateral}

Section~\ref{sec:9.1} records a private decision. Here either party
can show a third party what the other approved, with one command per
direction in a common record. Evidence must arrive before the settings
and remain checkable afterwards. We commit to the whole opening and
include it in privacy. The peer's final signature lies outside the
signed body, so each party checks the other's signing material under
a matrix of its own choice.

\subsection{Transactions, decisions and receipts}
\label{sec:transaction}

The controllers are Alice and Bob, indexed by $0$ and $1$. Fix
$\lambda\ge 2$, identities, roles, a session label, the list of directed
transmissions (at most one per direction) and public bit lengths. A list
of strings in one direction can be concatenated with its public layout.
Lengths and the number of uses are polynomially bounded. Each honest
controller uses fresh keys and a unique local identifier for each
transaction. As in Section~\ref{sec:5.1}, the classical links are timed,
authenticated and dephased. Here the classical conversation can be
observed publicly. The quantum link may be hostile. A missing, repeated,
out-of-order or malformed packet stops the honest process. Each signature
slot is used at most once, even if the session fails.

An honest issuer encrypts a classical message. Its ciphertext consists of a
quantum transmission and classical fields including a commitment to the
decryption key. The holder may stop or issue one of two public commands.
\begin{itemize}
\item \textsc{Read} requests the key for ordinary decryption.
\item \textsc{Erase} supplies signed deletion evidence before key release
and yields no message output.
\end{itemize}
The honest issuer releases the same key on either successful branch. On
\textsc{Erase} it checks the evidence first. We call its decision to
open after this check the \emph{release decision}. A full \emph{receipt}
contains the evidence, both parties' earlier authorizations and both
final endorsements. Statistical privacy at the honest issuer's actual
decision holds even if the last signature never comes back. A later
public presentation has a separate computational integrity guarantee
for the exact endorsed record under an authenticated honest root.
A private fingerprint tests equality to a record already completed locally.
Issuance cannot establish arrival of the last packet, an issuer's private
state, or erasure after a prior \textsc{Read}. Freshly authorized related
transactions remain possible.

The public verifier checks every classical field, including the commands,
generation settings, committed key openings and exact agreement at the
check positions. It never needs the first laboratory's private data word.
The transcript identifies the quantum transmission by its labeled slots.
It makes no assertion that an unknown state has a particular classical
description.

\subsection{Physical and computational interfaces}
\label{sec:bil-model}

Use the common model and Section~\ref{sec:2.2} for every choice and
history. Each fresh pair of issuing labs may retain sequential memory
and share arbitrary initial entanglement across pairs, without later
inputs from other ports or protocol steps. First records and unused work
stay private. Releases enter a distinct receiving port, possibly one
joint instrument for the transmission. After receipt an honest port is
closed to extra input and replies only as prescribed to its controller.
The prescription does not constrain a corrupt holder. Statistical claims
allow arbitrary normal processing, including type~III algebras and
non-Connes-embeddable finite factors, at original mass.

Only public integrity uses the finite interface, through the tested
presentations and efficient collision checks. The averaged effect bound
allows prior normal preparation but excludes unrestricted processing of
a fresh challenge by the presenter's devices.

We arrange the quantum transmissions and closing of the honest receiving
ports before fresh authentication matrices. A fixed \textsc{Erase} request to the
honest apparatus can be presampled for the integrity reduction, since it
depends only on the earlier schedule. Its unobserved result on other paths
has nonselective action fixing the exterior. \textsc{Read} measurement is local with
no subsequent public feedback. The statistical statements do not use this
computational scheduling argument.

\subsection{Security experiments and result}
\label{sec:games}

Allow one statically corrupt controller or an exterior observer when
both are honest. A corrupt party controls its endpoint and may retain
all auxiliary systems and transcript copies. Honest controllers use
fresh independent coins and private storage with secure disposal.

\paragraph{Privacy experiment.}
Before execution fix a set $S$ of $h=|S|$ honestly issued transmissions
by transaction and direction. Marks cannot be chosen from the transcript.
Under one prior nominate two equally shaped lists of honest payloads
$M^0,M^1$ with $M_j^0=M_j^1$ for every $j\notin S$. Keep both nominations
as classical labels with the same joint side information, including the
reference. In experiment $b$ the issuer encrypts $M_j^b$. Supply the same
application information, honest commands and other honest inputs in both
experiments. The honest application makes no other use of a marked
plaintext and cannot signal it through a command.

Keep the substate on which no key for $j\in S$ was sent for
\textsc{Read}. Include stops, failed checks, all public fields,
actual \textsc{Erase} disclosures, commands
and residual adversary and reference systems. The experiment may end
immediately before an opening, even one requested for \textsc{Read}.
One may select further recorded events, such as completion of all receipts,
without renormalizing.

Keep all remote outputs, including those of other fresh transactions.
For instance the holder may try, as issuer, to make another transmission
decrypt to a function of the erased challenge. A test of this relation
may use both nominations and genuine new authorizations. No independence
of the two public records is assumed.

\paragraph{Public integrity experiment.}
A participant's \emph{root} is its fresh verification key together
with its identity, role, identifier and parameters
(Section~\ref{sec:framing}). Designate the honest issuing instances by
index before key generation. Sample fresh honest keys in the experiment
and retain the realized roots as joint classical labels. Check a claimed
endorsement against the authentic root at that index, with no substitution.
The win probability averages over honest key generation. There is no
uniform bound conditional on each realized verification key. The presenter
may supply the peer's key and other context. List the exact strings signed
by each honest controller in time order by root and stage. Allow polynomially
many bounded-length adaptive presentations during interruptions, after
earlier presentations or after all openings. Any of the following wins.
\begin{itemize}
\item An unissued endorsement verifies in an honest slot. This includes a new
signature on an already signed string.
\item A verifying receipt has a body the controller did not approve, two
distinct verifying receipts are exhibited under the same honest root, or
a changed copy of a locally completed receipt passes public verification.
This includes replacement of a dishonest participant's \emph{own} final
signature.
\item Two distinct openings are exhibited for one key commitment, or two
distinct payload witnesses are exhibited for the same classical ciphertext,
under the matrices fixed by the honest controller. This binding test is
available even before the last signature.
\end{itemize}
Thus the experiment covers splicing, changes of role, session or peer,
and substitutions of any command, ciphertext, evidence, opening or coins.
An exact replay has the same identifier. A consumer requiring at-most-once
execution must keep a set of spent identifiers.

\paragraph{Local experiment.}
After completing a record an honest controller retains a short private
summary. The presenter may perform unbounded computation and observe
the decisions on at most $Q$ adaptive presentations of length at most
$N_{\rm rec}$, the public bound on record length. A win is acceptance
of a string different from the completed one. Incomplete transactions
have no locally acceptable record.

\begin{theorem}[Bilateral deletion and exact receipt integrity]\label{thm:bilateral}
Under the stated isolation and channel conditions the protocol of
Section~\ref{sec:receipts} has the following guarantees.
\begin{enumerate}
\item Designate $H$ honest root indices before key generation, with
$c=3$ slots per root and at most $Q$ candidate signatures per position.
The public win probability for the exact endorsed record, averaged over fresh key
generation, is at most \eqref{eq:bil-public}. The reader checks the
realized root at its designated index. A conflict of openings or
payloads requires both witnesses. The record certifies issuance and
does not certify arrival of the last packet or a party's private state.
For polynomial caps on record lengths, uses and presentations this
bound is negligible under plain decisional LWE
at the finite interface of Section~\ref{sec:bil-model} through the tested
presentation. The reader needs an authentic verification key for the
asserted endorsement, with no registration authority or trusted public
setup.
\item Before execution fix the set $S$ of marked honest transmissions
by transaction and direction. Under one prior retain both equally shaped
nominations $M^0,M^1$ as labels and require $M_j^0=M_j^1$ for every
$j\notin S$. Keep the side information, honest commands and remaining
honest inputs common, with no other application use of a marked
plaintext. For arbitrary normal processing throughout, the half predual
distance on the substate where no marked key was sent for \textsc{Read}
is at most
\begin{equation}
  \epsilon_{\rm priv}
    = 2\sum_{j\in S}(2\delta+\eta_{n_j}),\qquad
      \delta=2^{-\lambda-1}.
  \tag{B1}\label{eq:bil-privacy}
\end{equation}
Here $n_j$ is the number of slots for direction $j$ and
$\eta_n$ is given by \eqref{eq:bil-eta}. The bound includes the
issuer's actual \textsc{Erase} decision and true opening even if
the transaction stops before a receipt is complete.
For the same $S$ fixed before execution, one straight-line simulator
uses $0^{|M_j^0|}$ on $S$ and the common $M_j^0=M_j^1$ for $j\notin S$,
leaving both prior labels and every other input unchanged. For
verifying \textsc{Erase} receipts
presented for all of $S$ under the public game's restrictions, the bound
is $\epsilon_{\rm priv}+\epsilon_{\rm pub}$ at original mass.
\item For a completed record, with polynomial bounds $Q,N_{\rm rec}$,
the local win probability is at most $Q N_{\rm rec}2^{-\lambda}$ with
$O(\lambda)$ private bits, without a computational assumption.
\end{enumerate}
Honest parties with the specified equipment complete with overwhelming
probability. With honest controllers and arbitrary equipment, an incorrect
\textsc{Read} output has probability at most $2^{-\lambda}$ per direction.
Sabotage may prevent completion.
\end{theorem}

Section~\ref{sec:statistical} proves privacy. Section~\ref{sec:integrity}
proves integrity and correctness, charging exceptional public presentations
separately in Section~\ref{sec:peer}.

\section{A protocol for signed deletion receipts}
\label{sec:receipts}

The issuer commits to a secret matrix before the evidence and must
open consistently even after a selective stop. Notation here is local
to Sections~\ref{sec:bilateral}--\ref{sec:integrity}.

\subsection{Matrix digests and key commitments}
\label{sec:digests}

Binary addition is XOR. For digests transpose the sample matrix of
Section~\ref{sec:1.1} and compute its products modulo $q$. Here
\[
 b=b_q,\qquad m_0=M=(\lambda+1)b+2\lambda,\qquad
 \ell=\lambda b,\qquad u=m_0-\ell .
\]
For uniform $A\in\mathbb{Z}_q^{\lambda\times m_0}$ compare
$(A,A^\top s+e)$ with $(A,v)$ under exactly that law. Use
$\epsilon_{\rm LWE}$ at the size including the indicated reductions.
The bilateral protocol opens no LWE ciphertext.

Define $f_A(x)$ on $m_0$ bits to be the canonical $\ell$-bit serialization
of $Ax$. For $G_A(x)$ on arbitrary strings, left-pad
$x\,0\,1^{|x|}$ by the least number of zeros making its length a multiple
of $u$. Start at $\ell$ zeros and update by applying $f_A$ to the current
state followed by the next $u$ bits. Return the final state. If distinct
inputs have the same digest, trace the last transitions backwards while
the block inputs agree. Either a compression collision occurs, or one
padded word is a suffix of the other. The run of trailing ones determines
the original length, so the latter implies equality. This gives an
efficient reduction even across lengths.

\paragraph{Collision bound.} For uniform $A$, the probability of producing a
collision is at most
\begin{equation}
 \kappa=\min\left\{1,\frac{\epsilon_{\rm LWE}+
  2m_0 e^{-\pi\lambda^2}/(1-e^{-2\pi})}
 {1-(2m_0\lambda^2+1)/q}\right\}.
  \tag{B2}\label{eq:bil-collision}
\end{equation}
Use $\kappa=1$ when the denominator is nonpositive. Indeed, give the
algorithm just the matrix, keeping the challenge column aside. A
compression collision yields a nonzero difference $z$ with entries in
$\{-1,0,1\}$ and $Az=0$. Test whether its pairing with the column is within
circular distance $m_0\lambda^2$ of zero, rejecting if there is no
collision. In the LWE case the test passes on a collision unless an error
exceeds $\lambda^2$ in absolute value. Bounding the normalizer below by
one and summing the geometric majorant for the two tails gives the
numerator's second term. In the uniform case a nonzero coordinate of $z$
is a unit, giving exactly the stated interval fraction when the denominator
is positive. Subtraction proves \eqref{eq:bil-collision}. The denominator tends to one. One
can collect polynomially many potential violations and use the first
collision for this matrix, with the collection cost in the circuit size.

Each controller $i$ contributes its own independent uniform matrix $A_i$
when honest. After both are fixed put
\[
       g(x)=(G_{A_0}(x),G_{A_1}(x)).
\]
Even if one matrix is arbitrary, a collision of the pair includes a
collision under the honest matrix. Privacy below will hold for \emph{every}
fixed choice of both matrices.

\paragraph{Hiding calculation.} Let $x$ be a fresh uniform $d$-bit string,
$g_0(x)$ any $a$-bit function, $U$ a fresh fair $t\times d$ binary matrix.
The distance between $(g_0(x),U,Ux)$ and the same first two fields followed
by independent uniform bits is at most
\begin{equation}
                   \tfrac12\sqrt{2^{a+t-d}}.
  \tag{B3}\label{eq:bil-hiding}
\end{equation}
On a fiber of size $s>0$ the expected squared Euclidean deviation of the
output law from uniform is $(1-2^{-t})/s$. This follows by expanding the
collision probability and using $\Pr[Ux=Ux']=2^{-t}$ for distinct inputs.
Cauchy--Schwarz over the output letters, then over the fiber masses $s/2^d$,
gives \eqref{eq:bil-hiding}. Arbitrary side information fixed before sampling $x,U$ can be
retained, by applying the calculation for each classical branch and
multiplying its positive functional by the classical probabilities.

To commit to a $t$-bit classical key $K$, choose $z$ uniform of length
$D=2\ell+t+2\lambda$ and a fair independent $t\times D$ matrix $V$. Send
\begin{equation}
            {\cal C}(K)=(g(z),V,K+Vz).
  \tag{B4}\label{eq:bil-commit}
\end{equation}
Open by $(K,z)$, checking lengths and both equations. Two distinct openings
entail distinct $z$ and a collision under either contributing matrix.
By \eqref{eq:bil-hiding}, replacing the last field by a fresh uniform string costs at most
$\delta$, retaining $K$. There is a precise way to carry the opening
through this replacement. Given $K$ and the public fields, sample $z$
uniformly from the full consistent fiber, with a fixed default on an empty
fiber. Keep this same conditional kernel on both sides, invoking it only
at disclosure. The real joint law is unchanged and the comparison costs
only $\delta$, including any later verification failure. This kernel is
for a distance calculation. Neither the protocol nor its simulator has
to invert a digest.

\subsection{Framing and one-time signatures}
\label{sec:framing}

All objects below have unambiguous fixed-width fields at the selected
parameters. Use distinct stage and role codes, ordered tuples with the count
and bit length of each variable field, and canonical big-endian integers,
binary matrices in row order, and group and slot order fixed at initiation.
For example one may use $1^j0$ for every nonnegative length $j$ and
the exact stated field bits after its length. Reject extensions, aliases
and superfluous fields. The public protocol fixes the code tables and field order. Include identities, local identifiers, application context,
directions and public sizes in the header. Flags, receipt data, and any
public schedule or readiness fields are included as well. Fixed padding is
determined by the record. There is no unsigned optional attachment.

A controller's \textbf{root} consists of its identity, instance identifier, role,
parameters, $A_i$, and a primary array. For each of three distinct slots
(header, response, final), each $j=1,\ldots,\ell$ and each $b'\in\{0,1\}$
draw independently
\[
       w_{i,\mathrm{slot},j,b'}\ \leftarrow\
                       \{0,1\}^{2\ell+2\lambda}.
\]
The primary array contains $G_{A_i}(w)$ in these positions. Exchange roots
on the authenticated link. Each side then sends, for exactly the same
array, the secondary values $G_{A_{1-i}}(w)$. Freeze both arrays before
using a slot. Both roots and all secondary values are part of the
transaction. To sign a string $S$ compute
$G_{A_i}(\operatorname{encode}(i,\mathrm{slot},S))$ and send the ordered
list of the $\ell$ secrets selected by the digest bits. Verification
checks both digests of every secret in the indicated positions. Never
answer twice for a slot. This is Lamport's selective disclosure principle
for one-time signatures~\cite{Lamport}, with two digest checks for each
disclosed entry. Section~\ref{sec:integrity} proves security even when
the peer chooses its matrix maliciously.

A party learning the other's root authentically can retain it, or a reader
can verify relative to such a root. There is no inference of an identity
from a self-declared new key. As specified in Section~\ref{sec:stages}, the parties complete
the physical preparation before exchanging roots.

\subsection{Ciphertext and decryption}
\label{sec:ciphertext}

For a direction with payload length $p$, set
\[
        d=p+2\ell+3\lambda,\qquad n=2^{16}(d+\lambda),\qquad
        \omega=(2+\sqrt2)/4,\qquad w_*=\omega-2^{-16}.
\]
For each of $n$ slots the issuer privately draws, independently, a fair
test/generation flag and a fair bit $x$. The first laboratory gets only
$x$ and answers $a$. On test, the second gets an independent fair $y$ and
answers $b'$ for the CHSH check $a+b'=xy$. On generation it gets a release
instruction and supplies a system for the holder. Neither laboratory gets
future questions, the other record, the message or feedback. The first
never gets the current flag. Use a fixed deadline and default bits for
device answers. Require at least $n/4$ tests, win fraction at least $w_*$
and at least $n/8$ generations at each setting. The algebraic score cutoff
can be compared exactly by sign tests and squaring. A failed preparation
stops. On passage send the flags and labeled releases, with no tally.
Even the full second-side information can be given to the adversary.
Finish reception and isolate each honest receiving port from further
outside input, before exchanging the roots. Any adversarial preparation
with legal framing in the other direction is allowed.

Use length-$n$ words padded by zeros. Let $\theta$ be the generation
settings, $r$ the answers on setting-zero generations and $a^{(1)}$ the answers
on setting-one generations, with zeros elsewhere in each word. After the root exchanges the
issuer draws independent uniform
\[
       L\in\mathbb{F}_2^{d\times n},\qquad B\in\mathbb{F}_2^d,\qquad
       U\in\mathbb{F}_2^{p\times d}.
\]
Let $P$ project onto the first $\lambda$ coordinates. Form
\begin{equation}
 \begin{aligned}
       X &= B+Lr,\qquad K=(\theta,a^{(1)},L,B),\\
       C &= \big(g(X),PX,U,M+UX,{\cal C}(K)\big).
 \end{aligned}
  \tag{B5}\label{eq:bil-ciphertext}
\end{equation}
Here $M$ is the payload and \eqref{eq:bil-commit} uses fresh coins with
$t=2n+dn+d$. Send $C$. This fixes the entire ciphertext before the
command. In particular $L$ has already been used and committed. The
extra bits $PX$ are included in the entropy cost. No later randomness
is needed for decryption.

Given a key opening and the stored systems, ordinary \textsc{Read} decryption asks
the isolated apparatus for its word at the generation settings $\theta$.
Give the apparatus only the schedule and settings. Let $r'$ be the padded
setting-zero part of its reply. Form $X'=B+Lr'$ and verify $g(X')$ and
$PX'$ against \eqref{eq:bil-ciphertext}. Output the fourth field plus $UX'$ only on success.
There is no public decryption report. For a classical payload opening,
a witness $X'$ must pass those same checks and gives just that message.
Thus $X$ is the encoded secret under the quantum mask. It is never sent
as a separate key or record.

\subsection{Endorsements and key release}
\label{sec:stages}

Use the same ordered stages in both directions. The order so far is
preparation and receipt of the systems, roots, secondary arrays, then
classical ciphertexts. Within any stage take
controller 0 first when both have a packet. A later sender may inspect
earlier packets. No simultaneity assumption is needed.

\begin{enumerate}
\item Assemble $T_0$ from the complete public header, both root and secondary
   exchanges, schedules and all the classical ciphertexts. Check syntax,
   public counts available now and local agreement with the exact record.
   In particular require at least $n/4$ tests and at least $n/4$
   generations per transmission, then check the two separate generation
   counts when $\theta$ is opened.
   Both sign $T_0$ in the header slot. Require both signatures. Write $T_0^+$
   for $T_0$ with these ordered signatures.
\item For each direction the holder signs $(T_0^+,\mathrm{direction},D)$ in
   its response slot. For \textsc{Read} the field $D$ is the command with no word.
   For \textsc{Erase} the honest holder requests setting one on \textbf{all} generations,
   returning the resulting word $\pi$ in $D$ with zeros on tests. An
   honest issuer has disclosed neither settings nor key. All
   signed responses are due before openings. Require exact syntax and
   signatures. A holder has at most one response slot to use.
\item For \textsc{Erase} an honest issuer requires, on its own outgoing transmission,
   \begin{equation}
                \pi_j=a_j\quad\text{on every generation with }x_j=1 .
  \tag{B6}\label{eq:bil-agree}
\end{equation}
   A failed check stops with no opening by that issuer. For \textsc{Read} there is
   no such check. Each issuer still participating sends the \emph{actual} $(K,z)$
   opening of \eqref{eq:bil-commit} in order. No secret is sent on a failed outgoing check
   even if a peer has already opened. No second command is possible.
   In either mode check \eqref{eq:bil-commit}, padding of $\theta,a^{(1)}$, both generation
   counts and all public formats. On \textsc{Erase} also check that $a^{(1)}$ is
   exactly the restriction of $\pi$ to the setting-one generations,
   padded elsewhere. A stop after a first opening cannot annul it.

\paragraph{Why sign the whole word?}
For fixed settings and first answers, let $m$ be the number of
setting-zero generations. Equality \eqref{eq:bil-agree} and the padding rule admit
exactly $2^m$ raw words. On passage $m\ge n/8$. A private status bit
does not identify which one the holder sent. The holder signs its exact
response and both parties sign the body containing that response.
\item Let $T$ be the whole $T_0^+$, the ordered responses \textbf{with} their
   signatures, and the complete ordered openings. Each party verifies the
   complete record and checks exact equality to what it sent and received.
   If successful it signs $T$ in the final slot. The final record
   $R=(T,\sigma_0,\sigma_1)$ has the two ordered final signatures.
   A party checks a received final signature before treating $R$ as
   completed. Private \textsc{Read} decryption can take place after the public
   exchange, with no further public use of its result. A holder with an
   opening already has the power to decrypt, regardless of later stops.
\end{enumerate}

Public verification parses this exact record, checks the supplied authentic
root in its slot, verifies all the above public conditions and signatures
from scratch, and reports the commands by direction. Only an \textsc{Erase} entry
is a deletion receipt. It does not attest to a private CHSH score of a
dishonest issuer. The honest issuer locally enforces the score before it
sends the systems. An honest holder issues \textsc{Erase} evidence only for its
own pinned header and signs the final body only after all public checks.
The full record carries every classical decryption field and the genuine
commitment coins. In particular, storing a pristine honest ciphertext and
getting the \textsc{Erase} opening \emph{without} having to give \eqref{eq:bil-agree} would permit the
same decryption as \textsc{Read}.

\section{Statistical privacy under exact agreement}
\label{sec:statistical}

A fair row $L$ gives a fair bit $Lr$ for each fixed nonzero $r$.
For $n\ge2$, however, each realized row has a nonzero kernel vector
$r(L)$, so $Lr(L)=0$. We have to justify the independence required in
Section~\ref{sec:observe}, since the real issuer already used $L$ in \eqref{eq:bil-ciphertext}.

Fix $j\in S$. Switch only its nominated message or replace it by
equal-length zeros. Hold every other input at its current value in
the hybrid. Conditional statements below about fresh classical randomness
are equivalently the indicated sampling orders multiplying the positive
branch functionals. We never divide by the passing mass.

\paragraph{Hiding the committed key.} Apply \eqref{eq:bil-hiding}--\eqref{eq:bil-commit} to
the target key with the opening kernel of Section~\ref{sec:digests}, at cost $\delta$.
We retain $K,X,U$, the other public information and the prior
systems because the commitment coins are independent of all of them.
At this intermediate step its public fields can be made by choosing an
independent dummy $z$ for $g(z)$, a fresh $V$, and a fair last field.
Discard the dummy $z$. Only the conditional kernel will supply opening
coins. Signatures are produced on the fields actually present. An opening
on a zero-probability fiber in this comparison may fail and the subsequent
protocol performs its ordinary checks.

Here is the exact change of coordinates that allows a late-seed argument.
At each fixed first record $r$,
\begin{equation}
              (L,B)\ \longleftrightarrow\ (L,X),\qquad
              B=X+Lr
  \tag{B14}\label{eq:bil-change}
\end{equation}
is a bijection preserving the uniform product law. The classical capsule
can now be formed with an independent uniform $X$. Before the key opening,
neither $L$ nor $B$ separately has been used in any visible or controlling
action. This includes the signatures on the header and the evidence.
The issuer's \textsc{Erase} decision uses only the schedule, settings, $a^{(1)}$,
the public data and the received evidence. It never tests a proposed
plaintext. One can defer sampling $L$ altogether.

\paragraph{The exact-agreement estimate.}
The response may be chosen jointly with residual quantum memory.
We first prove a uniform late-matrix bound, then apply it to the
preceding change of variables.
Take a single honest preparation. Temporarily force the public pass
indication. Before any first information except flags is given, let a
remote strategy produce a classical padded word $\pi$, with arbitrary
residual memory. It may use the entire second record, the releases,
spectators and independent data. Stops may be completed with defaults
and rejected. Restrict to passage, \eqref{eq:bil-agree}, and any early remote restrictions.
Now reveal the settings. A fresh independent fair $d\times n$ matrix
$L$ and the word $Lr$ are given out. We will bound the half distance
for replacing $Lr$ by independent uniform bits, keeping $L$, the word
$\pi$, settings and remote memory. In this lemma the seed is independent
until the word is fixed. Section~\ref{sec:defer} identifies the early instrument.

\subsection{Common paths and positive forms}
\label{sec:paths}

Use Section~\ref{sec:2.2} with $g$ the full second transcript and
$\pi$ indexing the entire early outcome, including flags for stops.
Only its word component enters the insertion. At fixed flags and
second questions the unrestricted $\rho_{g,\pi}$ have no dependence
on the fresh first settings. Thus one can fix the remote outcome
before averaging those settings when bounding unrestricted sums.
Actual restrictions delete rows, with the weights unchanged.

\subsection{One-slot inequalities}
\label{sec:slots}

In a first parent corner use its unit $I$. Let $A_0,A_1$ be the reflections
of the answer projections $P_b^x=(I+(-1)^b A_x)/2$. Put
\[
   C_*=(A_0A_1+A_1A_0)/2,\qquad D=C_*^2,\qquad F(z)=I-D+zD.
\]
The anticommutator commutes with both reflections and is a self-adjoint
contraction. In particular
\begin{equation}
 F(z)^*F(z)=I+(|z|^2-1)D-|1-z|^2D(I-D)
                         \le I+(|z|^2-1)D.
  \tag{B7}\label{eq:bil-filter}
\end{equation}
We will use this affine filter at three different radii. It preserves the
actual path at $z=1$.

For second test reflections $B_0,B_1$ in the corresponding second corner
put $S=A_0(B_0+B_1)+A_1(B_0-B_1)$. For fair test questions the win effect
is $I/2+S/8$. Multiplication gives
$S^2=4I-[A_0,A_1][B_0,B_1]$. For $J=[A_0,A_1]$ and $K'=[B_0,B_1]$,
$J^*J=4(I-D)$, $K'^*K'\le4I$, and $J^*K'=-JK'$ is self-adjoint.
Using $(J-K')^*(J-K')\ge0$ yields $S^2\le8I-2D$. Then
$(S-\sqrt8 I)^2\ge0$ gives
\begin{equation}
              I/2+S/8\ \le\ \omega I-D/(8\sqrt8)
                                    \le \omega I-D/24 .
  \tag{B8}\label{eq:bil-chsh}
\end{equation}
The corner used for a generation has the same first alternatives as for
a test because the first question does not contain the flag.

For a fixed data answer $b$ on setting zero, let
$Q(v)=P^1_{\pi_j}+vP^1_{1-\pi_j}$. When $|v|=1/2$,
\[
 P_b^0 Q(v)Q(v)^* P_b^0
             =P_b^0(5I/8+3Y/8),\qquad Y=(-1)^{b+\pi_j} C_* .
\]
This uses $P_b^0 A_1P_b^0=(-1)^b C_*P_b^0$.
At $|z|^2=7/8$ the cost in squared operator norm satisfies
\begin{equation}
                \|P_b^0 F(z)Q(v)\|^2\le 7/8 .
  \tag{B9}\label{eq:bil-contraction}
\end{equation}
To see it use the product with its adjoint, \eqref{eq:bil-filter}, and $Y^2=D$. The
complement of $(I-D/8)(5I/8+3Y/8)$ is
$D/8+(I-D/8)3(I-Y)/8$. This dominates
$D/8+21(I-Y)/64\ge I/8$ since $(I-Y)^2\ge0$.
All products in this last comparison are of commuting functions of
$Y$. Nothing requires $P_b^0$ to commute with $Q(v)$.

\subsection{Amplification along the actual history}
\label{sec:amplify}

Apply Section~\ref{sec:4.3} with basis bit one and $p=\pi$. Insert
$F(z)Q(v)$ at $x=0$ and $F(z)$ at $x=1$ on generations, writing
$W(z,v)=\sum_{i,j}z^iv^jW_{ij}$ and $W_*=\sum_{i\le n/64,\,j\le n/4096}W_{ij}$
for the resulting column and retained sum. The parameter choices for
the two applications are
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & $R$ & $\kappa$ & score gap & squared cost & $m$ & $c_0$\\
\midrule
Transfer & $J$ & $\Delta$ & $2^{-20}$ & $2^{\tau n}$ & $n/32$ & $37/40$\\
Erasure & $D=C_*^2$ & $1/24$ & $2^{-16}$ & $1$ & $n/8$ & $7/8$\\
\bottomrule
\end{tabular}
\end{center}
Here $s=2^{-12}$ replaces $t$ and $w_*$ replaces $w$. First sum all
$j$ at $v=1$. By \eqref{eq:bil-filter}--\eqref{eq:bil-chsh} the spectral
estimate at $|z|^2=1+s/24$ pairs generation cost $I+sD/24$ with
test loss $sD/24$ and gives
\begin{equation}
   \begin{aligned}
   \left\|\sum_{i>n/64}\sum_j W_{ij}\right\|
       &\le\sqrt{n+1}\,e^{-n\beta/2},\\
   \beta&=\tfrac1{64}\log(1+s/24)
               -\log(1+s(\omega-w_*+s)/2)>0.
   \end{aligned}
  \tag{B10}\label{eq:bil-spectral}
\end{equation}
Use $\log(1+x)\ge x/(1+x)$ and $\log(1+x)\le x$, since
$1/[64(24+s)]>(2^{-16}+s)/2$. The estimate controls the sum
over $j$, not the individual terms (even $I$ and $-I$ cancel).
For $|z|=1, |v|^2=3/2$ keep the early word fixed while averaging
the fresh setting. The weights equal one on \eqref{eq:bil-agree},
so $\sum_{ij}(3/2)^j\|W_{ij}\|^2\le1$. The remaining tail gives
\begin{equation}
 \|W(1,1)-W_*\|\le e_n=
     \sqrt{n+1}\,e^{-n\beta/2}+(n+1)(3/2)^{-n/8192}.
  \tag{B11}\label{eq:bil-tail}
\end{equation}

For fixed questions, second record and early outcome form $H_r$
as in Section~\ref{sec:4.3}, summing coefficients within each leaf
before taking squares. The count check fixes at least $n/8$ setting-zero
answers for each $r$. By \eqref{eq:bil-contraction} each costs at most
$7/8$ at $|v|=1/2$, $|z|^2=7/8$. The column norm bound $(7/8)^{n/16}$
and coefficient cost $(7/8)^{-i/2}2^j$ give
\begin{equation}
  \begin{gathered}
  \sum_r H_r\le K_n I,\qquad H_r\le K_n e^{-n\gamma} I,\\
  K_n=(n+1)^4,\qquad
  \gamma=\tfrac7{64}\log(8/7)-\tfrac1{4096}\log 4.
  \end{gathered}
  \tag{B12}\label{eq:bil-rows}
\end{equation}
In particular $m-n/64\ge7n/64$. Failed counts give a zero column.
\subsection{Transfer to all remote observations}
\label{sec:observe}

Use Section~\ref{sec:4.4} with \eqref{eq:bil-rows} in place of
\eqref{eq:1}, $d$ output bits and zero extra leakage bits. Indeed on
\eqref{eq:bil-agree} the settings and $\pi$ recover $a^{(1)}$ by
restriction and padding. The observer gets no other first record.
The character sum costs at most $2^d K_n e^{-n\gamma/2}$ and
\eqref{eq:bil-tail} costs $(2+e_n)e_n/2$ on each side, giving
\begin{equation}
                \eta_n=(2+e_n)e_n+2^d K_n e^{-n\gamma/2}.
  \tag{B13}\label{eq:bil-eta}
\end{equation}
Natural logarithms are used. Since $\log(8/7)\ge1/8$, $\log4<2$,
we have $\gamma>1/100$, and $d/n\le2^{-16}$. Thus all terms decay
exponentially with $n$ up to polynomial factors. The two radii for the
tails and the smaller radii for fixed data were applied to the very same
ordered polynomial. A scalar marginal win rate per slot, or an assumption
that the successive $D$'s commute, would not justify \eqref{eq:bil-tail}--\eqref{eq:bil-rows}.

\subsection{Stops and releases after the change of variables}
\label{sec:defer}

Resume the comparison for $j\in S$ just after \eqref{eq:bil-change}.
\paragraph{The early instrument.} Force passage for the target when
constructing a remote experiment and later restrict its first leaves
by the actual checks. A failure of preparation in the real protocol
uses no target message and can be handled identically at both ends.
On the forced branch include the other groups, public keys, other
roles, all independent controller coins already needed, $X,U$, the
public ciphertext, the other participant's actions and previous
endorsements on the remote side. Private analytical labels need not be
sent. Through fixing $\pi$ there is no target first dependence except
the flags, second-side data and the forced pass. Even a joint attempt
to use another session to construct this response is an allowed
instrument. The independent ports, with no feedback to the first
laboratory, are essential here. Complete early stops with default
outcomes and separate flags. Restrict to the genuine required checks,
never to a guessed setting probability. An early restriction can be
folded into the outcome. If waiting on other openings or another
decision, the remaining checks can instead be left in the continuation.

On paths with no opening and paths ending before the target \textsc{Read} opening,
$B$ need never be supplied. Keep these branches, including rejected
evidence, with all ordinary stop behavior. Their only remaining use of
the target message and $X$ is through
\begin{equation}
                         (g(X),PX,U,M+UX).
  \tag{B15}\label{eq:bil-fields}
\end{equation}
In particular a selective failure depending on $a^{(1)}$ and the submitted
word can be evaluated with the actual first record. No raw $X$ is
supplied to that operation. For \eqref{eq:bil-privacy} a branch actually disclosing for
\textsc{Read} is discarded at that send. For a comparison up to a \textsc{Read} opening
one simply terminates before the send.

\paragraph{The erasure opening.} Use \eqref{eq:bil-eta} on \eqref{eq:bil-agree}, replacing $Lr$ in
\eqref{eq:bil-change} by an independent fair $d$-bit string at cost $\eta_n$. All
subsequent actions are a common continuation. They can recover $a^{(1)}$
by \eqref{eq:bil-agree}, form $K$, sample the same conditional opening kernel, disclose
the result and run all remaining endorsements, aborts, presentations
and observers. They need no other target first information. In
particular $K$ contains $\theta,a^{(1)},L,B$, and the $z$ returned
on the real side is the actual opening coin string in law. The
comparison can be applied with the whole unrestricted accepted branch
followed by any further thinning. This is a single charge on the branch,
even if the remaining signatures are never completed.

After this change $B$ on the opening branch is uniform independently of
$X,L$ and the other data used before forming it. Equivalently draw it
afresh there, since the replacement string in \eqref{eq:bil-change} is used nowhere
else. Drop the now unused $X$ except in \eqref{eq:bil-fields}. The stopped and released
branches together have a common sampling rule from \eqref{eq:bil-fields}, the private
first history in the \emph{analysis} and other independent data. To see
this without inadvertently giving out $r$, sum the physical first
paths for \eqref{eq:bil-agree} with a uniform replacement on success, and use the
original paths on failure. These are disjoint restrictions of the
same physical instrument. In this rule no test before, during or after
selection takes $X$ separately as input.

\paragraph{Hiding the payload.} Conditional on any already chosen matrices,
$X$ is fresh uniform, $U$ is independent, and the side function
$(g(X),PX)$ has $2\ell+\lambda$ bits. Apply \eqref{eq:bil-hiding} with $t=p$ and
$d=p+2\ell+3\lambda$, replacing the last field of \eqref{eq:bil-fields} by fair bits at
cost $\delta$. This comparison is before applying the common rule, so
it pays for all its decisions together. The resulting experiment has
the same law for both choices of target at the common prior. Reversing
these comparisons for the other message gives the one-direction bound
in \eqref{eq:bil-privacy}. For the zero-message comparison keep $S$
fixed before execution. Replace only its entries by equal-length zeros
and use $M_j^0=M_j^1$ unchanged for $j\notin S$. The simulator uses
the same untrusted ports once and performs neither conditional
inversion nor rewinding.

Fix classical input labels with their original subnormalized prior
systems and then sum them. Order $S$ in advance and switch its entries
one at a time. Throughout, $M_j^0=M_j^1$ for $j\notin S$, including any
unmarked message delivered by \textsc{Read}. For each switch all other
port operations and records remain available in the remote strategy
with their true joint law. Other marks' restrictions select recorded events
in this comparison. The same proof applies to fixed polynomially many
fresh transactions with arbitrary intervening remote operations subject
to the stated isolation and no other use of the replaced input. Summing
proves \eqref{eq:bil-privacy}. For instance, with both honest directions
marked in advance, a joint erasure permits simultaneous replacement of
both payloads. With only Alice's outgoing transmission marked in advance,
Bob may erase it while Alice reads his unchanged payload. An honest
holder on a corrupt issuer's direction needs no issuer secret to
simulate its own \textsc{Erase} request and response. It can run its actual
isolated measurement, verify the received transcript and sign or stop.
Its outgoing secret in the opposite direction was already covered.

\section{Public integrity, local verification and correctness}
\label{sec:integrity}

\subsection{Endorsements under an honest root}
\label{sec:honest-root}

Fix an honest root index $i$ before drawing keys. In the reduction place the uniform challenge
matrix in $A_i$, generate all the honest secrets normally and keep their
preimages. Include the real interactions, the ledger and any public
presentations in the reduction. They do not use the LWE challenge
column. Work at the full sizes specified in Section~\ref{sec:bil-model}.

There is one useful unconditional guessing bound for any particular
array entry $w$. Until sent, its only uses are its primary digest of
$\ell$ bits and its secondary digest of $\ell$ bits. The peer may choose
its matrix in response to seeing the primary digest. For at most $Q$
candidate guesses at this position before it is sent,
\begin{equation}
          \Pr[\text{any correct guess before disclosure}]
                    \ \le\ Q\,2^{2\ell-(2\ell+2\lambda)}
                    = Q\,2^{-2\lambda}.
  \tag{B16}\label{eq:bil-guess}
\end{equation}
For a proof, stop the experiment at any request to reveal this entry.
Sample all other private coins independently of $w$. Supply a fixed
pair of putative digest strings in place of the entry's two uses.
This defines a strategy independent of $w$, even for an adaptive
matrix choice. For each real $w$ the agreeing paths of this strategy
are exactly those of the real strategy with those two strings. Within
a path of the fixed-pair strategy at most $Q$ values of $w$ can be
guessed. Drop the restrictions that the two strings agree and sum
over $2^{2\ell}$ pairs, then average over uniform $w$. If a digest
was never requested use a fixed default for its label. Quantum
auxiliary systems change none of this counting, since a fixed-pair
strategy has the same outcome law for every external $w$. An honest
controller never compares a proposed preimage with a secret entry
and returns a hint. All public checks use only public digests.

Take the first unissued verifying use of a slot. If there was no
signature or if the signed digest differs, at some previously unopened
position the presentation must give a preimage of the honest primary
digest. A different preimage is a $G_{A_i}$ collision with the honest
entry. An identical preimage is a guess in \eqref{eq:bil-guess}. If a different string
has the same signed digest, its two encoded inputs give a collision
directly. If the same string has an altered signature, a changed entry
gives a collision with its genuine preimage. This covers the header,
the holder's command and word, and the complete final body. In
particular the count \eqref{eq:bil-guess} is needed even if an honest secret's public
digest has many preimages. The primary array of the authenticated root
alone suffices for this argument.

\subsection{The last signature, partial exchanges and binding}
\label{sec:peer}

Suppose now that the honest root's endorsement is genuine. A verifying
final record has the exact $T$ that root approved. The verification
key arrays on both sides, all primary and secondary digests, all
headers, response signatures, commands, \textsc{Erase} words and opening coins
are inside $T$. An altered earlier signature therefore already alters
the final signed body. The honest final signature itself is protected
by Section~\ref{sec:honest-root}.

Even an ideal honest signature would leave one issue.
The peer may be malicious and may have selected a verification key
permitting many possible signatures of its own. For instance, if
the peer's primary matrix is zero, every well-sized preimage has the
same primary digest. The signature of the other party on the body alone
cannot distinguish those preimages. For any two verifying
final records on this fixed $T$, a different peer signature has a
different preimage at a common digest position. Both must fit the
fixed \textbf{secondary} digest under $A_i$. This gives a collision of
$G_{A_i}$. The same reasoning applies to two different header signatures
on a fixed $T_0$. The reduction may compare a presented
record with a valid locally retained one or two adversarial presentations
with each other. It does not need a description of the peer's signing
coins. A verifier may be shown a peer signature that the peer withheld
in the live run. That signature cannot establish an unissued approval
by the honest party.

Already at the response stage, the honest holder has signed its word
only for $T_0^+$ and its particular direction. At the header stage an
honest issuer has locked the entire classical ciphertext. Given fixed
arrays, two openings of \eqref{eq:bil-commit} with different keys or coins require a
collision of $G_{A_i}$. For \eqref{eq:bil-ciphertext}, with the same $X'$ there is just one
decoded payload, and two different admissible $X'$ also require a
collision of $G_{A_i}$. These are reductions using the two exhibited
openings, including when one is available in the honest reduction's
own records. They assert computational binding. There is no extraction
claim that an arbitrary corrupt originator knew a plaintext at the
time it prepared a header.

Thus, apart from collisions and unseen-entry guesses, every verifying
receipt citing the honest root is confined to
\begin{equation}
   \{T\}\times\{\sigma_i\}\times\Sigma_{1-i}(T),
       \qquad |\Sigma_{1-i}(T)|\le 1.
  \tag{B17}\label{eq:bil-unique}
\end{equation}
We list the honest signature first for either role. Here $T$ denotes
the unique body signed in the honest final slot, $\sigma_i$ denotes
its issued signature, and $\Sigma_{1-i}(T)$ is the set of
exhibited verifying peer signatures on $T$. Without the honest
final endorsement there is no such record. In \eqref{eq:bil-unique}
uniqueness is among the polynomially many tested records. It is not
a claim that the finite map $G_A$ is injective. Equality of the signed
strings includes the identities and fresh instance identifiers, so
importing a different peer key or a signature into a new role does
not evade the check. In particular, when an honest holder is facing
a dishonest issuer, a valid \textsc{Erase} receipt requires that holder's actual
header, \textsc{Erase} action and approval of the complete public checks.
When an honest issuer faces a dishonest holder, a valid \textsc{Erase} receipt
requires its actual approval after \eqref{eq:bil-agree}. The statistical guarantee
applies already at the earlier opening.

For $H$ designated honest root indices, $c=3$ slots per root and a bound $Q$ on the
number of tested candidate signatures per position (count live checks,
presentations and comparison records), a union bound for the entire
public game is
\begin{equation}
                   \epsilon_{\rm pub}=H\big(\kappa+2c\ell Q\,2^{-2\lambda}\big).
  \tag{B18}\label{eq:bil-public}
\end{equation}
For each root, one reduction records all inputs which witness the
various collisions and returns the first one found under that root.
All checks are polynomial in the prescribed caps. Include the root's
identifier and role in comparisons and never reuse that identifier.
The argument is valid even with interleaving subject to the finite
interface. There is no computational replacement followed by an
unbounded test in \eqref{eq:bil-privacy}.

\paragraph{Privacy on a publicly presented receipt.}
For the designated honest issuing indices of $S$, sample fresh keys
in the experiment. Retain their actual roots as classical labels and
select the event that the presenter supplies verifying \textsc{Erase}
receipts for all of $S$. Keep its original mass, averaging over the keys
without conditioning on particular values. Require the efficient interface
through the presentations and public checks. On each input list the part of this
event outside the no-\textsc{Read} event of \eqref{eq:bil-privacy} has mass at most \eqref{eq:bil-public}. In fact, an
honest issuer that opened for \textsc{Read} never signs a final body giving \textsc{Erase}
for that direction. Removing the exceptional part costs at most half of
\eqref{eq:bil-public} in half norm on each side. Apply \eqref{eq:bil-privacy} on the remaining recorded event.
Thus on the presented substate the bound is $\epsilon_{\rm priv}+\epsilon_{\rm pub}$, even
under unrestricted later observation. At the issuer's actual \textsc{Erase} decision
the stronger bound \eqref{eq:bil-privacy} needs no efficient interface at all.

\subsection{Local verification after unbounded computation}
\label{sec:local}

For local equality testing we use a short keyed hash, in the spirit of
Wegman and Carter~\cite{WC}. After validating the complete $R$ and before
deleting its local copy, each honest controller draws a fresh private uniform
$\alpha$ from $\mathbb F_{2^a}$ with $a$ the least power of two at least
$\lambda$. Store $\alpha$ and
\[
             H_R(\alpha),\qquad
             H_R(Z)=Z^{|R|}+\sum_{i=0}^{|R|-1} R_i Z^i .
\]
A separate completion bit is zero until completion. A local check of
$R'$ requires the completion bit, a legal length and $H_{R'}(\alpha)=H_R(\alpha)$. The ordinary public checks can
also be repeated. The saved value and point are never sent. Each different
record gives a nonzero difference polynomial, by the leading marker
also across lengths. It has at most $N_{\rm rec}$ roots by polynomial
division. To handle adaptive checks, run the comparison up to the first
false acceptance with the private equality predicate replaced by exact
string equality. That comparison history, including replies to exact
replays, is independent of $\alpha$. The probability of a first difference
is bounded by the union of the root events along that history. This
gives the stated $Q N_{\rm rec}2^{-\lambda}$ even with arbitrary normal
processing of the replies. Since $\lambda\le a<2\lambda$, the private
storage is $2a+1<4\lambda+1$ bits per record. The bound limits
the number of presentations, while the work between presentations is
unrestricted.

Construct this field by the trace-one tower of Section~\ref{sec:2.1},
stopping at dimension $a$.

\subsection{Honest use, hostile equipment and cost}
\label{sec:correctness}

The independent pairs and observables of Section~\ref{sec:2.1} give
\eqref{eq:bil-agree} on \textsc{Erase} and $r'=r$ on \textsc{Read}.
Honest signatures and openings verify by substitution. With the actual
$n/4$ test minimum, the rejection bound $p_{\mathrm{prep}}(n,2^{-16})$
per direction is
\begin{equation}
       e^{-n/8}+2e^{-n/32}+\exp(-n\,2^{-32}/2).
  \tag{B19}\label{eq:bil-honest}
\end{equation}
Sum \eqref{eq:bil-honest} over directions. The public caps are polynomial,
without a claim of practical constants.

For hostile equipment with honest controllers fix a target \textsc{Read}.
The receiving port was closed to outside
input before any public ciphertext or key-dependent information. The
honest controller gives it only the settings on \textsc{Read}. For the bound,
make this request regardless of later stops and keep the actual
restrictions only on the output. Its word $r'$ is independent of $L$
in this forced calculation. More explicitly, take its joint record
with the first answers before any operations depending on $L$, using
the commuting port and summing unrestricted exterior outcomes. A
subsequent decision to go through with \textsc{Read} or to stop only removes
mass from the event bounded this way. More formally, at fixed settings
the unrestricted operation on the sealed port commutes with intervening
exterior operations by isolation. On the \textsc{Read} histories put this same
request first, and complete the other histories in the bound by using
that request with its answer ignored. Retain no restriction on the
exterior outcomes. The resulting joint law of $(r,r')$ is independent
of the fresh $L$ even though the public fields need not be. Both
controllers use the actual authenticated opening. If $r'=r$ the decode
is exact. Otherwise passing
the projected check requires
\[
                           PL(r'+r)=0 .
\]
Its probability is $2^{-\lambda}$ since the first $\lambda$ rows are
independent and the word is nonzero. This proves the asserted bound.

Uniform bit matrices, the exact modular digests and the three endorsement
arrays need polynomially many bits. In particular \eqref{eq:bil-commit} is sized \emph{after}
the choice of $n,d$, the signing arrays have size depending only on
$\lambda$, and the signed strings contain no copy of their own signature.
Neither proof-only coefficient tables nor conditional inversion are
implemented. All claims use ordinary fresh private coins. The only hardness
assumption for public integrity is the decisional LWE assumption of
Section~\ref{sec:1.1}. This completes the proof of the theorem in
Section~\ref{sec:games}.\qed

\clearpage
\section{Limits of bilateral verification}
\label{sec:limits}

\subsection{Two tight limits on public verification}
\label{sec:bounds}

The following bounds concern the information available to a reader.
Both are tight in the sense that the reader's acceptance probability
on the indistinguishable input is \emph{exactly} its completeness
probability. Neither bound estimates the error of the efficient
presentation game in Section~\ref{sec:games}.

\paragraph{Attribution without an authentic key.}
Suppose the reader has no authentic key, shared record, private secret
or authenticated identity information. Compare two histories. In one,
the two named controllers run the honest algorithms. In the other, two
different controllers run the same distribution of algorithms, labels
and equipment under those names. Even the finite honest EPR realization
of Section~\ref{sec:correctness} suffices. The classical input to the
reader has the same law in both histories. Every randomized test
therefore attributes the second record to the named controllers with
exactly the probability with which it accepts the first. Completeness
at least $1-e$ forces false attribution at least $1-e$.

An authentic root supplies the missing identity information. The live
parties exchange keys over an authenticated channel. A later reader
checks relative to the authentic root of the participant whose approval
is asserted. There is no registration authority and no private verification
secret for that reader.

\paragraph{A fixed public key cannot identify the realized history.}
Now supply an authentic pre-transaction key $v$ but no information fixed
after the transaction. Suppose distinct records $R_0,R_1$ are both in
the completeness support for this same $v$. Let $p(v,R)$ be the
acceptance probability of the public predicate. If only $R_0$ was issued
and the reader is shown $R_1$, its acceptance probability is still
$p(v,R_1)$. Thus pointwise completeness $1-e$ on the second history
forces acceptance with probability at least $1-e$ on the first.
For perfect completeness both records must be accepted.

For a deterministic public predicate and a finite length cap, a fiber
with two accepted records cannot have information-theoretic uniqueness
against an unbounded presenter. The finite set of accepted strings other
than the realized one is nonempty. This observation places no lower
bound on efficient presentation error. In our protocol the same roots
allow successful histories with different commands, or simply different
$U$ in \eqref{eq:bil-ciphertext}. The private point and value in
Section~\ref{sec:local} depend on completion and hence give the local
reader information absent from this experiment. Statistical privacy at
actual erasure needs neither form of subsequent authentication.

\subsection{What the parties certify}
\label{sec:certify}

\paragraph{Issuance, arrival and consumption.}
Fix an honest first final signer and the body it signs. Its endorsement
is identical whether the peer sends back its final signature or computes
it and withholds it. A later reader of the complete record cannot tell
which arrival took place. The release decision remains well defined.
There is no fairness or proof of delivery of the last packet. Two identical
copies also give identical input to a stateless checker.

\paragraph{Private behavior.}
A dishonest issuer may already have copies of the payload. No evidence
from the holder certifies that the issuer forgot it. Binding of two
exhibited openings neither extracts a plaintext from a malformed header
nor certifies an issuer's private Bell score. An unobserved local ancilla
can also change a holder's internal operation without changing a single
public field. Once the holder receives a classical output, a private copy
is compatible with the same subsequent public behavior and perfectly
distinguishes two different outputs. This is why erasure excludes
previous delivery of that ciphertext.

\paragraph{Related sessions.}
An endorsement cannot be transferred to a different context under the
same honest root except within \eqref{eq:bil-public}. Freshly authorized
sessions can be related. For instance, an invoice can name a prior public
transaction. The comparison \eqref{eq:bil-privacy} includes remote
systems even when the holder routes a quantum transmission elsewhere.
It excludes reuse of the private first laboratory as an oracle and access
to an honest controller's private storage. The protocol uses interactive
secret-key release. We claim neither public-key chosen-ciphertext security
nor non-malleability of arbitrary hidden values in unrelated unopened
commitments.

\paragraph{Rare receipts.}
Two experiments can each accept with probability $2^{-\lambda}$ and
then output opposite fixed bits. Their accepted half distance is
$2^{-\lambda}$ while their conditional half distance is one. If both
masses are at least $p>0$, an unnormalized half distance $\epsilon$
gives a normalized bound $2\epsilon/p$. Change the numerator first
and then use that the masses differ by at most $2\epsilon$.
No uniform small conditional error for exponentially rare receipts
follows from \eqref{eq:bil-privacy}.

\subsection{From two controllers to a coalition}
\label{sec:party-limit}

The bit-OT simulation in Section~\ref{sec:7.4.2} runs straight-line.
Moving the physical calls offline in Section~\ref{sec:7.4.3} still
requires the adjoints of Sections~\ref{sec:1.2} and~\ref{sec:3.2}.

Even with ideal pairwise calls, let party $0$ supply a bit $x$ and let
parties $1$ and $2$ both receive $x$. With both deliveries, a common
submission permits only $(0,0)$ or $(1,1)$. Two independent pairwise
evaluations allow the first party to submit different bits, yielding
$(0,1)$. Consistency of one assignment
across pairs is essential. Section~\ref{sec:common} enforces it
before evaluation by checking the same masked claims against each
verifier's previously stored bit. The multiparty construction uses a
new random bit transfer on links with one corrupt endpoint. It
leaves the directional guarantees of Sections~\ref{sec:5}--\ref{sec:9}
and the bilateral receipt experiments unchanged.

\clearpage
\section{Active multiparty computation with selective abort}
\label{sec:mpc}

Fix $k\ge 3$ parties and a static coalition $\mathcal I\subseteq[k]$ with
$0\le |\mathcal I|\le k-1$, where $[k]=\{1,\ldots,k\}$. A single honest
controller may face a dishonest majority. The algorithms use a public
polynomial bound on the circuit, the traffic and the number of parties.
The symbol $k$ now counts parties. A link with two honest endpoints
is an \emph{honest edge}. A \emph{mixed edge} has one honest endpoint.
The protocol is independent of $\mathcal I$. The simulator is given $\mathcal I$.

One joint device measurement per lab supplies pads across peers.
Separately, classical batch transfer provides the bits for register
authentication and multiplication.

\subsection{Isolated ports and public communication}
\label{sec:ports}

Fix a common representation and commuting unital von Neumann algebras
\[
  \mathcal{A}_1,\ldots,\mathcal{A}_k,\mathcal{E},\qquad
  \mathcal{M}=\left(\bigcup_i\mathcal{A}_i\cup\mathcal{E}\right)''.
\]
Commutation is across distinct ports for \textbf{all} settings. Centers can
overlap. The joint state $\varphi$ is normal. We allow type~III algebras and
impose no split property, dimension bound, traciality or approximation
assumption. A passive reference and classical input labels may be included.
Fresh classical coins are independent of the initial state. We retain the
conventions of Section~\ref{sec:5.1} for private honest classical controllers,
causal isolation of the devices, retention or secure disposal of local
records, and timed, authenticated \textbf{public} point-to-point classical
communication with deadlines. Every packet sent by an honest party
to an honest party arrives unchanged by its deadline. A prescribed
inactive slot carries no live message. All controllers use a fixed
synchronized schedule of slots, guards and deadlines
(Section~\ref{sec:guards}). On ordinary links the coalition may rush
after seeing honest traffic within the deadline. Theorem~D specifies
one exception. There is no physical private channel. Authentication is
a channel assumption. Theorems~A and~C use no key registration service,
common random string, random oracle, dealer or trusted source.

\paragraph{Serial response access in Theorem~C.}
Use the full finite response and adjoint of the introduction, including
all coalition actions on the traffic and touched private work. In MPC
this right is confined to serial one-bit flips. No other honest party
acts contingently during a move. Release passive copies only afterwards.
The two-bit challenge of Section~\ref{sec:3.2} is exclusive to two parties.

A corrupt coalition $\mathcal I$ may act as one lab on
$\mathcal{R}_{\mathcal I}=(\mathcal{E}\cup\bigcup_{i\in \mathcal I}\mathcal{A}_i)''$. For an
honest pair $i,j$ enlarge the observer further to
\[
  \mathcal{N}_{ij}=\left(\mathcal{E}\cup\bigcup_{l\ne i,j}\mathcal{A}_l\right)''
        \subseteq(\mathcal{A}_i\cup\mathcal{A}_j)'.
\]
This follows by separate weak closure of commutation. Extra reference
registers obey the same convention. There is no assertion that
$\mathcal{N}_{ij}$ exhausts that commutant. For pair effects $A_a^x,B_b^y$ the
unweighted block is
\[
  T\longmapsto\varphi(A_a^x B_b^y T),\quad T\in\mathcal{N}_{ij}.
\]
It is positive and normal. Coarse graining over the other answers of the
\textbf{same} lab gives an effect on this same lab. It does not create a new
commuting port there.

The remote bimodule identity in Section~\ref{sec:2.2} justifies this
pairing and pulling back a whole remote process to a POVM. No honest
device receives feedback or is later exported. Scalar nonsignalling alone
would imply neither map locality nor authentication.

Use the comparison lemma of the introduction, with the public record,
stops and passive reference included. Computational bounds always run
through the stated admissible binary test.

\subsection{The ideal circuit service}
\label{sec:service}

The input is a public finite XOR, AND, constant circuit $C$ with fixed
classical input lengths and a list of output occurrences for each party.
Repeated wires, empty lists and private outputs are allowed. The experiment
includes the reference, the coalition's terminal state, the public record and
all honest \textbf{external} outputs. It excludes the honest controllers'
internal records. There is one closed execution with static corruption.
Initial inputs can be correlated with each other and the apparatus.

The simulator can run the same input-free honest equipment interfaces
once on the supplied joint state. It has no direct access to honest
input registers and no description, inverse, purification or independent
copy of the apparatus.

For $\mathcal I\ne\varnothing$ the simulator can stop before submission,
suppressing all honest lists. Otherwise it submits one classical input
vector for $\mathcal I$ exactly once, receives just $C_{\mathcal I}$, and may suppress
delivery to any subset of honest parties. Each other honest party
receives its full prescribed list. Suppression gives $\bot$. There is
no partial honest release or feedback from an honest result.

For $\mathcal I=\varnothing$ the service delivers all prescribed lists unless
the simulator signals a common setup abort, which suppresses all lists.
This abort may depend causally on the input-free setup history obtained
on the supplied joint state, including failures caused by hostile
equipment. The setup code and simulator never read honest input
registers. Correlations between the abort flag and the inputs inherited
from the initial joint state are permitted. With ideal equipment and
honest controllers success must be overwhelming. Availability against
hostile equipment, fairness, adaptive corruption and UC composition
are outside this service.

\paragraph{Simulation interfaces.}
Theorems~B--D all use this output and abort rule. Theorem~B exposes
only corrupt-side records of ideal bit calls to the simulator.
Theorem~C grants coherent use of the entire serial response circuit and
its adjoint, including touched private work, as in Section~\ref{sec:ports}.
In Theorem~D the coalition's instrument produces the globally frozen,
dephased vector $f$ of addressed contributions, omissions and failure
flags, together with a residual block $\mu_f$, before any fresh honest
contribution can influence either. The closed simulator operates the
exchange and reads all of $f$ before constructing the honest envelopes.
It continues with the actual residual system through its permitted
interface. An ordinary endpoint has no such advance access. A joint
release at a common deadline alone would not suffice. The forward
bound \eqref{eq:forward} concerns only a sender simulator that an
ordinary receiver can run through submission without either privilege.

\subsection{Theorems A--D}
\label{sec:statements}

In each theorem, for every fixed public polynomial family, coalition
and admissible adversarial strategy, one simulator with fixed code
works for every permitted initial state, without direct access to
honest input registers. It may use the input-free interfaces above.
For statistical comparisons it may run the actual normal strategy,
with polynomial additional controller work. In a computational
comparison we bound the difference of acceptance probabilities for
every admissible final binary test of the entire experiment. The
finite circuit and advice conditions of Section~\ref{sec:finite}
apply to each fresh computational comparison. In particular one
may multiply a recorded event indicator into a final test whenever
the resulting test is admissible. This gives a bound at the original
event mass. We claim neither perfect equality at finite parameter
nor a small error after conditioning on an arbitrarily rare event.

\begin{mpcthm}[Joint secrecy of the pads]\label{thm:pads}
For any positive polynomial traffic cap $b$ per edge, one simultaneous
input-free measurement at each honest lab suffices. The lab may use
one POVM for its entire vector of questions. Even with rushing,
all usable honest-edge keys can be replaced jointly by independent
uniform $b$-bit strings, equal at the two endpoints of each edge,
at half predual distance at most $\epsilon_A$ in \eqref{eq:M9}.
The comparison keeps the same outside marginal, including the public
history, joint exterior and honest controllers' mixed-edge keys.
It discards private raw work and unused keys on globally stopped
branches. Unresolved readiness checks can be applied after replacement.
The error is statistical for arbitrary normal continuations.
\end{mpcthm}

Sections~\ref{sec:square}--\ref{sec:jointpads} prove Theorem~A.
Its leakage bound accounts for the other answers of the same device.
Separate secrecy estimates for the edges would not suffice.

\begin{mpcthm}[Active computation in the bit-OT hybrid]\label{thm:compiler}
With Theorem~A for private traffic on public links and ideal pairwise
bit OT with abort, the circuit service of Section~\ref{sec:service}
has a statistical straight-line simulation. For terminal normal
functionals $\mu_\ell,\nu_\ell$ in the real and ideal experiments,
\[
  \tfrac12\sum_\ell \|\mu_\ell-\nu_\ell\|\le\epsilon_B
  \qquad\text{with $\epsilon_B$ as in \eqref{eq:M14}.}
\]
The label $\ell$ records the public transcript and the entire honest
output or abort pattern. The comparison includes the coalition's
private final state and a passive reference. For $\mathcal I=\varnothing$ the
simulator determines any common setup abort from the input-free
history on the supplied joint state, without reading honest input
registers. The comparison retains inherited correlations as specified
in Section~\ref{sec:service}. It allows arbitrary normal continuations
and restricts to events at their original mass.
\end{mpcthm}

Sections~\ref{sec:register}--\ref{sec:caps} prove Theorem~B.
One input assignment is used across all honest recipients. Both
owners of a multiplication term may be corrupt. No honest third
party is needed on a mixed edge.

\begin{mpcthm}[Plain-model active MPC with rushing]\label{thm:plain}
Under decisional LWE as quantified in Section~\ref{sec:finite},
the timed authenticated public network suffices to realize
Section~\ref{sec:service} with one random OT batch per edge and
no programmed setup in the real protocol. The distinguishing
advantage is at most $\epsilon_C$ in \eqref{eq:M16}. The simulator
uses bounded Watrous rewinding only in the serial generation of
public matrices, one classical bit at a time. It has coherent access
to the full finite reversible response and its adjoint on every wire
used, including retained private work and dephasing copies, as in
Section~\ref{sec:ports}. Advice is used once. There is no online outside
interaction during a rewound move and no laboratory is rewound. The
empty coalition has the same causal setup abort as in
Theorem~\ref{thm:compiler}, including correlations inherited from
the supplied state. The simulator never reads honest input registers.
\end{mpcthm}

Sections~\ref{sec:batch}--\ref{sec:plain} prove Theorem~C.
The extraction from given matrix modes, call conversions, register
checks, multiplication and output delivery are straight-line.
Theorem~C does not by itself claim $k$-party certified deletion
or everlasting privacy for every corruption.

\begin{mpcthm}[Full straight-line simulation with a global barrier]\label{thm:sync}
Add one synchronous exchange after pad initialization. Freeze all
adversarial contributions, addresses and omissions across the
whole network before any honest envelope of this exchange becomes
visible to the coalition or to an observer able to inform it.
The entire dephased vector $f$ and its residual block $\mu_f$ are fixed
before any fresh honest contribution can affect them. The closed
simulator reads the entire irrevocable $f$, including omissions,
before constructing the honest envelopes. Under the same computational
hypothesis after release, parallel matrix generation and one random
batch per edge realize Section~\ref{sec:service} with advantage at
most $\epsilon_D$ in \eqref{eq:M17}. For $\mathcal I=\varnothing$ the same
input-free history rule as in Theorem~\ref{thm:compiler} permits
inherited correlations without access to honest input registers.
The entire simulator runs straight-line, without
adjoints or rewinding. Subsequent traffic may again be rushing.
\end{mpcthm}

Section~\ref{sec:barrier} proves Theorem~D. Theorems~B--D give selective
abort in one stand-alone run, without fairness, guaranteed delivery,
adaptive security or universal composability (UC). The ordinary receiver
in \eqref{eq:forward} has neither C's adjoint nor D's advance access.

\section{The parallel square game with public questions}
\label{sec:square}

All logarithms in exponential estimates are natural. We specialize
Part~I of~\cite{PWparallel} to exact agreement. For comparison, Song
studies repetition for finite two-player games with entangled
value~\cite[Theorem~4.6]{Song}, and Goel studies commuting-operator threshold
concentration~\cite{Goel}. Here a third player has a correlated question
in the auxiliary game. Combining players would require a new check of
the one-play gap and question law. We prove the bound directly using
the full commutant. The guessing probability includes the mass of
agreement.

\subsection{One play and the exterior guessing bound}
\label{sec:play}

On a square coordinate Alice gets a uniform row $x$ and Bob an independent
uniform column $y$ of a $3$ by $3$ array. Each returns two signs, with the
third fixed by parity. Rows multiply to $+1$ and columns to $+1,+1,-1$. The
raw bit is the sign at the intersection, encoded $+1\mapsto0$. On $n$
coordinates write $W_A,W_B$ for these words. Each port can measure the entire
question word at once. Even if all the questions become public after
collection, we claim
\begin{equation}
  \begin{gathered}
   \sup_G\Pr[W_A=W_B,\ G(X^n,Y^n)=W_A]\le e^{-cn},\\
   \Delta=10^{-6},\quad D_0=32,\quad
   \gamma=10^{-11}\Delta^2/(1+D_0),\\
   c=\gamma\Delta/512,\qquad n\ge 2/\gamma.
  \end{gathered}
  \tag{M1}\label{eq:M1}
\end{equation}
The supremum permits arbitrary exterior POVMs.

For completeness take
\[
  \begin{pmatrix}
  X\otimes I&I\otimes X&X\otimes X\\
  I\otimes Z&Z\otimes I&Z\otimes Z\\
  X\otimes Z&Z\otimes X&Y\otimes Y
  \end{pmatrix},\qquad Y=iXZ,
\]
with the Pauli swap $X$ and diagonal sign $Z$. Measure a row and a transposed
column on opposite halves of $\sum_{j=1}^4 |j,j\rangle/2$. Commuting line
products have the stated parities and transposition gives exact agreement.
This is one honest implementation. No tensor decomposition is used to bound
cheating.

Represent the state by a cyclic vector and take weak closures. Apply
the one-step dilation of Section~\ref{sec:2.2} with a common embedding
for alternatives and separate ancillary indices across ports. Products
across ports compress correctly by commutation of the matrix entries.

In an auxiliary game independently reveal $(x,y)$ to Eve with probability
$1/2$, otherwise give her $*$. Require agreement of the devices and, when
shown, Eve's correct sign. On a unit state vector $\xi$ let $R_s,C_s,G_s$ be
the row, column and shown-guess reflections of a cell. If failure has mass $d$
then
\[
  \|(R_s-C_s)\xi\|,\ \|(R_s-G_s)\xi\|\le b=9\sqrt d .
\]
Each shown cell has probability $1/18$ and the squared difference for
commuting signs is four times mismatch. To interchange $R_s R_t$ and $R_t R_s$
on the vector costs at most $4b$. In the first word replace the last letter by
$C_t$, commute it left and replace the other by $G_s$. In the second start
with $G_s$ and then use $C_t$. The copies commute. A suffix of $j$ row letters
can first be moved out of the way as reversed column copies, working from the
right, and then restored for cost $2jb$. Each adjacent swap in a word of nine
thus costs at most $18b$. Nine swaps take row order to column order. Replacing
all nine by reversed column copies gives $2\le171b$ by the opposite parities.
Thus $d\ge4/(171\cdot9)^2>\Delta$. By homogeneity the failure quadratic form
is at least $\Delta\|\xi\|^2$ also on unnormalized vectors.

\subsection{Two tools for repetition}
\label{sec:repetition}

\textbf{Change of vector on the full commutant.} For a local von Neumann
algebra $M$, there is a unitary $U\in M_2(M)$ with
\begin{equation}
  \|U(v,0)-(w,0)\|^2\le
  2\|(\omega_v-\omega_w)|_{M'}\|,\qquad
  \omega_v(T)=\langle v,Tv\rangle .
  \tag{M2}\label{eq:M2}
\end{equation}
Use the Jordan decomposition $d=d_+-d_-$ of the difference on $M'$ and the
dominating functional $\Omega=\omega_v+d_-=\omega_w+d_+$. In its cyclic
representation $(\pi,z)$ the form $a(b^*c)$ for $0\le a\le\Omega$ is bounded
by $\|\pi(b)z\|\|\pi(c)z\|$. Moving a left multiplier through the form gives a
positive contraction $C_a\in\pi(M')'$ representing it. Thus $z_a=C_a^{1/2}z$
represents $a$. For a finite additive split the column of square roots is
isometric on the cyclic space since the contractions sum to identity. This is
the commutant Radon--Nikodym construction. It is a mathematical dilation, with
no efficient access to $C_a$ presumed.

Since $(1-\sqrt t)^2\le1-t$, the squared distance between
$z_{\omega_v},z_{\omega_w}$ is at most $2\|d\|$. The map
$bv\mapsto\pi(b)z_{\omega_v}$ extended by zero off the cyclic space is an
intertwiner $T_v$, and likewise for $w$. Hence $J=T_w^*T_v\in M''=M$ and the
cross inner product is $\langle w,Jv\rangle$. The block unitary
\[
  \begin{pmatrix}J&(I-JJ^*)^{1/2}\\(I-J^*J)^{1/2}&-J^*\end{pmatrix}
\]
has the required distance by expansion. Unitarity follows by polynomial
approximation for the square roots. Using just the algebra generated by the
other players in place of $M'$ would not put $J$ in $M$.

\textbf{Product exposure.} Suppose $q=\prod_i q_i$ is a finite product law and
$0\le a_x\le q(x)\sigma$, $\sigma(I)\le1$. Write $a=\sum_x a_x$, $r=a(I)$ and
$a_{iu}=\sum_{x:x_i=u}a_x$. Then
\begin{equation}
  \sum_i\left(\sum_u\|a_{iu}-q_i(u)a\|\right)^2
               \le24r^2\ln(1/r).
  \tag{M3}\label{eq:M3}
\end{equation}
Null terms are zero. Choose self-adjoint contractions $H_{iu}$ witnessing the
norms to arbitrary accuracy and center them as $Z_i(u)=H_{iu}-\sum_v
q_i(v)H_{iv}$. Put $d_i=\sum_x a_x(Z_i(x_i))\in[0,2r]$ with the signs chosen
positively. For $0\le t_i\le1/2$, scalar convexity on the spectral
distributions gives
\[
  \begin{aligned}
   r\exp\left(\sum_i t_i d_i/r\right)
   &\le\sum_x a_x\left(\exp\left(\sum_i t_i Z_i(x_i)\right)\right)\\
   &\le \prod_i(e^{2t_i}-2t_i)
   \le e^{6\sum_i t_i^2}.
  \end{aligned}
\]
In the averaged series every ordered word with a singleton index vanishes by
independence. Other words are bounded by the multinomial expansion with
multiplicities unequal to one and $\|Z_i\|\le2$. Taylor's remainder proves the
last inequality. Take $t_i=d_i/(12r)$ for $r>0$ and take the witness limit.
This proves \eqref{eq:M3} without measuring incompatible tests.

\subsection{Reduction from a random restriction to one coordinate}
\label{sec:restriction}

In the auxiliary game on $n$ coordinates give each player all its questions
together. Let $p_s$ be the winning mass on an independent uniform $s$-subset
$S$. Put $m=\lfloor\gamma n\rfloor$. If $p_m>\exp(-\gamma\Delta n/128)$,
telescoping the product from $p_0=1$ and using $m\ge\gamma n/2$ yields some
$s<m$ with
\[
  p_s-p_{s+1}\le p_s\Delta/64,\qquad H=s\ln D_0+\ln(1/p_s)\le\gamma n(\ln D_0+1).
\]
We will contradict the one-coordinate bound. For the other positions use this
independent mixture of product question laws, writing $q=q_X q_Y$ for row and
column.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lcllY@{}}
\toprule
\textbf{Component} & \textbf{Weight} & \textbf{Row} &
\textbf{Column} & \textbf{Eve} \\
\midrule
Free & $1/3$ & $q_X$ & $q_Y$ & $*$ \\
Fixed $(x,y)$ & $2q(x,y)/3$ & $x$ & $y$ &
$*$ with probability $1/4$, else $(x,y)$ \\
\bottomrule
\end{tabularx}
\end{center}

The erased triple has probability $q(x,y)/2$ and is common to both rows. Take
$b$ to comprise $S$, its questions, and these component labels elsewhere.
Prepare each player's remaining private question registers with square-root
amplitudes of the product probabilities. Include the full matrix algebra on
those labels locally. Control the projective answer measurements diagonally by
the registers, using the same controls for all $b$. For any winning answer
tuple $t$ on $S$, project each answer onto extensions of its part of $t$. Call
the product applied to the starting vector $v_{bt}$, with
$r_{bt}=\|v_{bt}\|^2$. Orthogonal question labels and commuting coarse
projections give $\mathbb{E}_b\sum_t r_{bt}=p_s$.

For player $P$ and $i\notin S$ write $v_u$ for the vector $v_{bt}$ with that
player's question at $i$ fixed to $u$ instead of superposed. Write
$M_P$ for its local von Neumann algebra including the question
registers. Define $L_{Pi}$ as follows, with the average bound
proved below.
\begin{equation}
  \begin{gathered}
   L_{Pi}=\sum_u q_i^P(u)\|(\omega_{v_u}-\omega_{v_{bt}})|_{M_P'}\|,\\
   \mathbb{E}_{b,i}\sum_t L_{Pi}\le p_s B,\qquad B=\sqrt{24H/(n-s)}.
  \end{gathered}
  \tag{M4}\label{eq:M4}
\end{equation}
Here $i$ is uniform outside $S$ and $q_i^P$ is that player's component law. To
prove \eqref{eq:M4} hold its entire residual question string fixed. Omitting
its projection gives the same functional on its full commutant for every such
string, of mass at most one. Restoring its projection decreases this
functional in positive order. Weighting by the product question probabilities
gives the premise of \eqref{eq:M3}. Summing those blocks agrees on the
commutant with coherent superposition, because distinct local labels are
orthogonal there. Hence $\sum_{i\notin S}L_{Pi}^2\le24r_{bt}^2\ln(1/r_{bt})$.
Concavity over at most $D_0^s$ answer slots padded by zeros and averaged over
$b$ gives $\mathbb{E}_b\sum_t r_{bt}\ln(1/r_{bt})\le p_sH$. Cauchy--Schwarz
with weights $r_{bt}$ proves \eqref{eq:M4}.

Remove the component label at $i$ from $b$ and fix the remaining data, $i,t$.
Write $v_{xyz}$ for the vector with three fixed question labels at $i$. Set
\[
  v_0=\sum_{x,y}\sqrt{q(x,y)}v_{xy*},\quad
  v_x=\sum_y\sqrt{q_Y(y)}v_{xy*},\quad
  v'_y=\sum_x\sqrt{q_X(x)}v_{xy*}.
\]
Use \eqref{eq:M2} with a private zero flag for each player.
Write $L_A,L_B$ for $L_{Pi}$ on the free component for Alice and
Bob, and $L_E(x,y)$ for Eve's value on the component fixed at $(x,y)$.
On the free row
obtain $U_x,V_y$ taking $v_0$ toward $v_x,v'_y$ with mean squared errors at
most $2L_A,2L_B$, respectively. Orthogonality of the column labels preserved
by $U_x$ gives
$\|U_xv_0-v_x\|^2=\mathbb{E}_y\|U_xv'_y-v_{xy*}\|^2$.
Inserting $U_xv'_y$ therefore bounds the mean squared error of $U_xV_yv_0$ to
$v_{xy*}$ by $4(L_A+L_B)$.

On the fixed row apply \eqref{eq:M2} to $(v_{xy*}+\sqrt{3} v_{xy,(x,y)})/2$
and the two separate vectors. The two Eve unitaries $T_0,T_1$ have squared
errors with $(e_0+3e_1)/4\le2L_E(x,y)$. Thus $W_{xy}=T_1T_0^*$ takes $v_{xy*}$
toward the shown vector at squared cost $\le2(e_0+e_1)\le16L_E(x,y)$. On
erasure use $W_*=I$. These moves commute across players.

Assemble $u_{xyz}=U_xV_yW_zv_0$ and $v_{xyz}$ in a direct sum with the actual
question weights and remaining data weights, summing over $t$. The squared
cost is at most $8(L_A+L_B)+16\mathbb{E}_{xy}L_E(x,y)$ before averaging the
remaining labels, since the last move is needed only half the time. Recovering
the free row in \eqref{eq:M4} costs a factor $3$, the fixed row $3/2$. Thus
\[
  \|v\|^2=p_s,\qquad \|u-v\|^2\le72p_s B\le p_s\Delta/64 .
\]
Indeed $H/(n-s)\le2\cdot10^{-11}\Delta^2$ and $72\sqrt{48\cdot10^{-11}}<1/64$.

Let $J$ be the coordinate failure projection using the actual questions and
the controlled coordinate measurements. Then $\|Jv\|^2=p_s-p_{s+1}$. Each
summand strategy starting from $v_0$ with the three local moves is legal for
one play, since each move uses only its own question. The homogeneous one-play
inequality gives
\[
  \sqrt{\Delta p_s}(1-\sqrt\Delta/8)\le\|Ju\|
  \le\|Jv\|+\|u-v\|\le\sqrt{\Delta p_s}/4,
\]
a contradiction. Consequently all-coordinate winning mass is at most
$p_m\le\exp(-\gamma\Delta n/128)$.

\subsection{Full question disclosure}
\label{sec:questions}

For effects $A_u,E_u$ commuting across families, $T=\mathbb{E}_u A_uE_u$,
$A=\mathbb{E}_u A_u$, $E=\mathbb{E}_u E_u$ obey $0\le T\le A,E$ and $AE=EA$.
Put $C=A+\epsilon I,F=E+\epsilon I$. The block with diagonal $C,F$ and
off-diagonal $T,T$ is positive by subtracting the all-$T$ block. The Schur
complement gives $TC^{-1}T\le F$. Conjugate by $C^{-1/2}$, take the
order-preserving square root and undo the conjugation. Since $C,F$ commute,
letting $\epsilon$ decrease gives $T\le(AE)^{1/2}$. Square-root monotonicity
follows by integrating $x/(x+r)$ against $dr/(\pi\sqrt r)$ and using order
reversal of inversion. Thus for every positive functional
\begin{equation}
  \mu(T)^2\le\mu(I)\mu(AE).
  \tag{M5}\label{eq:M5}
\end{equation}
The rightmost expectation uses independent copies of the index.

Take a public-question guessing strategy with joint success mass $p$ in
\eqref{eq:M1}. Draw the auxiliary shown set $J$ independently. First require
agreement everywhere and guessing just Bob's word on $J$. Fix $J,X_J,Y^n,b$
with Bob's answer $b$ retained at its original weight. On Alice and Eve use
$\mu(T)=\varphi(B_b^{Y^n}T)$. It is independent of $u=X_{J^c}$. The two
effects in \eqref{eq:M5} test Alice's agreement with $b$ and Eve's guess of
Bob's indicated letters. The latter target does not use $u$. Cauchy--Schwarz
over the fixed labels gives mass at least $p^2$ when Eve alone resamples the
missing rows. On agreement her target can equally be Alice's letters. Now fix
$J,Y_J,X^n,a$ with Alice's answer, using her unnormalized functional on Bob
and Eve. Apply \eqref{eq:M5} to $u=Y_{J^c}$ with Eve's first resampling
absorbed into her POVM. The mass is at least $p^4$ with both missing strings
resampled at Eve alone. Neither answer used in the argument was sent to Eve.
This is legal auxiliary play. Taking fourth roots proves \eqref{eq:M1}.

\section{Extraction with a seed from each endpoint}
\label{sec:bilinear}

Why retire the raw word before receiving a peer's seed?
If a key were a public linear form $LX$ of a retained raw word, a
single message chosen after $L$ could reveal the first bit of $LX$.
A leakage estimate for a function independent of $L$ would then be
inapplicable. Here a controller can retire $X$ before peer seeds arrive.

Arrange $n=s_0^2$ raw bits as a binary $s_0$ by $s_0$ matrix $X$. The row
controller chooses a uniformly random $b$ by $s_0$ matrix $R$ and the column
controller an independent uniform $s_0$-vector $v$. The key is
\begin{equation}
  Y=RXv .
  \tag{M6}\label{eq:M6}
\end{equation}
The row controller needs only $RX$ when $v$ arrives. The column controller
needs only $Xv$ when $R$ arrives. Neither image on this target is public.
Independent seeds on different edges are essential.

Let $a_X$ be positive normal blocks on any exterior von Neumann algebra,
$a=\sum_X a_X$ of mass $p\le1$, and $G=\sup_{(M_X)}\sum_X a_X(M_X)$ over
POVMs. For any integer $1\le r\le s_0$, fresh public independent seeds give
\begin{equation}
  \frac{1}{2}\mathbb{E}_{R,v}\sum_y
  \left\|\sum_X (1_{RXv=y}-2^{-b})a_X\right\|
  \le \tfrac{1}{2}\sqrt{p\,2^b\left(2^{2s_0 r}G+2^{-r}p\right)} .
  \tag{M7}\label{eq:M7}
\end{equation}
For a rank-one difference the collision probability of
\eqref{eq:M6} is $(1+2^{-b})/2$, which exceeds $2^{-b}$. The
first term under the radical in \eqref{eq:M7} accounts for low ranks.
Compare the operator-algebraic guessing and hashing bounds
of~\cite[Corollary~17 and Proposition~21]{BFS16}. A two-universal
collision bound would miss this term.

\begin{proof}
Apply the modular Gram lemma of Section~\ref{sec:6.2} to $a_X$.
The vectors $f_X$ have nonnegative cross entries of total sum $p$
and diagonal sum at most $G$. The real coefficient bound reduces
\eqref{eq:M7} to their centered vector squares.

For a difference $U=X+Z$ of binary rank $j$, the collision probability is
$2^{-b}+(1-2^{-b})2^{-j}$, since $Uv=0$ has probability $2^{-j}$. After
centering and summing over $y$, the coefficient of $\langle f_X,f_Z\rangle$ is
the excess over $2^{-b}$. At ranks at least $r$ the total contribution is at
most $2^{-r}p$. For fixed $U$ the sum of entries $\langle f_X,f_{X+U}\rangle$
is at most $G$ by Cauchy--Schwarz and translation. There are at most
$2^{2s_0r}$ differences of rank below $r$ by factoring through $r$ columns.
Cauchy--Schwarz over the seed and $2^b$ outcomes proves \eqref{eq:M7}.
\end{proof}

\section{Simultaneous secret pads on honest edges}
\label{sec:jointpads}

We prove Theorem~\ref{thm:pads}. The parallel square game bounds the
guessing mass, and the CHSH check tests the honest correlations during
the same measurement. We claim no key rate from CHSH alone.

Let $E=\binom{k}{2}$, $b\ge1$ be the per-edge \textbf{total} traffic cap in
bits, excluding this initialization, and $\lambda\ge1$. Put $h=\lambda^2$,
$l_0=\lambda$. The caps cover masks, including messages and dummy traffic in
both directions. Use the following parameters.
\begin{equation}
  \begin{gathered}
   r=b+2\lambda+4,\qquad
   J_0=E(4h+4l_0+32),\qquad J_1=E(b+1)s_0,\\
   s_0=\left\lceil 16(2r+E(b+1)+J_0+b+2\lambda+1)/c\right\rceil .
  \end{gathered}
  \tag{M8}\label{eq:M8}
\end{equation}
Thus $s_0\ge r$, $n=s_0^2\ge\max(h,2/\gamma)$ and
$c n\ge(2s_0r+J_0+J_1+b+2\lambda)\ln 2$. All constants have rational upper
bounds and these choices are polynomial.

For scale, take $k=3$, $b=1$ and $\lambda=128$. Then $E=3$, $r=261$,
$J_0=198240$ and $c\approx5.919\cdot10^{-34}$ by \eqref{eq:M1}.
Equation~\eqref{eq:M8} gives $s_0=5.3803892736\cdot10^{39}$ and
$n\approx2.895\cdot10^{79}$ square positions per edge. Even this
one-bit illustration is impractical. The full compiler requires a larger
traffic cap.

\subsection{Questions, checks and seed exchange}
\label{sec:questions-protocol}

\begin{enumerate}
\item Orient every edge by index, with the lower index playing Alice (row) and
the higher playing Bob (column). Before any publication, each honest
controller draws independent questions for each peer. In $n+h$ positions Alice
asks uniform square rows throughout. Bob chooses one secret test location by a
fair bit within each of the first $h$ disjoint pairs of positions, hence
exactly $h$ tests. In the other $n$ positions he asks independent uniform
square columns. At tests he asks a fair CHSH bit $y\in\{0,1\}$ and takes one
sign. One joint question and one joint answer per lab suffice. Decode every
missing answer locally to fixed legal signs. The only inputs to the devices
are local questions. In particular Alice receives no test designation.
\item After all honest answer records are closed, exchange the question words.
Reject malformed patterns. For tests exchange Alice's two answer signs and
Bob's sign. Keep for the CHSH score just rows 1 and 2, using the first sign in
row 1 and the second sign in row 2. With row bit $x'=x-1$, win for sign
product $(-1)^{x'y}$. Require at least $h/2$ scored positions and win fraction
at least $27/32$. No test answer enters the raw matrix. The remaining $n$
intersections in order give $X_A,X_B$.
\item Alice sends an independent fair $l_0$ by $n$ matrix and its product with
her flattened word. Bob verifies equality with his product. Exchange local
pass bits. All lengths, deadlines and inactive defaults are fixed. Finish this
stage on every edge before the next. There is no individual error dialogue.
\item \textbf{Before sending or receiving any extraction seed}, each honest
controller independently draws its own seed on every edge, computes $RX_A$ or
$X_Bv$ as appropriate and retires the raw data. Use defaults on invalid
sessions. Only the local seed, this image, flags and public data can be used
later. Exchange the seeds. Compute \eqref{eq:M6} with the local image and the
received seed, rejecting invalid lengths. No hash value is confirmed. Require
start approval from every party after all local checks and valid receipts. An
honest rejection sends no approval to anyone. A party missing any approval
stops permanently at that deadline. If an honest party may use any pads,
all honest pre-approval checks passed. Section~\ref{sec:guards} specifies
the schedule when only some parties receive all approvals.
\end{enumerate}

The honest CHSH measurements at Bob are the transposes of $(X\otimes I+(-1)^y
Z\otimes I)/\sqrt{2}$ in the implementation of Section~\ref{sec:play}. The
scored win probability is $\omega=(2+\sqrt{2})/4$. Independent honest
realizations fail the score or count with probability at most
$e^{-h/18}+e^{-h(\omega-27/32)^2}$ per edge by Hoeffding. The square words
agree exactly. To sample ternary letters use two-bit rejection, capped at
$2\lambda$ attempts per letter, aborting on exhaustion. For the analysis
replace this by exact uniform sampling at cost at most
$\epsilon_q=2E(n+h)4^{-2\lambda}$ by coupling. The cutoff abort is input-free.
The simulator uses the same bounded sampler. One can couple to an unlimited
fair ternary tape until the first exhaustion, charging its mass once and
simulating the actual stopped history on both sides. In particular the
nonexhausted measure is dominated by the uniform question law at the original
weights.

The CHSH test has the ordinary quantum upper tail even for joint answer words.
Fix the test set, scored subset and all other independent settings. The scored
question bits are independent fair pairs. For any subset of $j$ scored
positions the expectation of the product of signed win variables ($+1$ on a
win) is bounded in absolute value by $2^{-j/2}$. Indeed, fixing unused
questions leaves a parity observable of norm at most one per local question
word. The matrix of predicate signs is the order-$2^j$ Walsh matrix whose
square is $2^j I$. Apply Cauchy--Schwarz to the two lists of vectors from the
local observables on the state, dividing by $2^{2j}$. Expanding the
exponential moment of the number of wins in these products, with nonnegative
coefficients for positive tilt, bounds it by the binomial moment at $\omega$.
Markov's inequality gives tail $e^{-2u^2 m}$ above $\omega+u$ on $m$ scored
positions. This is a score bound. The secrecy proof uses the parallel square
constraint, and does not infer an independent EPR pair for each observed CHSH
win.

\subsection{Joint replacement in the presence of rushing}
\label{sec:simultaneous}

Two individually uniform keys could be identical. Such a pair of
$b$-bit keys has distance $1-2^{-b}$ from two independent uniform
keys. To rule this out, we replace one key at a time while retaining
the short images needed for the other keys.

Fix any honest edge $e$. Fix independent non-target question coins, the target
test pattern and target test questions, leaving the square questions
independent. Marginalizing the other answers at the two endpoints gives
exactly a strategy in \eqref{eq:M1}. Other labs and their processing can be
part of $\mathcal{N}_{ij}$. In particular the colluders may learn both target
question words. The comparison does not fix a first answer, score, or passing
event as a normalized prior.

An accepted unequal word pair on any honest edge costs at most $E2^{-l_0}$ in
total, by the fresh tag matrix. Remove these paths only when an honest use is
possible. For the following comparison restrict to the event of all honest
pre-seed checks passing and all honest-edge words agreeing. If a pre-seed
check fails, an honest approval is absent and no honest pad is used. Those
paths can be run literally. On the restricted mass, for the target word,
enlarge the exterior by the following data.

\begin{itemize}
\item All pre-seed public data, test disclosures, flags, tags and the
adversarial state.
\item All independent \textbf{non-target} honest seed coins and every
non-target local image at an honest party, including on mixed edges.
\end{itemize}

The guessing mass for this enlarged array is at most $2^{J_0+J_1}e^{-cn}$.
Here is the counting argument for active communication. Give independent
question and tag-matrix coins for free. Guess a fixed complete padded list of
all honest answer-dependent public fields through step 3, and of the
non-target images. There are at most $2^{J_0+J_1}$ lists. Per edge at most
$3h$ signs, $l_0$ tag bits and the fixed flags fit in $J_0$. On invalid paths
send independent question and matrix coins as scheduled and pad the dependent
fields to the same lengths. For each list run the exterior with those replies
hardwired. Its arbitrary adaptive messages, subsequent tests and final guess
pull back to one POVM given the target questions. Ignoring the requirement
that the guessed list was true and dropping further restrictions except target
equality only increases the successful mass. This follows by summing the
positive blocks of the original two joint POVMs, including all other local
answers. Bound the resulting term by \eqref{eq:M1} and sum the lists. There is
no enumeration of the adversary's transcript, measurements, or private states.

The target seeds have not yet been used in this comparison.
Equation~\eqref{eq:M7} costs at most $2^{-\lambda}$ by \eqref{eq:M8}. Given
the retained data, the target \textbf{key} and its public seeds suffice for
the entire continuation. In particular every malicious seed chosen after
seeing these public seeds can be processed using an already retained, short,
non-target image. No new query to the raw word is needed. This is why a length
count is valid even with rushing. Do not retain the two target images in the
comparison. Other honest-edge keys can be computed from their images or
replaced with fresh uniform values. Projecting away surplus labels and
telescoping over honest edges proves their joint replacement by independent
equal uniform keys, at total cost
\begin{equation}
  \epsilon_A=\epsilon_q+E(2^{-l_0}+2^{-\lambda}).
  \tag{M9}\label{eq:M9}
\end{equation}
Pre-approval failures caused by late messages are simply part of the
continuation. Each encrypted post-initialization bit uses a distinct pad
location, even on padding paths. Thus honest-edge ciphertexts can be simulated
by independent fair bits and the actual plaintext sent on an internal private
link. On a mixed edge use the real honest local key and XOR both ways at that
endpoint. No secrecy or agreement on that edge has been assumed. More
precisely, after the stored images have been computed, separate the global
event that every honest pre-seed check passed from its complement. On the
complement run the original stopped process, including any mixed-edge traffic
before the missing approval is detected. No active plaintext uses a pad there.
In the first event retain the equal-word blocks for \eqref{eq:M7}. On the
remaining unequal-word mass compare the real and ideal keys with the same
outside marginal directly, costing at most that mass. An approval decision
depending on a late public seed can be made after these replacements. This
proves Theorem~A.

\section{One register value across all honest verifiers}
\label{sec:register}

Ishai, Prabhakaran and Sahai~\cite{IPS} established statistical MPC
with a dishonest majority in the OT hybrid. For quantum lifting and
its application to MPC see Unruh~\cite[Theorem~15 and Section~6]{UnruhUC}.
Here we check common
registration, visible prefixes and private output laws directly for
our pad and batch interfaces. For different preprocessing and cost
objectives compare MASCOT~\cite{MASCOT}, the online costs of
Lee et al.~\cite{Lee} and the PIR-authenticated multiplication triples
of Boyle et al.~\cite{Boyle}.

To prove Theorem~B, use the pads of Theorem~A to carry private authenticated
messages. Work first with those private messages, public authenticated
point-to-point messages and bit OT with abort. The latter takes $(m_0,m_1)$
and a bit $c$, returns only $m_c$ to the receiver, and gives the sender no
receipt depending on $c$. The simulation interface sees the corrupt inputs and
supplies the corrupt outputs. There is no security requirement inside the
coalition. A call that fails to complete at an honest participant stops it.
All messages are dephased. The same corrupt normal instruments run on
simulated classical observations.

\subsection{Synchronization without assuming broadcast}
\label{sec:guards}

Use a fixed public order of elementary messages and calls. Before each, every
live honest party sends an authenticated ready bit to all, only if all earlier
local checks passed. Missing readiness from any party stops the recipient
permanently. Inactive parties send no live readiness. For a public value, the
speaker sends it to all, then each echoes to all its received value or
failure, with the speaker checking its own value. Accept locally only with a
full identical valid list. Treat a failed guard as inactive, even if others
proceed. Do no subsequent dependent action until the next guard. Use a final
guard for external delivery. Private proofs are split into elementary
transmissions with local checks in their specified order. Local checks with no
further transmission precede the next guard. Use fixed-size public envelopes,
role and session labels, deadlines, strict parsing, padding and generic stop
signals. Public branches that affect the schedule use only echoed data. A
malformed packet gives no additional opening attempt.

If any honest party starts an action, all honest parties sent readiness for
it, so all accepted their preceding checks. If all honest parties accepted an
echo, all saw the same value, since the list includes every honest echo. A
failed guard or a failed check at one honest party precludes \textbf{any}
honest action after the next guard. A subset may have acted in the intervening
step. Its messages and readiness must still be simulated. We will use prefix
distributions for this purpose. No common-delivery broadcast is inferred. With
a single honest party these statements reduce to its own checks.

\paragraph{Asymmetric start approval.}
Suppose a corrupt party withholds approval from honest $i$ but sends
it to honest $j$, who receives all approvals. From the approval
deadline on, $i$'s slots are inert,
with the prescribed inactive padding and no live readiness. Keep the
actual approvals, omissions, timeouts, stop flags and any traffic of
still-live parties. In Theorem~B the first guard precedes the first
elementary action. For a concrete schedule in Theorem~C, put a guard
after the first edge's serial setup, outside every coin move
(Section~\ref{sec:orders}). Record each send by a live endpoint until
its first failure. In Theorem~D let $j$ send its entire vector in the
global exchange before acting on incoming failures. The missing
envelope from $i$ has an internal zero default and a separate failure
flag. Keep any intervening batch traffic and apply the batch readiness
guard of Section~\ref{sec:conversions}. In each schedule $i$ sends no
readiness, so no honest party passes the first subsequent guard.
The same reasoning applies if the first guard in Theorem~C is deferred
to batch readiness. With just one honest endpoint,
missing approval stops it immediately, and receipt of all approvals
leaves its own later checks in force.

Our echo and guard rules allow selective abort. For protocols
optimizing broadcast use see~\cite{BroadcastOT,BroadcastIT}.
Cohen et al.~\cite{Cohen} study round complexity with unanimous
or identifiable abort. These delivery conditions are stronger than
the option to suppress individual lists here.

\subsection{Local authentication and affine checks}
\label{sec:local-cells}

Use $\mathbb F_2$ through Section~\ref{sec:caps}. For every ordered
owner--verifier pair instantiate Section~\ref{sec:7.2} separately,
with $m_0=3\lambda$ calls per elementary bit and \textbf{fresh splits
at each verifier}. Apply the parity and spending lemma of
Section~\ref{sec:3.1} with $l=16\lambda$, $P=8l(F_*+1)$ and the cap
$F_*$ of Section~\ref{sec:caps}. The local assignment is the majority
of the $P$ assigned pair sums at registration, ties zero. Burn both
sides and stop on index exhaustion after $2\lambda$ trials.

At most $l F_*<P/8$ pairs are spent per cell. The two local errors
are $2^{-\lceil m_0/2\rceil}$ per table and $(11/14)^l$ per assertion.
The parity sampler uses each corrupt verifier's own tables, including
on partial proofs. Independent splits justify these local simulations
even for colluding verifiers. The resulting assignments at different
honest verifiers still have to be compared.

\subsection{Global registration}
\label{sec:common}

In the copy circuit of Section~\ref{sec:party-limit}, separate local
openings would allow a different bit for each honest recipient.
A common challenge tests the copies against each other.

Put $d=k\lambda$. For each
new global bit $x$, create local authenticated cells for it and $d$
independent fair masks $y_{jh}$ with \textbf{every other party as verifier},
with the same mask values across verifiers. The owner alone keeps the actual
bits, while each verifier keeps its private one-use tables. The indices are
$j\in[k]$, $1\le h\le\lambda$. Finish all local registrations before the first
challenge. The masks are auxiliary local cells and do not recursively invoke
this procedure.

In public order each $j$ supplies independent fair challenge bits $c_{jh}$ by
echo. An honest owner answers each by the single echoed bit
\begin{equation}
  z_{jh}=y_{jh}+c_{jh} x .
  \tag{M10}\label{eq:M10}
\end{equation}
Verify it by the local affine procedure against \textbf{each} verifier's own
cells. A later global affine opening consists of one echoed claim and its
separate local affine checks against every verifier. The public protocol fixes
the coefficient vector. Use it only after all checks, with the guards of
Section~\ref{sec:guards}.

For a corrupt owner, when storage ends fix its assigned local values at honest
verifiers. If two $x$ values differ, choose the first such pair. Their masks
for a slot can be arbitrary, even different. For \eqref{eq:M10} to be true at
both, the challenge must be their fixed mask difference. The $\lambda$ slots
of any one honest challenger are fresh, so the mass of finishing with
disagreement is at most $2^{-\lambda}$ once local consistency is enforced.
Refusals and selective echoes only decrease the mass. If there is just one
honest verifier use its value. Assign the resulting common bit once. There is
always at least one honest verifier of a corrupt owner. If an honest party
stops during this procedure the next dependent step cannot run. An extra
simulation stop on surviving disagreement can therefore be made at the end of
the procedure.

For an honest owner, each $z_{jh}$ is fresh uniform even with an adaptive
public challenge. Prior receipts are choice independent and its own mask
occurred in no earlier public response. The simulated local proofs reveal only
these bits. Equivalently defer each mask by setting $y_{jh}=z_{jh}+c_{jh}x$.
The masks used in \eqref{eq:M10} are never used again. These statements
include the verification of a prefix followed by refusal. In particular they
do not charge a factor for the number of later uses of $x$ beyond the explicit
spending cap.

\subsection{Local multiplication}
\label{sec:local-and}

Apply \eqref{eq:8} to globally registered $w=xy$ with $d=k\lambda$
trials cycling through all parties $\lambda$ times. In each trial register
fresh $a,b,f=ab$ before the designated challenger's echoed bit. On zero
globally open and check the triple. On one globally open
$\alpha=x+a,\beta=y+b$ and verify
\begin{equation}
  w+f+\beta a+\alpha b+\alpha\beta=0 .
  \tag{M11}\label{eq:M11}
\end{equation}
Under \eqref{eq:M10} the same assignments face both possible questions.
At least $\lambda$ challenges are honest, giving $2^{-\lambda}$ error
by Section~\ref{sec:7.2}. For an honest owner use its triple or masked
pair sampler since the registrations reveal nothing before the challenge.

\section{A checked product across two owners}
\label{sec:cross}

For every ordered use between distinct owners $A,B$ prepare registered affine
expressions
\begin{equation}
  (p,d_A)\ \text{at }A,\qquad (v,t)\ \text{at }B,\qquad
                 p+t=d_Av .
  \tag{M12}\label{eq:M12}
\end{equation}
In this section write $d'$ for $d_A$ to distinguish it from the challenge
count. We prove three residual randomness statements on the enforced
execution. If only $A$ of the two owners is honest, $d'$ is fair and hidden.
If only $B$ is honest, $v$ is fair and hidden. If both are honest, $p,d',v$
are jointly independent fair bits hidden from the coalition. Each is a
statement about the ability to sample the remaining coins after the visible
prefix, with its actual weight. When both are corrupt only \eqref{eq:M12} is
required.

\subsection{Testing the declarations before combining them}
\label{sec:defects}

Run Section~\ref{sec:7.3} with $(A,B,d')$ for Alice, Bob and $d$.
Use $s=\lambda+1$, $N=s^3$ and $4N$ candidates, globally registering
all four declarations per candidate. For the flags \emph{every} party
globally registers a fresh uniform $4N$-bit tape. Finish all registrations
before opening any tape, then open all and XOR. Globally open flagged
declarations and check \eqref{eq:M12}. Stop on failure or shortage,
keeping the first $N$ untested positions in public order. Classify
defects before opening the flags.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
\textbf{Corrupt owners} & \textbf{Defect before testing} \\
\midrule
$A$ only & The offered pair differs from the assigned pair $(p_i,p_i+d'_i)$. \\
$B$ only & The actual choice or return differs from the assigned $(v_i,t_i)$. \\
Both & The four assigned bits violate \eqref{eq:M12}. \\
Neither & None. \\
\bottomrule
\end{tabularx}
\end{center}

For example, if both owners are corrupt, the assignment
$(p,d',v,t)=(0,0,0,1)$ changes the wire sum by one. A check run
only by the owners gives no evidence to an honest verifier. This
is why the third row tests the declared relation itself.

At least one honest tape is hidden through all registrations. Use
assigned corrupt tapes even on refusals. Section~\ref{sec:7.3} now
applies to each mixed case. With both owners corrupt a flagged defect
fails surely by the global check, independent of any internal call.
Thus impose the same stop after a passing test with at least $\lambda$
initial defects, at cost $(3/4)^\lambda$ on the common prefixes.
Honest shortage costs at most $e^{-N/2}$. An anchor can still be defective.

\subsection{Block comparisons and residual randomness}
\label{sec:blocks}

Use the $s$ by $s$ array of blocks of size $s$ in Section~\ref{sec:7.3}.
Make every opening global. In each block open $\delta_i,\gamma_i$
before $P_i,Q_i$ and require $P_i=Q_i$. The equal-error argument
applies to the four assigned bits even with two corrupt owners.
Keep the first candidate in each passing block. Against one corrupt
owner the same clean-block proof leaves $v_0$ or $d'_0$ free.

With both owners honest fix any anchor $(p_0,d'_0,v_0)$. The map
from the other triples to $(\delta_i,\gamma_i,P_i)_{i\ne0}$ is bijective.
The differences recover $d'_i,v_i$ and then $P_i$ recovers $p_i$.
Since $Q_i=P_i$, the whole anchor triple stays uniform even through
a partial disclosure. Other blocks never use these coins.

Apply the row and across-row formulas of Section~\ref{sec:7.3}, opening
only $\delta_{ij}$ for $j>1$ and $\gamma_i$ for $i>1$. They give
\eqref{eq:M12} and the two mixed-edge conclusions. With honest owners
the within-row differences leave independent fair bases $d'_i$ and
the last differences leave $v$ fair independently of them. The sum
$d'=\sum_i d'_i$ is fair. Even given both masks, a free $p_{ij}$ makes
$p=\sum_{ij}p_{ij}+\sum_i\gamma_i d'_i$ uniform. This proves all three
claims with earlier correlations retained. Use fresh coins per use
and no device calls.

\subsection{Use on affine shares}
\label{sec:use}

For affine bit $x$ at $A$ and $y$ at $B$, globally open $\alpha=x+d'$ and
$\beta=y+v$. Define shares
\begin{equation}
  u_A=p+\beta d'+\alpha\beta,\qquad u_B=t+\alpha v .
  \tag{M13}\label{eq:M13}
\end{equation}
This is \eqref{eq:10} on global assignments, so the sum is $xy$.
Every corrupt share is computable from assignments and public bits.
The one-use argument gives a fresh fair disclosure at each honest
owner. With two honest owners both disclosures leave $p$ free.
For two corrupt sides all disclosures are verified against the assigned global
expressions. In particular at $(x,y)=(0,0)$ the two shares are both $p$. This
supplies a hidden shared zero for refreshing output shares, with the same
checks for every possible corruption pattern.

\section{Evaluation and delivery of private outputs}
\label{sec:delivery}

\noindent\textbf{Input-free preprocessing.}
Prepare all reserved correlations before using any application input.
This ends the input-free phase.

\noindent\textbf{Application registration.}
The application phase begins with registration. Each owner first
globally registers each of its input bits, representing it by that owner's
share and zero shares elsewhere. Register an independent private mask $\rho_o$
at the recipient of every output occurrence $o$. Fix constants at party 1.
Complete all input registrations before evaluation. For each wire use $k$
affine expressions on the respective local registers. Add shares for XOR. For
an AND of wires with shares $x_i,y_i$ take all $k$ local products by
\eqref{eq:M11} and all $k(k-1)$ ordered products $x_i y_j$ by fresh uses of
\eqref{eq:M13}. Each owner adds its resulting contributions. Keep coefficient
vectors modulo two instead of recursively duplicating formulas. Induction
gives the correct wire sum on the honest inputs and the \textbf{same} vector
of assigned corrupt inputs at every use.

\subsection{Hiding the individual output shares}
\label{sec:refresh}

A raw wire may consist entirely of one owner's input share. Masking
only the recipient's share would expose the input if the recipient
were a different party. We first randomize the sharing without
changing its sum.

For each output occurrence take its share vector and add a separate checked
$(0,0)$ product for every unordered pair, one share at each endpoint. Add
$\rho_o$ at its recipient. Globally open all $k$ resulting shares in public
order. After all openings and the final guard, the recipient XORs the shares
and its own mask privately. Never test an opening against the recipient's
expected result. Do not emit even a partial external list before the final
guard. On enforcement, every delivery equals the designated circuit result. A
party may locally abort at a late guard.

To see privacy let $H=[k]\setminus \mathcal I$ and fix the corrupt-side data and all
public disclosures up to these share openings. The random zero additions on
honest--honest edges are still independent fair coins by
Section~\ref{sec:cross}. Their incidence vectors span precisely
\[
  \{w\in\mathbb{F}_2^H:\ \sum_{i\in H}w_i=0\}.
\]
Every column has even parity, and the star from any one honest party spans by
assigning all the other coordinates. The image of uniform coins is uniform on
the image by equal fiber sizes. This also holds for $|H|=1$, where the image
is zero. No refreshing is needed for the corrupt components to be determined
by the simulated data. There are two cases for the recipient $r_o$.

\begin{itemize}
\item If $r_o\in \mathcal I$, honest public shares are uniform subject to sum
  $C_{r_o,o}+\rho_o+\sum_{i\in \mathcal I}z_{i,o}$, where $z_{i,o}$ are the assigned
masked corrupt shares.
\item If $r_o\in H$, the extra independent hidden mask makes the entire honest
vector uniform. It has never been used in a visible equation except the
private-mask consistency tests of Section~\ref{sec:common}, whose responses
were independent of it.
\end{itemize}

In both cases use fresh randomness for each occurrence, including repetitions.
These are distributional identities on full share vectors, so sending
prefixes, checking intervening proofs and stopping selectively are common
processes. The statement for $r_o\in H$ remains valid even when all other
shares are corrupt.

\subsection{One straight-line simulator for the coalition}
\label{sec:kernel}

\begin{enumerate}
\item Run the input-free procedures on the given interfaces. Use
Section~\ref{sec:jointpads} on honest links. At mixed links simulate the
actual honest classical transport. The addresses, lengths, deadlines,
readiness and echoes are visible. Redirect calls with two corrupt ends to the
coalition. For calls with two honest ends, handle them internally. Generate
the visible part of Section~\ref{sec:cross} with genuine input-free
randomness, recording assigned corrupt bits, offered pairs and choices. No
application input is required. Apply the extra stops bounded in
Section~\ref{sec:caps}. The remaining honest mask coins of
Section~\ref{sec:cross} can be discarded by the simulator after preprocessing.
Their distribution given visible data permits fresh disclosures at the
designated uses.
\item For honest registrations simulate receipts, mask challenges and visible
checks by Section~\ref{sec:register}. At a corrupt owner keep real checking
tables for honest verifiers and use the actual answers, including failures.
Extract the assigned corrupt input vector. For a nonempty coalition a
failed registration may cause early abort. After successful registration
submit once and retain the corrupt outputs privately. Later stops can
suppress all honest results. For the empty coalition there is no corrupt
input or result. Signal the common abort from the input-free history
of step~1 or let the service deliver all lists, up to the charged errors.
\item For each local proof use assigned corrupt expressions or the honest
disclosure sampler of \eqref{eq:M11}. At each distinct-owner product use the
actual corrupt claims and check them, simulating an honest disclosure by a
fresh bit when its turn comes. Track every corrupt affine expression by the
public circuit and assignments. A challenge to an honest verifier of a corrupt
owner never requires that verifier's own application input. For honest-owner
proofs the sums and openings are generated on demand from the claim and the
corrupt verifier's offered tables. Checks between two honest parties are valid
by construction and are private.
\item Draw each honest output share vector by the two laws above. Verify
corrupt claims against their own data. Simulate every guard and readiness,
including a last partial transaction. Deliver to exactly the honest parties
clearing their final checks. No value depending on a delivered private output
is fed back.
\end{enumerate}

Here and in Section~\ref{sec:cross}, deferred randomness means equality of
\textbf{visible} kernels. The proof can keep hidden shares in the real
experiment for the correctness induction. For example at a mixed
multiplication with honest $B$, fixing $y$ and the past, the map $v\mapsto
y+v$ is a permutation of a still free bit. After using it once there is no
second use of this mask except within a private affine expression. Subsequent
global proof transcripts have the claim-only law. Future masked openings use
fresh free bits. At delivery the incidence calculation works for every
previous hidden sharing. These facts prove the kernel equality inductively,
without choosing an honest input in the simulator.

For clarity about quantum side information, expand over classical input labels
and append the common operation of the corrupt strategy after every simulated
prefix. Equal kernels multiply exactly the same positive normal blocks,
including off-protocol stops. On a prefix where a corrupt message is
incorrect, the honest checks still run until their first failure. Additional
enforcement stops affect only the success mass specified below. A subset that
reaches the next guard after another honest party stopped cannot issue a
further live action. Honest ready bits depend only on syntax and check results
available in the simulation, with the sampling failures charged separately.
This proves the claimed equality apart from those mass costs on the whole
joint output.
In particular, with no corruption the same setup operation is used
on each input block. Its outcome can be correlated with the reference
and honest inputs through the initial apparatus. Summing the blocks
preserves that joint law.

\section{Resource and error bounds for Theorem B}
\label{sec:caps}

The following bounds count the messages and checks before any
instance is sampled. They also fix how many positions to allocate
to a batch on each edge. Recall $d=k\lambda$, $s=\lambda+1$,
$N=s^3$ and $E=\binom{k}{2}$.

Write $I,O,a$ for total input bits, output occurrences and AND gates, and let
\[
  \begin{aligned}
   B&=k(k-1)a+EO,\qquad L=ka,\\
   R_0&=I+O+(1+3d)L+4N(k+4)B,\\
   F&=kO+3d L+(4Nk+21N+2)B .
  \end{aligned}
\]
These count distinct-owner uses, local products, global bits and global affine
disclosures excluding \eqref{eq:M10}, respectively, as upper bounds. The $4Nk$
flags, at most $16N$ sampled bit openings, $4s^2(s-1)$ block disclosures and
$s(s-1)+s-1$ combining disclosures fit the indicated cap per use, plus two for
\eqref{eq:M13}. Define
\[
  \begin{gathered}
   R_*=(1+d)R_0,\qquad F_*=(k-1)(F+dR_0),\\
   P=8l(F_*+1),\qquad N_E=2P(k-1)R_*,\qquad
   Q=\max(1,4NB+m_0N_E).
  \end{gathered}
\]
Thus $N_E$ bounds elementary tables and $Q$ bounds total ideal bit calls.
Reserving $Q$ per edge is safe. For index sampling take at most $l F_* R_*$
draws. With Section~\ref{sec:jointpads} used for traffic, the half distance is
at most
\begin{equation}
  \begin{aligned}
   \epsilon_B={}&\epsilon_A+N_E2^{-\lceil m_0/2\rceil}
   +F_*(11/14)^l+(R_0+L)2^{-\lambda}\\
   &+B(3/4)^\lambda + l F_* R_*2^{-2\lambda}.
  \end{aligned}
  \tag{M14}\label{eq:M14}
\end{equation}
For direct private messages omit $\epsilon_A$. To justify the sum, enforce
first elementary agreement, then local affine consistency, then the common
value in \eqref{eq:M10}, local products and the bound on initial defects in
surviving tests. At each change stop only on a new bad success. Use the
previously proved bounds on the still common prefixes. For the index sampler,
the probability of each returned index together with success is at most the
ideal uniform weight. Thus the soundness estimates apply directly on
successful draws. Use the same bounded sampler in the simulator. An exhaustion
at any step can be charged once on the coupled prefix, with no division by its
probability of success. With honest equipment and controllers add the
Section~\ref{sec:jointpads} completion estimates, index exhaustion and $B
e^{-N/2}$ for shortages to the honest abort bound. These are negligible for
polynomial-size families.

All counts are polynomial. For example a local affine claim has at most $l$
lists of at most $R_*$ indices, sums and challenge responses, each response
using at most $R_* (1+m_0)$ bits. Guard and echo overhead is at most quadratic
in $k$ per transmitted symbol times the polynomial address width. One can
serialize the public schedule with maximal lists, explicit stop envelopes and
zero padding, charging unexecuted slots once. This also bounds the number of
rounds by a polynomial. Define the cap $b$ of \eqref{eq:M8} from the public
circuit and padded message format, independently of all secrets, including the
transfer implementation below if used, \textbf{before} adding pad
initialization. The latter uses $O(E(n+h+l_0 n+(b+1)s_0))$ bits up to framing
and readiness. No bound is defined recursively through the device test. This
completes Theorem~B.

\section{Straight-line random batch OT with programmable matrices}
\label{sec:batch}

Peikert, Vaikuntanathan and Waters~\cite{PVW} introduced the dual-mode
OT framework. Quach~\cite{Quach} instantiates it from LWE with a reusable
common reference string. For C and D we first use a programmable matrix
per position, then generate the matrices interactively. The endpoints
see the matrix. Others see the traffic of the generation protocol.
Each switch precedes use of the corresponding secret, a short relation
against the receiver or two decodable columns against the sender.

\subsection{Decisional LWE and the finite circuit interface}
\label{sec:finite}

For $\lambda\ge2$ use $q,b_q,M$ and the errors of
Section~\ref{sec:1.1}, with $N_0=M-1$. In row notation the fresh laws
are $(A,As+e)$ and $(A,u)$ with $A\in\mathbb{Z}_q^{M\times\lambda}$
uniform. Apply the introduction's finite interface to each comparison,
including coalition, framing, controllers, output computation and observer.
At every polynomial size $\epsilon_{\mathrm{L}}$ bounds the maximum
binary advantage on implemented laws with arbitrary independent
polynomial-qubit advice. Include the negligible truncation at
$|j|\le\lambda^2$, dyadic sampling and whole-test synthesis errors here.
Use $O(\lambda+\log M)$ guard bits beyond the required precision and
the same finite initial defaults. The averaged effect estimate applies
with commuting multiplicity and leaves Theorem~A unrestricted.

\subsection{Matrices and the real transfer}
\label{sec:transfer}

Give each position on each edge its own public $(A,c)$ with uniform $M$-vector
$c$ independent of $A$. In this section only, a programmable coin interface
supplies the uniform bits in the real execution and allows the simulator to
supply the alternative distributions proved below. Section~\ref{sec:plain} and
Section~\ref{sec:barrier} implement generation. Reserve one bit of random OT
per position. Orient edges by index, with sender $S$ and receiver $T$.

\begin{enumerate}
\item $T$ chooses a fair bit $v$, draws a fresh LWE column $b_v=As+e$ and sets
$b_{1-v}=c-b_v$. Send $b_0$ only.
\item $S$ takes independent fair pads $m_0,m_1$ and reconstructs $b_1=c-b_0$.
For each $j$ send an independent encryption of $m_j$ under $b_j$ as follows.
Let $t=\lceil\lambda^{1/4}\rceil$, $K_0=64t$, $D_r$ be the least power of two
at least $256K_0 M$, and $Q_z$ the largest power of two at most $q/(8t)$. Sum
$t$ independent vectors uniform in $\{0,\ldots,D_r-1\}^M$ to get $r_0$.
Independently sum $t$ uniforms in $\{0,\ldots,Q_z-1\}$ to get $z$. Send
\begin{equation}
  (u,w)=(A^{\mathsf{T}}r_0,\ b_j^{\mathsf{T}}r_0+z+(q/2)m_j).
  \tag{M15}\label{eq:M15}
\end{equation}
\item $T$ rounds $w-s^{\mathsf{T}}u$ in the selected entry to the nearer of
$0,q/2$ on the circle with fixed ties. This is total on all well-sized
entries. Reject malformed packets before decoding, with no choice-dependent
complaint.
\end{enumerate}

Use one vector round in each direction across all positions and edges,
allowing rushing within the rounds, with the same prescribed actions on stops.
Every honest choice and pad is independent of all the earlier equipment. For
valid keys, $tM(D_r-1)\lambda^2=O(\lambda^{9/2}\log^2\lambda)<q/8$ eventually,
and $0\le z<q/8$. Thus \eqref{eq:M15} decodes exactly for the bounded errors.

\subsection{Corrupt receiver and a short relation}
\label{sec:receiver}

Write $[A\mid c]$ for the augmented matrix. Draw its first $N_0$ rows
uniformly. Set the last to their subset sum for a secret fair binary vector
$a$, plus $q/2$ in the last coordinate only. With $h=(-a,1)$ this gives
\[
  h^{\mathsf{T}} A=0,\qquad h^{\mathsf{T}}c=q/2 .
\]
The public distance to uniform is at most
$\delta_*=\tfrac{1}{2}\sqrt{q^{\lambda+1}2^{-N_0}}$.
Indeed the difference of distinct subsets is uniform by a unit coefficient.
For an output space of size $U$ the expected squared Euclidean deviation of
the subset distribution from uniform is $(1-1/U)2^{-N_0}$. Apply
Cauchy--Schwarz in outputs and then in matrices. Translation of the last row
preserves the estimate. Use the secret only \emph{after} this statistical
replacement.

Write $|x|_q$ for cyclic distance to zero. Mark a column $b$ if for some odd
$j$ with $1\le |j|<K_0$,
\[
  |j h^{\mathsf{T}}b|_q<q/(16K_0).
\]
At most one column is marked. Two witnesses $j,l$ would make $|jl
h^{\mathsf{T}}c|_q<q/8$, yet $jl$ is odd. Choose the marked index or zero if
neither is marked. This is a straight-line choice extractor on arbitrary
well-sized messages.

\textbf{Loss bound.} For the unmarked column the two plaintext laws in
\eqref{eq:M15} have variation distance at most
$\delta_{\mathrm{loss}}=q\,2^{-t}$. To see this, take the Fourier transform in
the \emph{last} coordinate only. For one summand $R$ of $r_0$ set
\[
  f_j(u)=\mathbb{E}_R\,1_{A^{\mathsf{T}} R=u}\exp(2\pi i j b^{\mathsf{T}} R/q).
\]
Its $\ell^1$ norm is at most one. Replacing $R$ by $R+h$ multiplies the array
by the corresponding phase since $A^{\mathsf{T}}h=0$. Translating the box
distribution changes its $\ell^1$ law by at most $2M/D_r$ by coordinate
telescoping. For the small odd frequencies the phase has distance at least
$4|j b^{\mathsf{T}}h|_q/q\ge1/(4K_0)$ from one. Thus $\|f_j\|_1\le8K_0
M/D_r\le1/2$. Independent summands give convolution in $u$, so the norm of
their product array is at most $2^{-t}$.

For a large odd frequency with centered representative $|j|\ge K_0$, each
summand of $z$ has Fourier coefficient of magnitude at most
$q/(2Q_z|j|)\le8t/|j|\le1/8$ by summing a geometric progression and using
$Q_z>q/(16t)$. The product of the $t$ coefficients multiplies the array for
the other independent variables, which has norm at most one. All odd-frequency
arrays now have norm $\le2^{-t}$. A plaintext change multiplies them by $-1$
and leaves even frequencies unchanged. Fourier inversion, summing over the
last coordinate and dividing by two, gives the claimed
$\delta_{\mathrm{loss}}$. This is a statistical statement retaining the full
first coordinate.

The simulator can therefore use the selected fair pad and encrypt zero at the
other entry. Give a fixed default choice and no live reply on a malformed
packet. For a canonical $b_0$ both branches of the extraction rule are total,
including when neither column is marked. The unused real pad itself can be
kept as a fresh independent bit at the honest interface. The loss bound holds
even when the true pad label is retained, by applying it for each fixed label.
It is uniform in the corrupt reply and its residual system, so rushing between
positions and selective stops do not change the bound. With a programmable
string the total cost per such position is $\delta_*+\delta_{\mathrm{loss}}$.

\subsection{Corrupt sender and a late change of variables}
\label{sec:sender}

For an honest $T$ presample $v,s,e$ independently of the uniform public
string. The transformation
\[
  c\longleftrightarrow b_{1-v}=c-(As+e)
\]
is a bijection for every fixed $A,v,s,e$. Thus in the full experiment sample
$b_v$ as before and $b_{1-v}$ as an independent uniform column, forming $c$ by
addition \textbf{before} using the public bits. Replace that uniform column by
an independent LWE column under $A$. A decisional test receives $A$ and the
switched column, generates the selected column itself, and can compute the
actual honest selected output. It never needs a secret for the switched
column. This costs $\epsilon_{\mathrm{L}}$ with the full permitted
continuation. In the final law sample both LWE columns with secrets, send
$b_0$ and decode both received ciphertexts, even malformed algebraic values of
the prescribed size. The bit $v$ is independent of this transcript and of both
decoded values. Parsing, readiness and early stops do not depend on $v$. The
two effective pads can be submitted without it. The simulator never decodes a
hidden quantum register.

The late change of variables is at the input of a real, bounded experiment. It
would be invalid to wait until after an arbitrary transcript and then assign
new public bits to that transcript. All ciphertext comparisons here are on the
regular random OT service, without any certified-deletion interpretation.

\section{From a random batch to chosen bit calls in both directions}
\label{sec:conversions}

Allocate positions in public order with a separate counter per edge. The
honest interfaces never reuse a bit. Active positions, including tag
positions, are fixed by the public schedule and earlier publicly echoed
claims. A failed position is never retried. Require batch completion before
any application activity, with canonical ready flags unrelated to the decoded
values. A stopped batch gives no usable call. The random transfers in
Section~\ref{sec:batch} are compared while retaining honest random outputs for
their entire later use.

Apply the one-use conversion lemma of Section~\ref{sec:7.1} to each
mixed edge with Alice the physical sender and Bob the physical receiver.
Here $(r_0,r_1)$ are single bits, unrelated to the vectors in \eqref{eq:M15}.
The receiver simulation uses only $v,r_v$, leaving the other pad fresh.
The sender simulation retains both effective bits without using the
honest $v$ in any visible action. Readiness preserves these properties.
Hence the forward relation $e=y+v$, $z_j=x_j+r_{j+e}$ and the one-call
reversal give the same prefix laws for inputs $(x_0,x_1;y)$, including
stops. Reversal keeps the physical corruption fixed and supplies no
consistency across independently selectable bits.
Composing these interfaces supplies exactly the corrupt-side call records used
in Sections~\ref{sec:register}--\ref{sec:delivery}. At a corrupt verifier one
can read its entire effective pair without using the honest choice. At a
corrupt owner one can read each effective choice and supply just the selected
honest entry. During input-free preprocessing the simulator may run the
honest--honest calls internally. During evaluation it need only emit
independent uniform ciphertext bits for their private traffic and the
stipulated public control signals. Valid honest--honest conversions and proof
checks have no value-dependent failure. Thus a simulator without honest
application inputs does not need to evaluate either end of an unobserved call.
Each multi-message conversion uses a prescribed sequence of guarded messages.
On a malformed response or a missing guard the procedure stops immediately at
the affected honest endpoint. Any masks sent before that failure have exactly
the prefix laws just derived. In particular a reversal interrupted after its
forward call has exposed only a uniform $w$ to a corrupt forward receiver, and
has disclosed no forward choice to a corrupt forward sender. The simulator may
ignore a corrupt party's failure to decode correctly. It need only give the
actual view. These conversions are straight-line and make no further device
queries.

\section{Plain-model matrix generation with one-bit rewinding}
\label{sec:plain}

To remove the programmable string for Theorem~C use classical
communication after Section~\ref{sec:jointpads} and the serial circuit
access of Section~\ref{sec:ports}. Following~\cite{Watrous,DL,LN},
compare each labelled move including failure before changing its target
distribution. The coalition's advice is used once.

\subsection{Forcing one classical coin by bounded Watrous rewinding}
\label{sec:force}

Apply the labelled forcing lemma of Section~\ref{sec:1.2} to each
serial response under Section~\ref{sec:ports}. The coin projection
includes the default bit. Failure remains a separate stop. The $8\eta$
bound includes the retained target before any change of matrix law.
Only these serial flips in Theorem~C require adjoint access.

\subsection{Two commitments}
\label{sec:commitments}

Use K and H of Sections~\ref{sec:1.1} and~\ref{sec:1.3}.
For K, reject invalid lengths and fix ties when rounding even malformed
algebraic values. Every valid opening agrees since $M\lambda^2<q/4$.
The forcing parameter is $\delta(K)$, of uniform mean at most $\delta_0$.
Write $L_H=M(\lambda+J)b_q$, $S_H=q^{M\lambda+J\lambda}(2\lambda^2+1)^{MJ}$
for H's $L,S$, with $J=32\lambda$. The bad-offset bound is
$\beta=S_H^2 2^{-L_H}$ even under reuse. For any fixed offset, the
two passes through uniform in Section~\ref{sec:1.3} cost
$2J\epsilon_{\mathrm{L}}$ for the response test, so use
$\eta=J\epsilon_{\mathrm{L}}$. Offset, transcript and advice precede
each fresh challenge. No changed commitment needs opening in this test.

\subsection{Generation and the two simulation orders}
\label{sec:orders}

Perform the following dialogue for each edge, in fixed \textbf{serial} order,
before any transfer reply depending on these matrices. The endpoints exchange
the strings over the transport of Section~\ref{sec:jointpads}. The matrix law
used by an honest pair need never be exposed to third parties. Write
$L_K=M(\lambda+1)b_q$, $L_T=Q L_K$.

\begin{enumerate}
\item Sender $S$ gives the H offset. Receiver $T$ commits first by H, $S$
replies, $T$ opens, one bit at a time to form $K$.
\item Sender $S$ commits first under $K$, $T$ replies, $S$ opens, one bit at a
time to form the serialization of all $Q$ matrices $[A\mid c]$.
\end{enumerate}

Every successful opening is checked. Use fixed failure flags, timeouts and
inactive padding. Only the two endpoints act in each coin exchange. Include
the coalition's entire online strategy on the current traffic in its response
circuit. Other honest parties have no contingent move in that window. Keep any
public classical copy internal until the move has finished. Dummy traffic
needed on other wires is independent of secrets. The final batch messages
themselves occur in parallel, after all these setups. A guard between stages
or edges is allowed outside the rewound moves.

\textbf{Corrupt $T$.} Keep the first dialogue real. Completed-prefix
domination in Section~\ref{sec:1.4} bounds good-offset mass per $K$
by $2^{-L_K}$ even with refusals. Hence the completed integral of
$\delta(K)$ is at most $\delta_0+\beta$. Force uniform second targets
by Section~\ref{sec:force} at cost at most $8 L_T(\delta_0+\beta)$.
Then change them to independent short-relation matrices at cost $Q\delta_*$.
The forcing machine at this change uses only the target bits. On completion
use the retained relations in Section~\ref{sec:receiver}. Selective stops
after the switch are part of the same channel.

\textbf{Corrupt $S$.} In the first dialogue force uniform targets using H
hiding at cost $8L_K J\epsilon_{\mathrm{L}}$. Switch the target $K$ of this
efficient machine to an LWE matrix at cost $\epsilon_{\mathrm{L}}$. Keep
honest second-dialogue replies real during the switch, with no use of the
secret. Now presample an independent uniform target vector $T^*$ of length
$L_T$. For the next valid-length commitment $C_i$ send
\[
  a_i=T^*_i+\operatorname{Round}_K(C_i).
\]
At every prefix this is a fresh fair bit by a bijection on an unused bit. On
successful opening the coin equals $T^*_i$. Selective stops and defaults are
left in the experiment. This embeds any externally supplied uniform target
vector, without knowing how its matrices were generated. Perform the change of
variables and column switches of Section~\ref{sec:sender} one position at a
time. The independent $K$ secret is available at these switches. The chosen
receiver columns and selected-output decoding are retained in the reduction
until both columns have the required law. The simulator can now use the two
secrets per position without ever using $v$ for a visible move.

For two honest parties all accepted matrices are used honestly, the subset
openings verify and the selected decryption has the deterministic bound in
Section~\ref{sec:transfer}. There is no behavior depending on decoded values
until the reserved calls are used. A corrupt--corrupt link needs no assumption
about setup or completion. Simulate the coalition's own internal operations on
it, including any public copies.

\subsection{Composition and costs}
\label{sec:costs}

We compare the whole execution, including its sampling rules and
every prefix that ends early. Apart from the replacements bounded
below these agree with the real protocol. In particular an extra stop in a
forcing machine is visible as a failure at the corresponding deadline.
Keep the partial setup traffic and failure labels of Section~\ref{sec:guards}
even when a missing start approval prevents batch readiness. The honest
continuation never starts an application after a failed batch guard.
For each admissible final binary test the distinguishing advantage of this
implementation is at most
\begin{equation}
  \begin{aligned}
   \epsilon_C={}&\epsilon_B+\epsilon_{\mathrm{impl}}\\
   &+ E\bigl[8L_T(\delta_0+\beta)+Q(\delta_*+\delta_{\mathrm{loss}})
                 +(8L_KJ+1+Q)\epsilon_{\mathrm{L}}\bigr].
  \end{aligned}
  \tag{M16}\label{eq:M16}
\end{equation}
Here $\epsilon_{\mathrm{impl}}$ allows negligible accumulated precision errors
beyond those included in the definition of $\epsilon_{\mathrm{L}}$. For
example require total synthesis or sampling variation per elementary
implementation at most $2^{-\lambda}$, and sum over the polynomial number
implemented. For illustration, $2^{20}$ such error terms at $\lambda=128$
sum to at most $2^{-108}$. This illustrates precision accounting only,
without estimating the circuit size or the full error in \eqref{eq:M16}.
In the programmable variant omit both forcing terms and the
switch of $K$. In a purely statistical comparison without a corrupt sender on
any mixed edge no computational switch in this proof is needed, though the $T$
setup still requires the indicated circuit access.

More explicitly, first replace the honest-edge pads jointly by \eqref{eq:M9}.
The circuit test for any later computational change starts with actual
input-free records, the mixed-edge keys at the honest controllers, any already
sampled ideal keys, and the permitted finite interface to the residual state.
For the reduction the complete comparison circuit may include the
honest inputs in its execution of the honest algorithms and ideal
functionality. These registers remain inaccessible to the simulator.
No new device call depends
on a fresh matrix. Compare one serial generation at a time, retaining earlier
simulator records. Both the preceding and the following bounded machines can
be executed by the complete test. The distinct rewound windows are disjoint
and never nested. The joint attack can use every earlier transcript. At a
computational switch there is no access to a secret for the challenge instance
itself. At the batch stage a selected column or a short relation is used only
in the indicated experiment. In the simulation the unchosen pad or honest
choice in each position is still free after every simulated readiness
decision. Thus Section~\ref{sec:conversions} applies with the whole joint
state retained. Finally apply the statistical compiler comparison. If a setup
fails before a call, the same traffic and flags can be simulated without
application inputs. No success probability is used as a denominator.

An H commitment and opening use $O(L_H+J(M+\lambda)b_q)$ bits, a K commitment
and opening $O((\lambda+1)b_q+M)$ bits. There are $E L_K$ tosses in the first
dialogues and $E L_T$ in the second dialogues, plus $O(EQ M b_q)$ bits for the
batch up to framing. Together with Section~\ref{sec:caps} this gives
polynomial round, communication and controller bounds. The circuit overhead
for each forced move is a constant number of executions of that move and its
inverse on the finite interface. These costs require no synthesis of the
original laboratory state. This proves Theorem~\ref{thm:plain}.

\section{Straight-line simulation with one global synchronous exchange}
\label{sec:barrier}

Only the communication model changes. The labs, coalition and output
service are the same.
Hevia and Micciancio~\cite{HM} study simultaneous broadcast, and
Arapinis et al.~\cite[Section~5]{AKLMZ} treat its composable formulation.
Our resource orders addressed sends with possible omissions. We assume
that exchange and the simulator's advance read access. We do not
construct a broadcast service on rushing links. Super-rushing
adversaries~\cite{ACCI} and simultaneous-message computation~\cite{AJSW}
concern distinct questions of early visibility and message structure.

To prove Theorem~D, suppose one global simultaneous exchange is available after
Section~\ref{sec:jointpads}. In this exchange each endpoint may send one
fixed-length public authenticated envelope to each peer. All adversarial
contributions, omissions and addresses for the entire exchange become
irrevocable before the coalition or any observer that can feed back to it
learns \textbf{any} honest envelope of this exchange. The coalition's earlier
joint instrument may be arbitrary. The condition is global, so a corrupt lab
cannot see an honest envelope on another link before fixing its own. No
trusted random value is supplied by the exchange.

The closed simulator reads the globally frozen dephased vector $f$ before
supplying the honest envelopes, as specified in Section~\ref{sec:service}.
With this order and access the generation, the physical
transfer and the entire simulation can all be straight-line. This replaces the
serial commitments and inverse circuits of
Sections~\ref{sec:force}--\ref{sec:orders}. Under the computational quantifier
of Section~\ref{sec:finite} after release, the total test error is bounded by
\begin{equation}
  \epsilon_D=\epsilon_B+E Q(\delta_*+\delta_{\mathrm{loss}}+\epsilon_{\mathrm{L}})
                    +\epsilon_{\mathrm{impl}}.
  \tag{M17}\label{eq:M17}
\end{equation}
This provides a precise conditional alternative to programmable matrices. We
do not assume this barrier in the ordinary public network.

\textbf{Protocol and proof.} In this exchange every still-live honest party
independently samples a uniform $L_T$-bit string per incident edge and sends
it openly. The XOR of the two directed strings is the matrix vector for the
edge. A sender completes all its envelopes before acting on incoming
failures. Collect the entire incoming vector even on failure. Missing or
invalid packets give internal zeros and a separate stop. Parties already
inactive after start approval remain inactive as in Section~\ref{sec:guards}.
Then use Section~\ref{sec:transfer}, Section~\ref{sec:conversions} and the
circuit compiler. Those later rounds allow rushing. The additional
exchange costs $2E L_T$ bits plus framing.

To see the joint law, let $\mu_f$ be the positive functional for the
coalition's entire frozen vector $f$, including failures and its residual
system. Its law does not use any fresh honest contribution. This follows, for
example, if the adversarial contribution instrument has only the pre-exchange
state and transcript as input and stores its classical output in a register
beyond subsequent write access. It is an interface statement. It need not
imply independence of the different entries of $f$. The simulator runs this
instrument once and reads $f$. On an honest edge with two live senders
it uses both real independent strings. For each live honest sender on a
mixed edge $e$ with frozen contribution $f_e$, draw a fresh uniform target
$T_e$ and use honest string $T_e\mathbin{\mathrm{XOR}}f_e$. Keep any
inactive slots and all other honest sends as prescribed. For each $f$
this is a bijection of the full cube of active mixed-edge coins.
Thus the product of the uniform weights multiplying every $\mu_f$ is
unchanged. This also covers a frozen omission by the internal default.
Preserve the failure flag, the real release of honest contributions and every
subsequent stop.

Now change the target at each mixed position according to
Section~\ref{sec:receiver} or Section~\ref{sec:sender}. For the former change,
keep the relation private until after the distance comparison. For the latter
generate the selected column with its own secret and use the uniform or LWE
challenge column for the other, forming the contribution by the same XOR
before release. The circuit reduction needs the frozen label and the permitted
interface to its state, both independent of the fresh challenge. It can run
the whole remaining computation. Other positions may already use either of
their simulation modes. Triangle inequality on these single-position changes,
retaining the full vector of envelopes in the continuation, gives
\eqref{eq:M17}. In particular there is no simultaneous guessing of a vector of
adversarial replies. The simulator sees exactly the corrupt contributions at
the specified time and never inverts the producing map. This proves Theorem~\ref{thm:sync}.

A timed link with an ordinary deadline can deliver the first honest string to
a rushing peer while the peer can still decide its own string. At that point
there need not be a common family $\mu_f$ before the fresh target. Isolation
of the devices during Section~\ref{sec:jointpads} only concerns their
questions and answers. It puts no such ordering on public sends by the
controllers after that procedure. Thus Theorem~D needs a separate
communication hypothesis.

\section{A forward black-box lower bound on rushing links}
\label{sec:lower}

The following classical plain-model bound concerns simulation access on
rushing links. It is independent of the entropy constraint in Section~\ref{sec:8}.

Chatterjee et al.~\cite[Theorems~1.2--1.3]{CLPY} give polynomial-round
fully black-box post-quantum MPC from post-quantum semi-honest OT and
a separate constant-round result with relaxed simulation. Their black-box
requirement does not demand emulation of a single sender simulator by
an ordinary receiver. Inequality~\eqref{eq:forward} is a two-test
consequence of that additional premise. It gives no general necessity
of rewinding.

\subsection{When an ordinary receiver can run the simulator}
\label{sec:forward}

Consider classical bit OT over ordinary authenticated links. A
rushing participant may see the honest traffic of the current round
before fixing its own messages within the deadline. The sender has
independent fair bits $M_0,M_1$, and the receiver has an independent
fair choice $V$. A passive reference retains classical copies of
$(M_0,M_1,V)$ for the tests, inaccessible to the sender simulator.
The ideal sender submits a pair without learning $V$ and has no feedback
from the honest receiver's output. The ideal receiver gets at most one
selected bit. All fresh inputs are independent of any advice.
In the following two tests a missing submission or a missing
required output counts as failure. In particular, there is no
conditioning on completion.

\begin{theorem}[Universal forward simulation with ordinary receiver access]\label{thm:forward}
Let $\delta$ bound honest abort or incorrect delivery. Let
$\epsilon_S$ and $\epsilon_T$ bound the simulation errors against
a corrupt sender and a corrupt receiver, respectively, for the
delivery and pair tests below. Suppose a \emph{single} forward
black-box straight-line machine simulates every corrupt sender,
independently of the sender's private input, with exactly the
ordinary receiver's interfaces. In particular, up to its pair
submission it can be run by an admissible corrupt receiver without
special information, a response adjoint or advance access to a frozen
vector. Then
\begin{equation}
             2\delta+2\epsilon_S+\epsilon_T\ \ge\ \tfrac12 .
             \tag{M18}\label{eq:forward}
\end{equation}
\end{theorem}

\begin{proof}
Take the corrupt sender that simply follows the honest algorithm.
The delivery test reads $V$ and the two bits from the passive reference
and compares the honest receiver's external output to $M_V$. It succeeds in the
sender simulation with probability at least $1-\delta-\epsilon_S$.
Write $(B_0,B_1)$ for the pair submitted there. For $j=0,1$ let
$F_j$ be the event that the submission is missing or $B_j\ne M_j$.
The submission is fixed without access to $V$. Hence
\[
 \frac{\Pr(F_0)+\Pr(F_1)}2
   =\Pr(F_V)\le \delta+\epsilon_S.
\]
Suppression after submission can only decrease the delivery test's
success. The union bound gives
\[
 \Pr[\text{a pair is submitted and }(B_0,B_1)=(M_0,M_1)]
     \ge 1-2(\delta+\epsilon_S).
\]

By the interface premise an ordinary receiver can run this very
machine up to submission and return the proposed pair. The sender
on its other interface has precisely the honest law above. The
second test compares both proposed bits with the reference. In the
ideal receiver experiment, even with independent quantum advice,
the bit left unqueried is still independent and fair. The probability
of a correct pair is at most $1/2$, including branches with no query.
Receiver security therefore bounds the same real pair probability
by $1/2+\epsilon_T$. Combining the bounds proves \eqref{eq:forward}.
\end{proof}

The two tests are efficient classical comparisons. The bound already
applies when the simulation errors are computational advantages for
these tests. It also applies to a cut that puts all helpers on the
receiver side if the service across the cut is one-choice OT and
the same receiver implementation of the simulator is available.
A dishonest majority alone does not imply this last premise.

In particular, \eqref{eq:forward} excludes negligible errors for
this universal forward black-box specification on ordinary rushing
links. It proves no impossibility for arbitrary straight-line
simulators. A non-black-box simulator, special access to physical
resources or a programmed hybrid can invalidate the premise.
Theorem~C uses the inverse of a response circuit. Theorem~D uses
access to the irrevocable corrupt contributions before supplying
the honest envelopes. An ordinary participant in the simultaneous
exchange must fix its own contribution without that advantage.

\subsection{The cost of stopping after one attempt}
\label{sec:attempt}

For the coin of Section~\ref{sec:force}, let $z$ denote the target $t$ of Section~\ref{sec:1.2}.
The first effect $G_z$ is close to $I/2$. Obtaining the second successful branch
$2A_z(I-G_z)$ requires applying $U(2VV^*-I)U^*$ after failure.
The adjoint includes the coalition's response and retained private
work. Forward messages alone do not implement it. The simulator
forces the second dialogue for a corrupt receiver and the first
dialogue for a corrupt sender.

Even with $G_z=I/2$ exactly, stopping on mismatch loses half the
mass at one coin. For $L$ independent balanced targets the
all-matching submap has mass $2^{-L}$ when real completion has
mass one. Comparing only the passing blocks gives half norm at
least $(1-2^{-L})/2$. Keeping the stop label gives distance at
least $1-2^{-L}$. Renormalization would discard this discrepancy.

The commutant construction of Section~\ref{sec:repetition} represents
a split $\nu_0+\nu_1=\rho$ by an isometric column in a representation
of the dominating functional. It provides neither a response circuit
nor a method for prescribing one label with unit mass. For example,
a fair bit may already be recorded in an inaccessible reference.
Preserving the sum of its two branches leaves that record intact.

The XOR reply in Section~\ref{sec:orders} uses a different fact.
Given the assigned bit $b$ before replying, the simulator can send
$t+b$ for an independent fair target $t$. The reply is fair and
every valid opening gives $t$. Learning $b$ only after the reply
would not justify this argument. Likewise the column substitution
in Section~\ref{sec:sender} forms the sum before the first public
use of its bits. Resampling an unrelated sum later can change the
public record itself.

\subsection{Sufficient conditions for a different setup}
\label{sec:setup-boundary}

For the particular batch construction, a replacement for the serial
dialogue on ordinary links would suffice if it generated the matrices
without programmed setup in reality and admitted the following joint
polynomial straight-line simulation for every static coalition.
\begin{enumerate}
\item Against a corrupt receiver provide the short relation of
Section~\ref{sec:receiver} for every completed position before using
the corresponding reply. Compare the actual classical prefix, stops
and full permitted adversarial output.
\item Against a corrupt sender realize the two-column law of
Section~\ref{sec:sender} with both secrets at the simulator.
Keep the honest offline choice out of visible moves until its
designated online use. Include the circuit's use of the selected
output in the comparison.
\item Give honest endpoints correct common parameters and preserve
the joint law with all mixed-edge transcripts and the residual
entangled state after testing. Include every stopped prefix at
its actual mass. For simultaneous generation include the joint
messages of all matrix modes in each round.
\item Use a single efficient strategy on the available interfaces
that supports the polynomial continuation, spending each position
at most once. A mathematical decomposition of branch states or
advice correlated with a fresh LWE challenge would not suffice.
\end{enumerate}
Theorem~D meets these conditions with its additional global order
of delivery. A single rushing bit shows the problem on ordinary
links. A peer can copy a uniform first bit, making their XOR constant.
Theorem~C instead schedules the finite inverse circuits serially.
A concurrent schedule would need its own joint error estimate and
implementation. These are sufficient conditions for this construction.
Other transfers may use different interfaces. The existence of a
more general fully straight-line simulation on ordinary rushing
links is left open by the lower bound.

\section{Scope of the finite checks}
\label{sec:checks}

The numbers below are the output order of \texttt{verify.py}. Its 46
two-party and 22 multiparty groups are deterministic. Equation references
identify the calculations illustrated, without implying full coverage.

\begin{center}
\small
\renewcommand{\arraystretch}{1.09}
\begin{tabularx}{\linewidth}{@{}lY@{}}
\toprule
\textbf{Groups} & \textbf{Examples and corresponding arguments} \\
\midrule
1--2 & Transfer margins \eqref{eq:1}--\eqref{eq:5}, syndrome lengths, noisy completeness, chosen calls and reversal
(Section~\ref{sec:7.1}) \\
3--7 & Bit receipts, products, packets and budgets \eqref{eq:8}--\eqref{eq:14} \\
8--9 & Erasure coupling \eqref{eq:15}--\eqref{eq:17} and the zero-syndrome
term \eqref{eq:D11} in \eqref{eq:D12} \\
10--13, 20 & Slot and sampling estimates for \eqref{eq:D1}--\eqref{eq:D3},
transfer margins and related companion calculations \\
14--19, 21--23 & Supplementary coding, phase, affine and adaptive examples \\
24--27 & Nontracial and ordered products related to \eqref{eq:6}--\eqref{eq:7}
and \eqref{eq:D10}, with supplementary interpolation examples \\
28--36 & Supplementary length, Walsh, Bell and routing examples \\
37--38 & Ordered exchanges and Walsh filter bounds \eqref{eq:D4}--\eqref{eq:D5},
including a separate comparison with \cite[Eq.~(50)]{PW} \\
39--43 & Interval counts, two-slot paths, openings and projected
\textsc{Read} checks for \eqref{eq:bil-collision}--\eqref{eq:bil-fields} \\
44--46 & Guessing \eqref{eq:bil-guess}, event masses, local fingerprints
and receipt checks \eqref{eq:bil-agree}, \eqref{eq:bil-unique} \\
47--51 & Square and CHSH identities, splitting, repetition, extraction,
pad dimensions and ternary sampling costs \eqref{eq:M1}--\eqref{eq:M9} \\
52--56 & Registration, trial products and block combination
\eqref{eq:M10}--\eqref{eq:M12} \\
57--59 & Ordered products \eqref{eq:M13}, output refresh and guards
(Sections~\ref{sec:guards} and~\ref{sec:delivery}) \\
60--64 & Bit conversions, rounding, moments and convolution parameters at and between fourth powers for
\eqref{eq:M15}--\eqref{eq:M16} \\
65--66 & Forcing submaps, the missing-submission count in \eqref{eq:forward},
sampling and caps in \eqref{eq:M14}, composition and precision in \eqref{eq:M16}--\eqref{eq:M17} \\
67--68 & Frozen-vector translation \eqref{eq:M17} and a visible
three-party distribution for \eqref{eq:M13} \\
\bottomrule
\end{tabularx}
\end{center}

The supplementary rows include legacy examples outside the construction.
In particular, group~14's seven-bit quotient does not implement the greedy
syndrome code of Section~\ref{sec:5}. Group~38 retains the companion
syndrome cost. Group~9 checks the zero-syndrome specialization used here.
Group~46 uses reduced dimensions for both signer roles, mixed
\textsc{Read}/\textsc{Erase} commands, interrupted openings and late
presentations. It checks the unchanged unmarked message directly.

Group~57 starts after successful registration and local checks.
It follows the public offsets and share openings of two AND gates
and an XOR through refreshed outputs or a partial last action.
It omits the proof messages. Group~59 tests a correlated setup label
and small fixed approval and guard patterns. Group~65 checks the
branch identities and missing-submission count, without implementing a
general simulator. Group~67 assumes the freeze order.
Group~68 compares finite histograms and two stop tests for one ordered
contribution and one output, varying the nonempty honest set and recipient.
The checks do not establish security, asymptotic estimates, the LWE
assumption or the assertions for arbitrary normal instruments.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}